\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem,longtable}
\usepackage[
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black,
  pdftitle={Sharp Ionization Bounds for Helium and Lithium},
  pdfauthor={}
]{hyperref}
\usepackage{ifthen}
\newcommand{\doi}[2]{%
    \ifthenelse{ \equal{#1}{} }
        {doi:\discretionary{}{}{}#1}
        {doi:\discretionary{}{}{}\href{#2}{#1}}
}

\def\BibTeX{{\rm B\kern-.05em{\sc i\kern-.025em b}\kern-.08em
    T\kern-.1667em\lower.7ex\hbox{E}\kern-.125emX}}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            % label kind: thm
\newtheorem{proposition}[theorem]{Proposition}    % label kind: prop
\newtheorem{lemma}[theorem]{Lemma}                % label kind: lem
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}      % label kind: def
\newtheorem{setup}[theorem]{Set-up}               % label kind: setup

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}              % label kind: rem

\title{Sharp Ionization Bounds for Helium and Lithium}
\author{%
  \begin{tabular}{c}
    Alec Shelley$^{1,*}$, Charles F.\ Yang$^{2,*}$, Daniel M.\ Tartakovsky$^3$\\[0.7em]
    {\small $^1$Department of Applied Physics, Stanford University}\\
    {\small $^2$Department of Physics, Stanford University}\\
    {\small $^3$Department of Energy Science and Engineering, Stanford University}\\[0.4em]
    {\small $^*$Co-first authors.}
  \end{tabular}
}
\date{}

\newif\ifTechnicalAppendicesStarted
\newcommand{\StartTechnicalAppendices}{%
  \ifTechnicalAppendicesStarted\else
    \appendix\global\TechnicalAppendicesStartedtrue
  \fi}

\providecommand{\FermionSpace}[1]{\mathcal H_{#1}}
\providecommand{\AtomH}[2]{H_{#1}(#2)}
\providecommand{\AtomE}[2]{E_{#1}(#2)}
\providecommand{\AtomCount}[1]{N_{\mathrm c}(#1)}
\providecommand{\NegIndex}{n_{-}}

\begin{document}
\maketitle
%\noindent\textit{2020 Mathematics Subject Classification:} Primary ; Secondary .

\begin{abstract}
How many electrons can a nucleus bind?
In the non-relativistic Coulomb model, Lieb proved in 1984 that a nucleus of charge $Z$ binds fewer than $2Z+1$
electrons. While this bound has been improved, the sharp upper bound has
remained unknown for any nucleus other than hydrogen. We solve this problem
for $Z=2$ and $Z=3$ by proving that helium binds two or fewer electrons and
lithium binds four or fewer. Both bounds are sharp. Our main tool is an adaptation of
Lieb's argument with a quadratic weight, which reduces the nonbinding of
doubly negative ions to finitely many inequalities that we verify in a
computer-assisted proof.
\end{abstract}
\tableofcontents

%-----------------------------------------------------------------------
% The sections, in order: the introduction first — the style file gives its
% shape — then the
% technical sections. The build replaces the placeholder line below by one
% \input per section, in sorted name order.
%-----------------------------------------------------------------------
\section{Introduction}\label{sec:01-introduction}

The atomic ionization problem asks for the maximum number $\AtomCount{Z}$
of electrons that a nucleus of charge $Z$ can bind~\cite{nam2020,simon2000}.
Experimentally, no isolated atom is known to bind more than one additional
electron in a stable state~\cite{andersen2004}. The ionization conjecture
asks for a bound $\AtomCount{Z}\leq Z+C$ with $C$ independent of $Z$.

Lieb's bound $\AtomCount{Z}<2Z+1$~\cite{lieb1984} is sharp for
hydrogen~\cite{bethe1929,hylleraas1930}, but permits four electrons for
helium and six for lithium. Later work established asymptotic neutrality,
$\AtomCount{Z}/Z\to1$ as $Z\to\infty$~\cite{lieb1988,fefferman1990,seco1990},
and improved explicit
general bounds~\cite{nam2012,hundertmark2025}, without reducing these
helium and lithium limits. Shelley and Tartakovsky recently excluded the
helium dianion, lowering the helium upper bound to three
electrons~\cite{shelley2026}. We prove that helium binds no additional
electron in its ground state and lithium binds exactly one.

We consider nonrelativistic electrons of spin $1/2$ and an infinitely heavy
point nucleus, in Hartree atomic units. For an integer $N\geq1$ and $Z>0$,
let $x_i\in\mathbb R^3$ be the position of electron $i$ relative to the
nucleus. On the fermionic space
$\FermionSpace{N}=\bigwedge^N L^2(\mathbb R^3;\mathbb C^2)$, set
\[
 \AtomH{N}{Z}=-\frac12\sum_{i=1}^N\Delta_{x_i}
 -Z\sum_{i=1}^N\frac1{|x_i|}
 +\sum_{i<j}\frac1{|x_i-x_j|},
\]
\[
 \AtomE{N}{Z}=\inf\sigma(\AtomH{N}{Z}),\qquad \AtomE{0}{Z}=0,
 \qquad
 \AtomCount{Z}=\sup\{N\geq1:\AtomE{N}{Z}<\AtomE{N-1}{Z}\}.
\]
The strict inequality defines binding. By the HVZ theorem
(Theorem~\ref{thm:hvz}), $\AtomE{N-1}{Z}$ is the detachment threshold,
the bottom of the essential spectrum for $N\geq2$.

\begin{theorem}\label{thm:main}
The maximum electron counts are
\[
 \AtomCount{2}=2,\qquad \AtomCount{3}=4.
\]
For $Z=2$ and $N\geq3$, and for $Z=3$ and $N\geq5$, the ground energy
$\AtomE{N}{Z}$ is not an eigenvalue of $\AtomH{N}{Z}$.
\end{theorem}

Equality of successive ground energies can still admit a square-integrable
threshold eigenfunction~\cite{bellazzini2014}. The theorem excludes this
possibility beyond the stated counts, so the counts also apply when
binding means existence of a ground state.

Lithium's positive electron affinity is established experimentally and
supported by accurate variational calculations~\cite{haeffler1996,sims2017}.
Lower-bound calculations for neutral lithium also have a substantial
history~\cite{king1995,ireland2022lower}. Our proof compares a variational
upper bound for the anion with a certified lower bound for the neutral
atom, controlling the spectral hypotheses, symmetry sectors and numerical
errors. Section~\ref{sec:06-lithium-binding} gives the resulting positive
lower bound for the affinity.

Nonbinding requires an operator lower bound at the exact detachment
threshold. For the dianions, we develop Lieb's and Nam's weighted
removal identities, using the square of an electron's distance from the
nucleus as the weight. We retain the weighted kinetic energy and use the
Pauli principle; geometric bounds on the repulsion and one-electron
spectral bounds then establish positivity of the required quadratic forms on the
fermionic space. This builds on the earlier helium
analysis~\cite{shelley2026}. Analytic estimates exclude the higher electron
counts allowed by Lieb's bound.

The helium monoanion requires comparison with the exact neutral energy.
We match estimates in a bounded region with estimates for an escaping
electron to establish nonbinding and exclude a threshold ground state.
This three-electron estimate also supplies a starting point for the lower
bound on neutral lithium used in the binding proof.

Sections~\ref{sec:02-setting}--\ref{sec:03-removal} give the setting and
common estimates; Sections~\ref{sec:04-helium-dianion}--\ref{sec:07-lithium-dianion}
treat the individual ions, and Section~\ref{sec:08-counts} completes the
proof of Theorem~\ref{thm:main}. The appendices contain the computational
certificates, including error bounds and case coverage, and the deferred
analytic proofs.

\section{Setting and conventions}\label{sec:02-setting}

This section fixes the model and the notation, and it states the assumptions
under which the computer-assisted statements hold.

\begin{setup}\label{setup:atoms}
We use Hartree atomic units, an infinitely heavy point nucleus, and electrons
of spin $1/2$. Write $\mathbb N=\{1,2,\ldots\}$. For an integer $N\geq1$, let
\[
 \FermionSpace{N}=\bigwedge^N L^2(\mathbb R^3;\mathbb C^2).
\]
For $Z>0$, the operator $\AtomH{N}{Z}$ is associated with the closed Coulomb
form
\[
 \mathfrak q_{N,Z}[u]=\frac12\sum_{i=1}^N\int|\nabla_i u|^2
 -Z\sum_{i=1}^N\int\frac{|u|^2}{|x_i|}
 +\sum_{i<j}\int\frac{|u|^2}{|x_i-x_j|}
\]
on $H^1((\mathbb R^3)^N;(\mathbb C^2)^{\otimes N})\cap\FermionSpace{N}$.
All integrals include the sum over spin components. Antisymmetry exchanges
positions and spins simultaneously. Write
\[
 \AtomE{N}{Z}=\inf\sigma(\AtomH{N}{Z}),\qquad \AtomE{0}{Z}=0,
 \qquad
 \AtomCount{Z}=\sup\{N\in\mathbb N:\AtomE{N}{Z}<\AtomE{N-1}{Z}\}.
\]
We say that $N$ electrons are strictly bound if
$\AtomE{N}{Z}<\AtomE{N-1}{Z}$. The absence of eigenfunctions at the
threshold $\AtomE{N-1}{Z}$ is a separate assertion. No restriction on total
spin, angular momentum, parity or magnetic quantum number is imposed unless
explicitly stated. For configurations we write $r_i=|x_i|$,
$d_{ij}=|x_i-x_j|$, and $q_1\leq\cdots\leq q_N$ for the ordered radii.
All displayed terminating decimal bounds denote exact rational numbers.
We write $s_+=\max\{s,0\}$ for $s\in\mathbb R$ and $I$ for the identity
on the Hilbert space under consideration.
For a semibounded quadratic form $q$, $\NegIndex(q)$ is the supremum of the
dimensions of subspaces on which $q$ is strictly negative away from zero.
\end{setup}

\begin{setup}\label{setup:execution}
The computer-assisted statements use the fixed inputs and executable
algorithms specified in the mathematical appendices and accompanying code/data
release. Exact arithmetic, decoding, file operations and recorded executions
are assumed faithful. Where binary floating-point arithmetic is used, the
specified source, operation order, precision, rounding, underflow, dispatch,
thread and interface conditions are part of the execution assumptions.
The appendices state those conditions for each affected calculation and prove
the numerical error bounds. Accuracy, complete coverage and physical
normalization are conclusions of the checks and proofs, not runtime assumptions.
\end{setup}

\section{Weighted removal and spectral bounds}\label{sec:03-removal}

This section collects the tools shared by the later sections. We first
record two standard spectral results. We then state a lower bound for the
Coulomb form on regions where the electrons are separated radially
(Lemma~\ref{lem:regional-bound}). Finally we prove the criterion for
nonbinding that Sections~\ref{sec:04-helium-dianion}
and~\ref{sec:07-lithium-dianion} apply to the two dianions
(Proposition~\ref{prop:quadratic-removal}).

The first spectral result is the HVZ theorem. In the present normalization,
its fermionic form is stated in
\cite{nam2012}.

\begin{theorem}[HVZ]\label{thm:hvz}
For the operators in Set-up~\ref{setup:atoms}, every integer $N\geq2$ and
every $Z>0$ satisfy
\[
 \sigma_{\mathrm{ess}}(\AtomH{N}{Z})=[\AtomE{N-1}{Z},\infty).
\]
\end{theorem}

The second spectral result is the spectrum of the hydrogenic operator. The
formula below uses the Hartree kinetic coefficient $1/2$.

\begin{theorem}[Hydrogenic spectrum]\label{thm:hydrogen}
For $Q>0$, let $h_Q=-\Delta/2-Q/|x|$ be the scalar Coulomb operator on
$L^2(\mathbb R^3)$. Its negative eigenvalues are
$-Q^2/(2n^2)$, $n\in\mathbb N$, with spatial multiplicity $n^2$, and its
remaining spectrum is $[0,\infty)$. If $P_m$ projects onto the shells
$1\leq n\leq m$, where $m\geq1$ is an integer, then
\[
 h_Q\big|_{(1-P_m)L^2}\geq-\frac{Q^2}{2(m+1)^2}.
\]
\end{theorem}

This is \cite[Theorem~10.9]{teschl2009}, with its operator
$-\Delta-\gamma/|x|$ taken at $\gamma=2Q$ and divided by two.
After including spin, the first $m$ hydrogenic shells have dimension
$2\sum_{n=1}^m n^2$.

Both dianion proofs need lower bounds for the Coulomb form on regions
where some electrons are confined to a ball and the others are kept
outside a larger ball. We call the confined electrons core electrons and
the others outer electrons. The following lemma collects these bounds. It
uses no symmetry of the test function.

\begin{lemma}[Regional lower bound]\label{lem:regional-bound}
Let $2\le N\le9$, $Z>0$, and let $\mathfrak h$ denote the Coulomb
integral of Set-up~\ref{setup:atoms} with $N$ electrons and charge $Z$
on the full space $H^1((\mathbb R^3)^N;(\mathbb C^2)^{\otimes N})$,
without symmetry restriction. For $-1\le z<1$ put
$c(z)=\min\{1,[2(1-z)]^{-1/2}\}$ and $c(1)=1$, and let
$D_0,\ldots,D_N$ be rational numbers with $D_0=D_1=0$ and
\[
 D_h\le\binom h2\sqrt{\frac{h-1}{2h}}\qquad(2\le h\le N);
\]
the values used in this paper are
\[
 (D_0,D_1,D_2,D_3,D_4,D_5)
 =\left(0,0,\frac12,\frac{433}{250},\frac{1837}{500},\frac{1581}{250}\right),
\]
whose squares for $h=3,4,5$ are below the exact values $3,27/2,40$.
Fix $R,b,\lambda>0$, $\sigma\ge1$, an integer $0\le j\le N-1$, and set
\[
 \kappa=\lambda\sigma^2,\qquad
 C=\frac{\lambda^2}{2}+\frac{\lambda(\sigma-1)^2}{R},\qquad
 A_j=Z-\kappa-\frac{jR}{R+b},
\]
\[
 M_j(R,b,\lambda,\sigma)
 =\frac{jZ^2}{2}+(N-j)C+\frac1R\max_{0\le h\le N-j}\bigl(A_jh-D_h\bigr).
\]
If a spinor $v\in H^1$ is supported where $j$ specified electrons have
radii below $b$ and the other $N-j$ have radii above $R$, then
\[
 \mathfrak h[v]\ge-M_j(R,b,\lambda,\sigma)\,\|v\|^2 .
\]
For $j=0$ the parameter $b$ is immaterial.
\end{lemma}

\emph{Idea of the proof.}
The repulsion among the outer electrons is bounded below in terms of their
directions. Each outer electron then satisfies a one-dimensional radial
inequality, and each core electron is bounded by its hydrogenic ground
energy. The full proof is in
Appendix~\ref{sec:13-deferred-proofs-regional}.

The increments $D_{h+1}-D_h$ of the listed values are
$0,\frac12,\frac{308}{250},\frac{971}{500},\frac{53}{20}$. Hence the
maximum defining $M_j$ is attained at $h=2$ whenever
$\frac12\le A_j\le\frac{308}{250}$, which is the case for every parameter
choice below.

We now state the criterion for nonbinding. Its proof follows Lieb's
argument for the bound $N<2Z+1$~\cite{lieb1984}. Lieb tests the eigenvalue
equation against the eigenfunction multiplied by the radius of one
electron, and bounds the energy of the other $N-1$ electrons from below by
the threshold. We use the quadratic weight $r_i^2+\beta$ in place of the
linear one. We also add correction terms $B_j$. They use the hypothesis
that every state with at most $j-1$ electrons within the radius $b_j$ has
energy at least $d_j$ above $U$. We call $d_j$ an exterior gap.

\begin{proposition}\label{prop:quadratic-removal}
Let $N\geq2$, $Z>0$, $\beta>0$, $U\geq\AtomE{N-1}{Z}$, and let
$J\subset\{1,\ldots,N\}$ be finite. For $j\in J$ let $b_j,d_j>0$ and
$\lambda_j\geq0$. Assume
\[
 \mathfrak q_{N,Z}[v]-U\|v\|^2\geq d_j\|v\|^2
\]
in the quadratic-form sense for every fermionic form-domain vector $v$
vanishing almost everywhere on $\{q_j\leq b_j\}$.
For $s\geq0$ define
\[
 B_j(s)=(s-b_j)_+^2-\frac{\min\{s/b_j,1\}}{2d_j}.
\]
For compactly supported fermionic $u\in H^1$ define
\begin{align*}
 M_{\beta,U}[u]={}&\frac12\sum_i\int(r_i^2+\beta)|\nabla_i u|^2\\
 &+\int\left[\sum_{i<j}\frac{r_i^2+r_j^2+\beta}{d_{ij}}
 -Z\sum_i\left(r_i+\frac\beta{r_i}\right)-\frac{3N}{2}-\beta U\right]|u|^2.
\end{align*}
If some $\varepsilon>0$ satisfies
\[
 M_{\beta,U}[u]+\sum_{j\in J}\lambda_j\int B_j(q_j)|u|^2
 \geq\varepsilon\|u\|^2
\]
for every such $u$, then $\AtomE{N}{Z}=\AtomE{N-1}{Z}$ and
$\AtomH{N}{Z}$ has no nonzero $L^2$ eigenfunction at any energy at or below
$\AtomE{N-1}{Z}$.
\end{proposition}

\begin{proof}
Put $T=\AtomE{N-1}{Z}$ and suppose that
$\AtomH{N}{Z}\Psi=E\Psi$, with $E\leq T\leq U$ and $\|\Psi\|=1$.
Write $X=(x_1,\ldots,x_N)$ and let $\nabla$ denote the full gradient in $X$.

\emph{Ordered-radius moments.}
Fix $j\in J$. Outside the null set of tied or zero radii, the function
$q_j$ agrees locally with one of the $r_i$. Hence $q_j$ is symmetric and
Lipschitz, with $|\nabla q_j|=1$ almost everywhere. For $L>0$ set
$g_L=\min\{(q_j-b_j)_+,L\}$. Both $g_L\Psi$ and $g_L^2\Psi$ belong to
the fermionic form domain. Testing the eigenvalue equation with
$g_L^2\Psi$ and expanding the gradient gives
\[
 \mathfrak q_{N,Z}[g_L\Psi]-E\|g_L\Psi\|^2
 =\frac12\int|\nabla g_L|^2|\Psi|^2.
\]
Since $g_L\Psi$ vanishes on $\{q_j\leq b_j\}$ and $E\leq U$, the assumption
of the proposition bounds the left side below by $d_j\|g_L\Psi\|^2$. On the
right side,
$|\nabla g_L|^2=\mathbf1_{\{b_j<q_j<b_j+L\}}\leq\min\{q_j/b_j,1\}$.
Monotone convergence as $L\to\infty$ therefore gives
\begin{equation}\label{eq:removal-moments}
 \int(q_j-b_j)_+^2|\Psi|^2
 \leq\frac1{2d_j}\int\min\{q_j/b_j,1\}|\Psi|^2.
\end{equation}
In particular, $\int|B_j(q_j)||\Psi|^2<\infty$ and
$\int B_j(q_j)|\Psi|^2\leq0$.

\emph{The weighted identity with a cutoff.}
Choose a real smooth function $\chi:[0,\infty)\to[0,1]$ equal to one
on $[0,1]$ and zero on $[2,\infty)$, and put $C_\chi=\|\chi'\|_\infty$.
For $R\geq1$ set
\[
 \rho=|X|,\qquad \chi_R(X)=\chi(\rho/R),\qquad
 u_R=\chi_R\Psi,\qquad A_R=\{R\leq\rho\leq2R\}.
\]
Then $u_R$ is a compactly supported fermionic $H^1$ vector and
$\|u_R\|\to1$. The gradient $\nabla\chi_R$ is supported in $A_R$ and
satisfies $|\nabla\chi_R|\leq C_\chi/R$.
All multipliers used to test the equation for $\Psi$ below are bounded
with bounded first derivatives. The weak equation extends to
nonfermionic tests by antisymmetrization and permutation invariance.

Test that equation with $r_i^2\chi_R^2\Psi$. Expanding the gradients,
integrating by parts with $\Delta_i r_i^2=6$, and bounding the form of
the remaining $N-1$ electrons below by $T$ gives
\begin{align*}
 &\frac12\int r_i^2|\nabla_i u_R|^2
 +\int\left(-Zr_i+\sum_{k\ne i}\frac{r_i^2}{d_{ik}}-\frac32\right)|u_R|^2\\
 &\qquad\leq(E-T)\int r_i^2|u_R|^2
 +\frac12\int\left(r_i^2|\nabla\chi_R|^2
             +\chi_R\nabla(r_i^2)\cdot\nabla\chi_R\right)|\Psi|^2.
\end{align*}
The bound by $T$ applies to each slice in the other labels, where
$r_i u_R$ is antisymmetric. All terms are finite on the compact support.
The integration by parts is justified by $H^1$ approximation and the
Coulomb form bounds. The unweighted test $\chi_R^2\Psi$ gives
\[
 \mathfrak q_{N,Z}[u_R]-E\|u_R\|^2
 =\frac12\int|\nabla\chi_R|^2|\Psi|^2.
\]
Sum the weighted inequalities and add
$\beta(\mathfrak q_{N,Z}[u_R]-U\|u_R\|^2)$. Since $E\leq T\leq U$
and $\sum_i\nabla(r_i^2)=2X$, this yields
\begin{equation}\label{eq:removal-quadratic-boundary}
\begin{split}
 M_{\beta,U}[u_R]
 &\leq\frac12\int\left((\rho^2+\beta)|\nabla\chi_R|^2
                 +2\chi_R X\cdot\nabla\chi_R\right)|\Psi|^2\\
 &\leq\left(2C_\chi^2+2C_\chi+\frac{\beta C_\chi^2}{2R^2}\right)
          \int_{A_R}|\Psi|^2\longrightarrow0.
\end{split}
\end{equation}
The argument never takes the limit of a quadratic-weight energy without
the cutoff.

By \eqref{eq:removal-moments}, dominated convergence gives
$\int B_j(q_j)|u_R|^2\to\int B_j(q_j)|\Psi|^2\leq0$ for each $j\in J$.
Thus \eqref{eq:removal-quadratic-boundary} controls the term $M_{\beta,U}$,
and the moment bounds control every correction with $\lambda_j\geq0$:
\[
 \limsup_{R\to\infty}
 \left(M_{\beta,U}[u_R]+\sum_{j\in J}\lambda_j\int B_j(q_j)|u_R|^2\right)
 \leq0.
\]
By the assumption of the proposition, the same expression is at least
$\varepsilon\|u_R\|^2\to\varepsilon>0$, a contradiction. Hence no eigenvalue
at or below $T$ exists. The HVZ theorem (Theorem~\ref{thm:hvz}) gives
$\AtomE{N}{Z}\leq T$ and makes any spectral infimum below $T$ an
eigenvalue. It follows that $\AtomE{N}{Z}=T$.
\end{proof}

\section{The helium dianion}\label{sec:04-helium-dianion}

We prove that a helium nucleus does not bind four electrons. The proof
applies Proposition~\ref{prop:quadratic-removal} with the weight $r^2$.
Section~\ref{sec:07-lithium-dianion} applies the same proposition to the
lithium dianion. The proposition requires four inputs. The first is an
upper bound $U_0$ for the neutral helium energy
(Lemma~\ref{lem:helium-neutral-cap}). The second is a pair of exterior
gaps (Lemma~\ref{lem:helium-dianion-exterior-gaps}). The third is a
pointwise lower bound for the weighted electron repulsion by a sum of
one-electron potentials (Lemma~\ref{lem:he4-quadratic-screen}). The fourth
is a pair of bounds on the number of negative eigenvalues of a one-electron
operator (Lemma~\ref{lem:he4-quadratic-levels}). The last two inputs are
computer-assisted and are proved in
Appendix~\ref{sec:12-helium-quadratic-certificates}.

\begin{lemma}\label{lem:helium-neutral-cap}
The neutral helium energy satisfies
\[
 \AtomE{2}{2}\leq-\frac{1406349}{484600}<-\frac{29}{10}.
\]
\end{lemma}

\begin{proof}
Let $\alpha=9/5$, $s=r_1+r_2$, $t=r_1-r_2$, and $\rho=d_{12}$,
and let $\chi\in\mathbb C^2\otimes\mathbb C^2$ be a normalized
antisymmetric spin vector. Set
\[
 P(s,t,\rho)=1+\frac{\alpha\rho}{6}+\frac{\alpha^2t^2}{24},
 \qquad \Psi(x_1,x_2)=e^{-\alpha s}P(s,t,\rho)\chi.
\]
The spatial factor is symmetric. The distance functions are locally
Lipschitz with bounded gradients, and the exponential controls the
polynomial and its derivatives at infinity. Thus $\Psi$ belongs to the
fermionic form domain.

After angular integration, the volume element is
$\pi^2(s^2-t^2)\rho\,ds\,dt\,d\rho$ on
\[
 \mathcal D=\{(s,t,\rho):s\geq0,\ 0\leq\rho\leq s,
                              \ -\rho\leq t\leq\rho\}.
\]
For nonnegative integers $i,j,k$, successive integration in $t,\rho,s$
gives
\[
 \int_{\mathcal D}e^{-2\alpha s}s^it^j\rho^k\,ds\,dt\,d\rho
 =\frac{2(i+j+k+2)!}
 {(j+1)(j+k+2)(2\alpha)^{i+j+k+3}}
 \quad (j\ \text{even});
\]
the integral vanishes for odd $j$. Expanding $P$ and differentiating
$\Psi$, this identity yields
\begin{align*}
 \|\Psi\|^2&=\pi^2\alpha^{-6}\frac{2423}{1152},\\
 \mathfrak q_{2,2}[\Psi]
 &=\pi^2\alpha^{-6}
   \left(\frac{709}{384}\alpha^2-\frac{20627}{3072}\alpha\right).
\end{align*}
The variational principle therefore gives
\[
 \AtomE{2}{2}\leq
 \frac{\mathfrak q_{2,2}[\Psi]}{\|\Psi\|^2}
 =\frac{2127\alpha^2-(61881/8)\alpha}{2423}
 =-\frac{1406349}{484600}
 =-\frac{29}{10}-\frac{1009}{484600}.
\]
\end{proof}

Throughout this section
\begin{equation}\label{eq:helium-dianion-cap}
 U_0=-\frac{1406349}{484600},\qquad
 (b_1,\delta_1)=\Bigl(2,\frac{1629}{1000}\Bigr),\qquad
 (b_2,\delta_2)=\Bigl(4,\frac38\Bigr).
\end{equation}
By HVZ (Theorem~\ref{thm:hvz}) and Lemma~\ref{lem:helium-neutral-cap},
$\AtomE{3}{2}\le\AtomE{2}{2}\le U_0$. Hence the choice $U=U_0$ is
admissible in Proposition~\ref{prop:quadratic-removal} with $N=4$, $Z=2$.
Nothing from Section~\ref{sec:05-helium-monoanion} is used.

\begin{lemma}[Exterior gaps]\label{lem:helium-dianion-exterior-gaps}
Let $a\in\{1,2\}$ and let $u$ belong to the fermionic form domain of
$\AtomH{4}{2}$. If $u$ vanishes almost everywhere on $\{q_a\le b_a\}$, then
\[
 \mathfrak q_{4,2}[u]-U_0\|u\|^2\ge\delta_a\|u\|^2.
\]
\end{lemma}

\begin{proof}
Let $\mathfrak h$ be the Coulomb integral of Set-up~\ref{setup:atoms}
with $N=4$, $Z=2$ on the full space $H^1((\mathbb R^3)^4;\mathbb C^{16})$.
It agrees with $\mathfrak q_{4,2}$ on fermionic vectors. We apply
Lemma~\ref{lem:regional-bound} with $N=4$, $Z=2$, so that a core electron
contributes $-2$ and $A_j=2-\kappa-jR/(R+b)$. The three parameter choices
used are
\begin{equation}\label{eq:helium-dianion-regional-values}
 \begin{aligned}
 M_0\bigl(2,2,\tfrac{21}{50},\tfrac{37}{20}\bigr)&=\frac{5089}{4000}
   &&(\kappa=\tfrac{28749}{20000},\ C=\tfrac{9597}{40000},\ A_0=\tfrac{11251}{20000}),\\
 M_0\bigl(\tfrac45,4,\tfrac35,\tfrac{31}{20}\bigr)&=\frac{19190}{8000}
   &&(\kappa=\tfrac{2883}{2000},\ C=\tfrac{651}{1600},\ A_0=\tfrac{1117}{2000}),\\
 M_1\bigl(4,4,\tfrac14,2\bigr)&=\frac{77}{32}
   &&(\kappa=1,\ C=\tfrac{3}{32},\ A_1=\tfrac12).
 \end{aligned}
\end{equation}
In each case $\frac12\le A_j\le\frac{308}{250}$, so the maximum in $M_j$
is attained at $h=2$ (in the third case also at $h=1$), and the values
follow by rational arithmetic.

\emph{The first gap.} If $u=0$ on $\{q_1\le2\}$, then all four radii exceed
$2$ on the support of $u$, and the first value gives
\[
 \mathfrak q_{4,2}[u]-U_0\|u\|^2
 \ge\Bigl(\frac{1406349}{484600}-\frac{5089}{4000}\Bigr)\|u\|^2
 =\frac{15796333}{9692000}\|u\|^2>\frac{1629}{1000}\|u\|^2 .
\]

\emph{The second gap.} Suppose $u=0$ on $\{q_2\le4\}$. Let $\theta(r)$
be zero for $r\le4/5$, affine from zero to $\pi/2$ on $[4/5,4]$, and
$\pi/2$ for $r\ge4$. For $S\subset\{1,\ldots,4\}$ let
$\chi_S=\prod_{i\in S}\cos\theta(r_i)\prod_{i\notin S}\sin\theta(r_i)$. Then
$\sum_S\chi_S^2=1$ and
$\mathfrak h[u]=\sum_S\mathfrak h[\chi_Su]-\frac12\int\sum_i|\theta'(r_i)|^2|u|^2$.
On the support of $u$ at most one radius lies below $4$. Hence
$\chi_Su=0$ for $|S|\ge2$, and the localization error is at most
$\frac12|\theta'|^2=\pi^2/(8\cdot(16/5)^2)=\pi^2/81.92<\frac{987}{8192}$,
using $\pi^2<9.87$. The term with $S=\varnothing$ has all radii above
$4/5$ and is bounded by the second value in
\eqref{eq:helium-dianion-regional-values}. A term with $S=\{i\}$ has
$r_i<4$ and the other three radii above $4$, and is bounded by the third
value. The localized spinors are global $H^1$ functions. Their vanishing
conditions, sliced in the other variables, give the Dirichlet traces
required by Lemma~\ref{lem:regional-bound}. No symmetry is needed.
Since $\frac{19190}{8000}<\frac{77}{32}$,
\[
 \mathfrak q_{4,2}[u]-U_0\|u\|^2
 \ge\Bigl(\frac{1406349}{484600}-\frac{77}{32}-\frac{987}{8192}\Bigr)\|u\|^2
 >\Bigl(2.90208-2.40625-0.12049\Bigr)\|u\|^2>\frac38\|u\|^2 .
\]
The displayed decimals are outward roundings of the three rationals. The
exact difference is $0.37534\ldots>0.375$. All arithmetic in this proof
is rational and is replayed by \texttt{certify\_gaps.py} with the cap
$U_0$ as its argument.
\end{proof}

We next compare the weighted form $M_{\beta,U}$ of
Proposition~\ref{prop:quadratic-removal} with a sum of one-electron
operators. Let $g$ be the piecewise affine function of
Definition~\ref{def:he4-quadratic-data}, which we call the screen. Let $h$
be the scalar spatial operator with closed form
\begin{equation}\label{eq:helium-dianion-onebody}
 q_h[v]=\frac12\int_{\mathbb R^3}(2+|x|^2)|\nabla v|^2\,dx
 +\int_{\mathbb R^3}\Bigl(-\frac4{|x|}-\frac32+g(|x|)\Bigr)|v|^2\,dx
\end{equation}
on $\{v\in H^1(\mathbb R^3):\int|x|^2|\nabla v|^2<\infty\}$. Let
$h_i$ act as $h\otimes I_{\mathbb C^2}$ on electron $i$.

\begin{lemma}[Occupation]\label{lem:helium-dianion-occupation}
Suppose $t_0<t_1$ satisfy $\NegIndex(h-t_0)=0$ and $\NegIndex(h-t_1)\le1$,
spin excluded. Then every compactly supported fermionic $u\in H^1$
satisfies $\sum_{i=1}^4\langle u,h_iu\rangle\ge(2t_0+2t_1)\|u\|^2$.
\end{lemma}

\begin{proof}
Let $\Pi=\mathbf 1_{(-\infty,t_1)}(h)$, of rank at most one. The index
hypotheses give $h\ge t_1I-(t_1-t_0)\Pi$ in the form sense, and
$\Pi\otimes I_{\mathbb C^2}$ has rank at most two. In an orthonormal wedge
basis adapted to its range, each spin orbital occurs at most once, so the
occupation of that range is at most $\min\{4,2\}=2$ for every fermionic
state. Hence $\sum_i\langle u,h_iu\rangle\ge[4t_1-2(t_1-t_0)]\|u\|^2$.
\end{proof}

\begin{theorem}\label{thm:helium-dianion}
Under Set-ups~\ref{setup:atoms} and~\ref{setup:execution},
$\AtomE{4}{2}=\AtomE{3}{2}$, and $\AtomH{4}{2}$ has no nonzero $L^2$
eigenfunction at any energy at or below $\AtomE{3}{2}$.
\end{theorem}

\begin{proof}
We verify the hypotheses of Proposition~\ref{prop:quadratic-removal} with
$N=4$, $Z=2$, $\beta=2$, $U=U_0$, $J=\{1,2\}$, $d_a=\delta_a$ and
\[
 \lambda_1=\frac{22}{25},\qquad\lambda_2=\frac{19}{100}.
\]
The inequality $U_0\ge\AtomE{3}{2}$ was noted after
\eqref{eq:helium-dianion-cap}, and
Lemma~\ref{lem:helium-dianion-exterior-gaps} supplies the exterior
hypotheses. Let $B_a$ and $M_{2,U_0}$ be the moment functions and the
weighted form of Proposition~\ref{prop:quadratic-removal} for these
constants. With $f(r)=2r+g(r)$ they are precisely the functions in
Definition~\ref{def:he4-quadratic-data}.

\emph{Lower bound for the repulsion.} Lemma~\ref{lem:he4-quadratic-screen} gives, almost
everywhere on $(\mathbb R^3)^4$,
\[
 \sum_{i<j}\frac{r_i^2+r_j^2+2}{d_{ij}}
 \ge\sum_{i=1}^4f(r_i)-\lambda_1B_1(q_1)-\lambda_2B_2(q_2)-1 .
\]
Inserting this into $M_{2,U_0}$ and using
$-2(r_i+2/r_i)+f(r_i)=-4/r_i+g(r_i)$ and $3N/2=6=4\cdot\frac32$,
\[
 M_{2,U_0}[u]+\sum_{a=1}^2\lambda_a\int B_a(q_a)|u|^2
 \ \ge\ \sum_{i=1}^4\langle u,h_iu\rangle-\|u\|^2-2U_0\|u\|^2
\]
for every compactly supported fermionic $u\in H^1$.

\emph{Lower bound for the one-electron operators.} Lemma~\ref{lem:he4-quadratic-levels} gives
$\NegIndex(h+\frac{197}{100})=0$ and $\NegIndex(h+\frac{3}{25})\le1$,
spin excluded. Lemma~\ref{lem:helium-dianion-occupation} with
$t_0=-\frac{197}{100}$, $t_1=-\frac{3}{25}$ gives
$\sum_i\langle u,h_iu\rangle\ge-\frac{209}{50}\|u\|^2$.

\emph{Conclusion.} Consequently
\[
 M_{2,U_0}[u]+\sum_{a=1}^2\lambda_a\int B_a(q_a)|u|^2
 \ge\Bigl(-\frac{209}{50}-1+\frac{1406349}{242300}\Bigr)\|u\|^2
 =\frac{151235}{242300}\|u\|^2>\frac{624}{1000}\|u\|^2 .
\]
All hypotheses of Proposition~\ref{prop:quadratic-removal} hold with
$\varepsilon=\frac{624}{1000}$. Its conclusion gives the energy equality
and excludes every nonzero $L^2$ eigenfunction at or below
$\AtomE{3}{2}$, including the threshold.
\end{proof}

\begin{remark}[Comparison with the lithium dianion]
Theorems~\ref{thm:helium-dianion} and~\ref{thm:lithium-dianion} are two
instances of Proposition~\ref{prop:quadratic-removal} with the same
weight $r^2$, the same constant $\beta=2$ and two ordered-radius moments.
The helium instance is simpler. It does not reserve part of the angular
kinetic energy, and it needs no fixed radial fields such as those of
Definition~\ref{def:geometric-certificates-lithium-fields}. A single
screen $g$ with five knots suffices, and the geometric certificate covers
the four ordered radii directly. The margin $0.624$ hartree is large
compared with the $10^{-5}$ margin of the lithium instance. A distant
electron sees the net charge $N-1-Z=1$ in both cases. The
difference is the size of the core loss, which grows with $Z$.
\end{remark}

\section{The helium monoanion}\label{sec:05-helium-monoanion}

We prove that a helium nucleus does not bind three electrons
(Theorem~\ref{thm:helium-monoanion}). The lower bound must equal the
neutral helium energy $E=\AtomE{2}{2}$ exactly, so a numerical
approximation of $E$ does not suffice.

The proof splits the configuration space into two regions. In the interior
region $K_7$, all three electrons lie within distance $7$ of the nucleus.
In the exterior region $\Omega_7$, at least one electron lies farther away.
On $\Omega_7$, a localization argument bounds the Coulomb form below by $E$
plus a positive boundary term (Lemma~\ref{lem:helium-monoanion-exterior}).
On $K_7$, finite matrix computations bound the form below, up to the same
boundary term, in the two symmetry sectors of lowest energy
(Lemma~\ref{lem:he3-interior} in
Appendix~\ref{sec:10-helium-interior-certificate}). The boundary terms
cancel when the two bounds are added. The other symmetry sectors are
treated separately (Lemma~\ref{lem:helium-monoanion-complement}). All of
these steps use bounds on the ground state of neutral helium
(Lemma~\ref{lem:helium-monoanion-neutral}).

We use two standard results. The first is Temple's inequality for an
isolated ground level \cite[Theorem~4.13]{teschl2009}.

\begin{theorem}[Temple's inequality]\label{thm:temple}
Let $A$ be self-adjoint and bounded below, let $E=\inf\sigma(A)<b$, and
suppose $\sigma(A)\setminus\{E\}\subset[b,\infty)$.
For $v\in D(A)$ with $\|v\|=1$ put $\mu=\langle v,Av\rangle$.
If $\mu<b$, then
\[
 \mu-\frac{\|(A-\mu)v\|^2}{b-\mu}\leq E\leq\mu.
\]
\end{theorem}

The second is the local regularity result needed at the threshold, namely
the analyticity away from collisions stated in \cite[p.~3,
equations~(1.5)--(1.7) and the following
paragraph]{fournais2009}. The dilation $y_i=2x_i$, followed by division
of the equation by two, converts our Hamiltonian into that reference's
normalization.

\begin{theorem}[Off-collision analyticity]\label{thm:analyticity}
Let $N\geq1$ be an integer, $\Omega\subset(\mathbb R^3)^N$ be open,
$Z>0$, and $\lambda\in\mathbb R$.
Define the collision set
\[
 \Sigma=\bigcup_i\{x_i=0\}\;\cup\!\bigcup_{i<j}\{x_i=x_j\}.
\]
Every distributional solution on $\Omega$ of
\[
 \left(-\frac12\sum_i\Delta_i-Z\sum_i|x_i|^{-1}
             +\sum_{i<j}|x_i-x_j|^{-1}-\lambda\right)v=0
\]
is real analytic on $\Omega\setminus\Sigma$.
\end{theorem}

Three sets of data used below are supplied in the accompanying code/data
release of Set-up~\ref{setup:execution}. They are the coefficients of a
trial function for neutral helium, a table of rational bounds on its radial
tails, and a table of rational numbers used in the exterior estimate. The
interior matrix estimates are proved in
Appendix~\ref{sec:10-helium-interior-certificate}.

\begin{lemma}[Neutral spectral and spatial bounds]\label{lem:helium-monoanion-neutral}
Assume Set-ups~\ref{setup:atoms} and~\ref{setup:execution} for the
degree-fourteen neutral-helium calculation.
Let $E=\AtomE{2}{2}$ and let $(P_j)_{j=8}^{128}$ be the fixed rational
neutral tail table in the accompanying code/data release. Define
\[
 p_0(t)=
 \begin{cases}
  1,&0\leq t<1,\\
  P_{\lfloor8t\rfloor},&1\leq t<16,\\
  P_{128},&t\geq16,
 \end{cases}
 \qquad
 (M_1,M_2,M_3,M_4)
 =\frac{(1094533,2003681,5206311,17861539)}{10^6}.
\]
Then $E$ is a simple eigenvalue with a normalized rotationally invariant
spin-singlet eigenfunction $\Phi$, and
\[
 -2.903724674<E<-2.903724372,\qquad
 \AtomH{2}{2}\big|_{\Phi^\perp}\geq
       \left(E+\frac{67039}{100000}\right)I.
\]
For $i=1,2$, $k=1,2,3,4$, and $t\geq0$,
\[
 \|r_i^k\Phi\|\leq M_k,\qquad
 \|\mathbf1_{\{r_i\geq t\}}\Phi\|^2\leq p_0(t).
\]
The function $p_0$ is nonnegative, bounded by one, and nonincreasing.
\end{lemma}

\emph{Idea of the proof.}
We evaluate the energy and the residual of an explicit trial function in
exact arithmetic. Temple's inequality then encloses $E$, and a comparison
with hydrogenic operators gives the spectral gap. The trial function is
close to $\Phi$ in norm, which transfers its moment and tail bounds to
$\Phi$. The full proof is in
Appendix~\ref{sec:13-deferred-proofs-neutral}.

\begin{lemma}[Complementary sectors]\label{lem:helium-monoanion-complement}
Assume Set-ups~\ref{setup:atoms} and~\ref{setup:execution} for the
neutral calculation and the two rational pair-matrix checks.
Put $E=\AtomE{2}{2}$ and $\rho^2=r_1^2+r_2^2+r_3^2$.
Then the following inequalities hold on the fermionic $H^1$ form domain.
\begin{enumerate}
\item Every vector $u$ in a total-spin-$3/2$ sector, or in a
total-spin-$1/2$ sector of orbital angular momentum $L$ and parity
different from $(-1)^L$, satisfies
\[
 \mathfrak q_{3,2}[u]\geq-\frac{49}{18}\|u\|^2>E\|u\|^2
 \quad\text{if }u\ne0.
\]
\item Every vector $u$ in the closed sum of sectors of total orbital
angular momentum $L\geq2$ satisfies
\[
 \mathfrak q_{3,2}[u]-E\|u\|^2
       \geq\frac1{80}\int\rho^{-2}|u|^2.
\]
\end{enumerate}
\end{lemma}

\emph{Idea of the proof.}
The sectors in the first assertion contain no configuration with a doubly
occupied $1s$ shell. A hydrogenic comparison, corrected by the electron
repulsion, bounds all other configurations. For the second assertion, we
bound the two-electron operator of each pair from below, localize in the
ratios $r_i/\rho$, and use Hardy inequalities and the angular kinetic
energy. The full proof is in
Appendix~\ref{sec:13-deferred-proofs-complement}.

\begin{lemma}[Exterior trace at the neutral threshold]\label{lem:helium-monoanion-exterior}
Assume Set-ups~\ref{setup:atoms} and~\ref{setup:execution} for the fixed
neutral and exterior calculations. Let $E=\AtomE{2}{2}$,
$B_7=\{x\in\mathbb R^3:|x|<7\}$, $K_7=(B_7)^3$, and
$\Omega_7=\{(x_1,x_2,x_3):\max_i r_i>7\}$.
For antisymmetric $u\in H^1(\Omega_7;\mathbb C^8)$ let $q_>[u]$
be the Coulomb volume form of Set-up~\ref{setup:atoms}, restricted to
$\Omega_7$, with no boundary term. Then
\[
 q_>[u]-E\|u\|_{L^2(\Omega_7)}^2
 \geq\frac1{16}\int_{\partial K_7}|\operatorname{Tr}u|^2\,dS .
\]
The measure $dS$ is Euclidean surface measure on the three exposed
faces, and the trace is unrestricted. The inequality holds in every
spin, orbital-angular-momentum, and parity sector.
\end{lemma}

\emph{Idea of the proof.}
We localize according to which electrons have radii comparable to the
largest radius. When exactly one electron has this property, the spectral
gap of neutral helium from Lemma~\ref{lem:helium-monoanion-neutral}
controls its coupling to the other two electrons. Completing a square in
its radial variable then absorbs the localization error and leaves the
boundary term. In the other cases the form exceeds $E$ by a positive
amount. The full proof is in
Appendix~\ref{sec:13-deferred-proofs-exterior}.

\begin{theorem}\label{thm:helium-monoanion}
Under Set-ups~\ref{setup:atoms} and~\ref{setup:execution},
\[
 \AtomE{3}{2}=\AtomE{2}{2},\qquad \AtomH{3}{2}\geq-2.903724674\,I.
\]
For every real $\lambda\leq\AtomE{2}{2}$,
$\ker(\AtomH{3}{2}-\lambda I)=\{0\}$.
\end{theorem}

\begin{proof}
The proof has three steps. We first add the interior and exterior bounds,
whose boundary terms cancel. We then combine the bounds for all symmetry
sectors. Finally we show that a threshold eigenfunction vanishes on $K_7$,
and we extend this vanishing to the whole space by analyticity.

\emph{Matching at the exact threshold.}
Put $E=\AtomE{2}{2}$. Let $K_7,\Omega_7,q_>$ be as in
Lemma~\ref{lem:helium-monoanion-exterior}. Let the full sectors
$S,P$, the form $q_<$, and the constants $z,\eta_S,\eta_P$ be as in
Lemma~\ref{lem:he3-interior} in
Appendix~\ref{sec:10-helium-interior-certificate}.
The execution hypothesis of that lemma is Set-up~\ref{setup:execution}.
Its volume form has the same Hartree normalization and spin summation as
$q_>$.
For $J\in\{S,P\}$ and a fermionic $H^1$ vector $u$ in the full
sector $J$, restriction preserves antisymmetry and sector membership,
and the two restrictions have the same trace.
Adding Lemmas~\ref{lem:he3-interior}
and~\ref{lem:helium-monoanion-exterior} therefore gives
\begin{equation}\label{eq:helium-monoanion-matching}
 \mathfrak q_{3,2}[u]-E\|u\|^2
       \geq(z+\eta_J-E)\|u\|_{L^2(K_7)}^2 .
\end{equation}
The two boundary coefficients are both $1/16$ with the same
Euclidean surface measure. Lemma~\ref{lem:helium-monoanion-neutral}
gives $E<z$, so both coefficients on the right are strictly positive.
The numerical bounds and the completeness of the interior spaces,
including every magnetic component, are precisely those of
Lemma~\ref{lem:he3-interior}. No boundary condition is imposed on
the restrictions of $u$.

\emph{Exhaustion and equality of energies.}
Spatial rotations, spin rotations, and inversion reduce the Coulomb
operator. Three spin-$1/2$ particles have total spin $1/2$ or $3/2$.
Their orbital angular momenta are the integers $L\geq0$ and their
parities are $\pm1$.
Lemma~\ref{lem:helium-monoanion-complement} covers the quartets,
the doublets with parity different from $(-1)^L$, and every $L\geq2$.
The remaining sectors are exactly $S$ and $P$, controlled by
\eqref{eq:helium-monoanion-matching}.
Orthogonal summation yields $\AtomH{3}{2}\geq EI$ on the unrestricted
fermionic space. Theorem~\ref{thm:hvz} places $E$ in its essential
spectrum, so $\AtomE{3}{2}\leq E$ as well.
This proves equality. The lower neutral endpoint in
Lemma~\ref{lem:helium-monoanion-neutral} gives the stated numerical
operator bound.

\emph{Exclusion at threshold.}
Suppose $\Psi\in D(\AtomH{3}{2})$ and $\AtomH{3}{2}\Psi=E\Psi$.
Every symmetry projection satisfies the same eigen-equation.
The first bound in Lemma~\ref{lem:helium-monoanion-complement}
annihilates the quartet and the indicated parity projections.
Its second bound annihilates every remaining projection with
$L\geq2$, since $\rho^{-2}>0$ almost everywhere.
Equation~\eqref{eq:helium-monoanion-matching} makes the $S$ and $P$
projections vanish on $K_7$. Thus the entire eight-component spinor
$\Psi$ vanishes almost everywhere on $K_7$.

To apply Theorem~\ref{thm:analyticity} componentwise, let
$\mathcal A$ be the orthogonal antisymmetrizer on the full spin space
and $\widetilde{\mathfrak q}$ the polarized Coulomb form on its full
$H^1$ domain. Permutation invariance implies
$\widetilde{\mathfrak q}(\Psi,\varphi)
=\widetilde{\mathfrak q}(\Psi,\mathcal A\varphi)$ and
$\langle\Psi,\varphi\rangle=\langle\Psi,\mathcal A\varphi\rangle$.
The fermionic eigen-equation consequently holds against every
smooth compactly supported spinor test. Each scalar spin component
solves the Coulomb equation distributionally and is real analytic
on $\mathbb R^9\setminus\Sigma$, with $\Sigma$ as in
Theorem~\ref{thm:analyticity}.

This open set is connected. In fact its excluded sets are six
linear subspaces $V_j$ of dimension six. For two points $a,b$
outside them choose $c$ outside the finite union of
$V_j+\operatorname{span}\{a\}$ and
$V_j+\operatorname{span}\{b\}$.
These spaces have dimension at most seven, and the two segments
from $a$ to $c$ to $b$ avoid every $V_j$.
The nonempty open set $K_7\setminus\Sigma$ contains, for example,
$((1,0,0),(2,0,0),(3,0,0))$.
Almost-everywhere vanishing there implies pointwise vanishing of
each analytic representative by continuity. The identity theorem
for real analytic functions gives vanishing throughout the connected
collision-free set. Finally $\Sigma$ has measure zero, so $\Psi=0$
in the Hilbert space. The lower form bound already excludes every
$\lambda<E$, completing the assertion at and below threshold.
\end{proof}

\section{Binding of the lithium anion}\label{sec:06-lithium-binding}

We prove that the lithium anion is strictly bound. To do so, we bound the
anion energy $\AtomE{4}{3}$ from above
(Proposition~\ref{prop:lithium-upper}) and the neutral energy
$\AtomE{3}{3}$ from below (Proposition~\ref{prop:lithium-lower}).

The upper bound is variational. Its trial function is an antisymmetrized
sum of 150 explicitly correlated Gaussians with integer parameters, so all
matrix elements can be enclosed using exact arithmetic.

The lower bound has three steps. First, a scaling argument and the helium
bound of Theorem~\ref{thm:helium-monoanion} compare $\AtomH{3}{3}$ with a
sum of hydrogenic operators. This comparison gives the required bound in
every symmetry sector except two. Second, in each of the two remaining
sectors we add a rank-one projection onto a hydrogenic configuration, which
makes the shifted Hamiltonian positive. Third, we show that the rank-one
term is strictly smaller than the resulting operator, in the manner of the
Birman--Schwinger principle. The third step uses certified inner products
from Appendix~\ref{sec:11-lithium-integrals}.

\begin{proposition}\label{prop:lithium-upper}
Under Set-ups~\ref{setup:atoms} and~\ref{setup:execution},
\[
 \AtomE{4}{3}<-7.497020240.
\]
\end{proposition}

\emph{Idea of the proof.}
The norm and the energy of the trial function are sums of $45300$
closed-form Gaussian integrals. We enclose each term between integers in
exact arithmetic and obtain an upper bound for the Rayleigh quotient. The
full proof is in Appendix~\ref{sec:13-deferred-proofs-upper}.

\begin{proposition}\label{prop:lithium-lower}
Under Set-ups~\ref{setup:atoms} and~\ref{setup:execution},
\[
 \AtomE{3}{3}>-7.493955380.
\]
\end{proposition}

\begin{proof}
We follow the three steps described at the beginning of this section.
All operator comparisons below are comparisons of quadratic forms.

\emph{The comparison operator and the remaining sectors.}
Set
\[
 t=\frac58,\quad a=1-t=\frac38,\quad Q=\frac1a=\frac83,
 \quad C=-2.903724674,\quad z=-7.494,
 \quad\kappa=\frac5{72a}=\frac5{27}.
\]
Write $\mathcal T=-\frac12\sum_{i=1}^3\Delta_i$,
$\mathcal V=\sum_{i<j}d_{ij}^{-1}$ and $\mathcal A=\sum_i r_i^{-1}$.
The unitary dilation $\mathcal D_sf(X)=s^{9/2}f(sX)$, $s>0$, satisfies
\[
 \mathcal D_{1/t}^*(t\mathcal T-2\mathcal A+\mathcal V)\mathcal D_{1/t}
       =t^{-1}\AtomH{3}{2}.
\]
Theorem~\ref{thm:helium-monoanion} consequently gives
\begin{equation}\label{eq:lithium-binding-comparison}
 \AtomH{3}{3}\ge\frac Ct+G_a,\qquad
 G_a=\sum_{i=1}^3\left(-\frac a2\Delta_i-\frac1{r_i}\right).
\end{equation}
By the hydrogenic spectrum theorem (Theorem~\ref{thm:hydrogen};
\cite[Theorem~10.9]{teschl2009}), the one-electron levels in $G_a$ are
$\epsilon_n=-1/(2an^2)$. Let $N_1$ count occupation of its spatial $1s$
orbital, including spin. There are two $1s$ spin orbitals, so $N_1$ has
values $0,1,2$. On the subspace $N_1\le1$,
\begin{equation}\label{eq:lithium-binding-core-hole}
 G_a\ge3\epsilon_2+(\epsilon_1-\epsilon_2)N_1
       \ge\epsilon_1+2\epsilon_2=-\frac3{4a}.
\end{equation}
On $N_1=2$, the core has orbital angular momentum zero, even parity and
spin zero. The valence orbital therefore determines total orbital angular
momentum $L$ and parity $(-1)^L$. If $L\ge2$, its principal index is at
least three, and Theorem~\ref{thm:hydrogen} bounds the entire valence
space below by $\epsilon_3$. In every sector except $L=0$ with even
parity and $L=1$ with odd parity, either this bound or
\eqref{eq:lithium-binding-core-hole} applies. Thus these other sectors obey
\begin{equation}\label{eq:lithium-binding-complement}
 \AtomH{3}{3}\ge\beta I,\qquad
 \beta=\frac Ct-\frac{19}{18a}.
\end{equation}
This includes opposite-parity sectors, in which a filled $1s$ core is
impossible. The spectral complement bounds in Theorem~\ref{thm:hydrogen}
include the continuous subspace.

It suffices to examine orbital magnetic number zero and spin magnetic
number $1/2$. Orbital and spin rotations commute with the Hamiltonian and
its form: every integer-$L$ orbital representation contains magnetic
number zero, and each of the three-electron spin representations
$1/2,3/2$ contains spin magnetic number $1/2$. Bounds on these components
therefore hold on their full magnetic multiplets. For $T\in\{S,P\}$ put
$\ell_S=0$, $\ell_P=1$, and let $\mathcal B_T$ denote the sector with
$L=\ell_T$, parity $(-1)^{\ell_T}$ and those two magnetic numbers,
without restricting total spin. Write $H_T=\AtomH{3}{3}|_{\mathcal B_T}$.

\emph{The hydrogenic configurations and an inverse bound.}
Use the trial functions $u_T$ and the vectors $p_{T,n}$ of
Definition~\ref{def:li-trials}. We call the vectors $p_{T,n}$ sources. By
\eqref{eq:lithium-binding-sources} below, they are the antisymmetrized
hydrogenic configurations with a filled $1s$ shell and the third electron
in the level $n$. The spatial representation of the trial functions and
sources is
antisymmetric under the exchange $P_{13}$ of the positions $1$ and $3$.
Extending its
$\uparrow\downarrow\uparrow$ component, divided by $\sqrt3$, to the other
two spin strings by signed permutations is well-defined and isometric:
the stabilizer is generated by $(13)$ and the three component norms are
equal. This identifies the spatial and physical scalar products, without
a further spin factor.

To fix the source phases, let $\phi_{100}(x)=(Q^3/\pi)^{1/2}e^{-Q|x|}$,
and choose the real, normalized charge-$Q$ orbitals $\phi_{nL0}$ with
angular factors $Y_{00}=1/\sqrt{4\pi}$ and
$Y_{10}(\widehat x)=\sqrt{3/(4\pi)}x_3/|x|$, and positive leading radial
coefficient at the origin. The Laguerre polynomials and positive constants
in Definition~\ref{def:li-trials} give, with these phases,
\begin{equation}\label{eq:lithium-binding-sources}
 p_{T,n}=\frac{1-P_{13}}{\sqrt2}
       [\phi_{100}(x_1)\phi_{100}(x_2)\phi_{n\ell_T0}(x_3)].
\end{equation}
For $S$ this identity uses
$L_{n-1}^{(1)}(y)=\sum_{j=0}^{n-1}(-1)^j\binom{n}{n-1-j}y^j/j!$;
for $P$ the valence radial polynomials are $1$ and $1-Qr/6$.
Orthogonality of the valence orbitals to the core and to each other makes
these sources orthonormal. They span the indicated discrete levels of
the filled-core space. Lemma~\ref{lem:li-physical-moments} places both
trials and sources in $D(\AtomH{3}{3})$. Their stated symmetries and the
reducing character of $\mathcal B_T$ therefore place them in $D(H_T)$.

Set $m_S=6$, $m_P=3$, and let
$P_{T,n}=|p_{T,n}\rangle\langle p_{T,n}|$ for $2\le n\le m_T$.
For every integer $n\ge2$ define
\[
 g_n=\frac Ct-\frac{1+1/(2\max(3,n)^2)}a-z
     =\frac{170037989}{937500000}-\frac4{3\max(3,n)^2}.
\]
Then $g_2=g_3=\beta-z>0.0332257$, and $g_n$ is nondecreasing.
Put $K_T=H_T-zI+\kappa P_{T,2}$. Since $\kappa=\epsilon_3-\epsilon_2$,
the rank-one term $\kappa P_{T,2}$ raises the comparison level of the
source with $n=2$ to the level $n=3$.
On the orthogonal complement of $p_{T,2},\ldots,p_{T,m_T}$,
Theorem~\ref{thm:hydrogen} gives the lower bound
$2\epsilon_1+\epsilon_{m_T+1}$ on the part with $N_1=2$, and
\eqref{eq:lithium-binding-core-hole} is stronger on the part with
$N_1\le1$. Hence
\begin{equation}\label{eq:lithium-binding-lift}
 K_T\ge g_{m_T+1}I+
       \sum_{n=2}^{m_T}(g_n-g_{m_T+1})P_{T,n}\ge g_2I>0.
\end{equation}
The variational identity
\[
 \langle f,K_T^{-1}f\rangle
 =\sup_{v\in D(K_T^{1/2})}
       \{2\operatorname{Re}\langle f,v\rangle-\|K_T^{1/2}v\|^2\}
\]
then yields
\begin{equation}\label{eq:lithium-binding-inverse}
 K_T^{-1}\le\frac1{g_{m_T+1}}I+
       \sum_{n=2}^{m_T}\left(\frac1{g_n}-\frac1{g_{m_T+1}}\right)P_{T,n}.
\end{equation}
This argument does not assume that $H_T$ commutes with the projections
$P_{T,n}$.

\emph{Bound on the rank-one term.}
Set $c_S=1.026$, $c_P=1.007$, $w_T=c_Tu_T$, and define
\[
\begin{gathered}
 \eta_T=(H_T-zI)w_T,\quad b_T=\langle p_{T,2},w_T\rangle,
 \quad e_T=\langle w_T,\eta_T\rangle,\quad d_T=\|\eta_T\|^2,\\
 v_{T,n}=\langle p_{T,n},\eta_T\rangle,\qquad j_T=1-\kappa b_T,
 \qquad \rho_T=p_{T,2}-K_Tw_T=j_Tp_{T,2}-\eta_T.
\end{gathered}
\]
All these scalar products are real, and $w_T\in D(K_T)$ by the domain
assertion above. Expanding the residual gives the exact identity
\[
 \langle p_{T,2},K_T^{-1}p_{T,2}\rangle
 =2b_T-e_T-\kappa b_T^2+
       \langle\rho_T,K_T^{-1}\rho_T\rangle.
\]
Using \eqref{eq:lithium-binding-inverse}, define the upper bound
\begin{equation}\label{eq:lithium-binding-score}
\begin{split}
 \mathcal S_T=\kappa\bigg[&2b_T-e_T-\kappa b_T^2
 +\frac{j_T^2-2j_Tv_{T,2}+d_T}{g_{m_T+1}}\\
 &+\sum_{n=2}^{m_T}\left(\frac1{g_n}-\frac1{g_{m_T+1}}\right)
                  (j_T\mathbf1_{n=2}-v_{T,n})^2\bigg].
\end{split}
\end{equation}
Thus $\kappa\langle p_{T,2},K_T^{-1}p_{T,2}\rangle\le\mathcal S_T$.
If $\mathcal S_T\le s_T<1$, Cauchy--Schwarz applied to
$K_T^{-1/2}p_{T,2}$ and $K_T^{1/2}f$ gives
$\kappa|\langle p_{T,2},f\rangle|^2\le s_T\langle f,K_Tf\rangle$
for every form-domain vector $f$. Subtraction of the rank-one term and
\eqref{eq:lithium-binding-lift} imply
\begin{equation}\label{eq:lithium-binding-sector-floor}
 H_T\ge\bigl[z+(1-s_T)g_2\bigr]I.
\end{equation}

\emph{Evaluation from the certified intervals.}
Lemma~\ref{lem:li-physical-moments} encloses in rational intervals the
inner products among the trial functions, the sources and the images of
the trial functions under the Hamiltonian. We call these inner products
moments. The lemma uses $h_T=(\AtomH{3}{3}+15/2)u_T$. Consequently, at
$z=-7.494$,
\[
 \eta_T=c_T(h_T-\delta u_T),\qquad\delta=0.006.
\]
Denote the moments that enter by
\[
 A_T=\langle u_T,h_T\rangle,\quad D_T=\|h_T\|^2,
 \quad N_T=\|u_T\|^2,\quad B_{T,n}=\langle p_{T,n},u_T\rangle,
 \quad V_{T,n}=\langle p_{T,n},h_T\rangle.
\]
They enter through the exact identities
\begin{equation}\label{eq:lithium-binding-recentering}
\begin{aligned}
 b_T&=c_TB_{T,2},&
 e_T&=c_T^2(A_T-\delta N_T),\\
 d_T&=c_T^2(D_T-2\delta A_T+\delta^2N_T),&
 v_{T,n}&=c_T(V_{T,n}-\delta B_{T,n}).
\end{aligned}
\end{equation}
No normalization of $u_T$ is introduced.

We now bound $\mathcal S_S$ and $\mathcal S_P$ using only the rational
endpoints of these intervals. Temporarily suppress $T$, and let subscripts
$-$ and $+$ on $A,D,N,B_n,V_n$ denote the endpoints printed in
Lemma~\ref{lem:li-physical-moments}. Set
\[
\begin{aligned}
 b_\pm&=cB_{2,\pm},& e_-&=c^2(A_--\delta N_+),\\
 d_+&=c^2(D_+-2\delta A_-+\delta^2N_+),&
 v_{n,\pm}&=c(V_{n,\pm}-\delta B_{n,\mp}),\\
 j_-&=1-\kappa b_+,& j_+&=1-\kappa b_-.
\end{aligned}
\]
These formulas give outward bounds by their coefficient signs. The
specified endpoints satisfy $b_->0$, $j_->0$, $v_{2,-}>0$ and
$j_--v_{2,+}>0$. Define
\[
\begin{gathered}
 F_T=2b_+-e_--\kappa b_-^2,\qquad
 R_T=j_+^2-2j_-v_{2,-}+d_+,\\
 a_{T,2}=j_+-v_{2,-},\qquad
 a_{T,n}=\max(|v_{n,-}|,|v_{n,+}|)\quad(3\le n\le m_T).
\end{gathered}
\]
Positivity of the coefficients in \eqref{eq:lithium-binding-score} gives
\[
 \mathcal S_T\le\kappa\left[F_T+\frac{R_T}{g_{m_T+1}}
 +\sum_{n=2}^{m_T}\left(\frac1{g_n}-\frac1{g_{m_T+1}}\right)a_{T,n}^2\right].
\]
Table~\ref{tab:lithium-binding-score} gives integer upper bounds for
$10^{15}$ times each term in these brackets. Each comparison uses just
the rational endpoints above and the displayed formula for $g_n$.
Equivalently, it is verified by multiplying by the positive denominators.

\begin{table}[ht]
\centering
\caption{Integer upper bounds for $10^{15}$ times the terms in the bound
for $\mathcal S_T$.
The row indexed by $n$ bounds
$(g_n^{-1}-g_{m_T+1}^{-1})a_{T,n}^2$.}
\label{tab:lithium-binding-score}
\begin{tabular}{lrr}
\hline
Term & $S$ & $P$\\
\hline
$F_T$ & 4740317261675618 & 2838404429685468\\
$R_T/g_{m_T+1}$ & 567896606970620 & 1791632727708472\\
$n=2$ & 20913699346983 & 123610754064044\\
$n=3$ & 62462513402733 & 139024913705375\\
$n=4$ & 1036687051373 & --\\
$n=5$ & 105796401819 & --\\
$n=6$ & 14991159233 & --\\
\hline
Sum & 5392747556008379 & 4892672825163359\\
\hline
\end{tabular}
\end{table}

The final strict comparisons are the integer identities
\[
\begin{aligned}
 27\cdot998656955\cdot10^6-5\cdot5392747556008379&=4958105>0,\\
 27\cdot906050524\cdot10^6-5\cdot4892672825163359&=22183205>0.
\end{aligned}
\]
Hence $\mathcal S_S<0.998656955$ and $\mathcal S_P<0.906050524$.
This endpoint calculation covers every combination of values in the
certified intervals. It requires no assumption on correlations between
them.

Take $s_* =0.998656955$, the larger of the two bounds.
Equation~\eqref{eq:lithium-binding-sector-floor} controls both remaining
sectors, and \eqref{eq:lithium-binding-complement} controls all other
orbital and parity sectors. The rotation argument includes every spin and
magnetic sector. Since $z+(1-s_*)g_2<z+g_2=\beta$, they give on the full
fermionic space
\[
 \AtomH{3}{3}\ge\bigl[z+(1-s_*)g_2\bigr]I.
\]
Finally,
\[
 (1-s_*)g_2>
 0.001343045\cdot0.0332257
 =0.0000446236102565>0.000044620,
\]
so $\AtomE{3}{3}>-7.493955380$, as asserted.
\end{proof}

\section{The lithium dianion}\label{sec:07-lithium-dianion}

We prove that a lithium nucleus does not bind five electrons. As for the
helium dianion, the proof applies
Proposition~\ref{prop:quadratic-removal}. The upper bound on the threshold
$\AtomE{4}{3}$ comes from Proposition~\ref{prop:lithium-upper}. The lemma
below supplies the exterior gaps. Positivity of the weighted form is the
computer-assisted Lemma~\ref{lem:li5-weighted-form} of
Appendix~\ref{sec:09-geometric-certificates}.

\begin{lemma}[Exterior gaps]\label{lem:lithium-dianion-exterior-gaps}
Set
\[
 U_0=-\frac{37431243}{5000000},\qquad
 (b_1,\delta_1)=\left(\frac{26}{25},\frac{129}{40}\right),\qquad
 (b_2,\delta_2)=\left(\frac{103}{50},\frac{3469}{5000}\right).
\]
Let $a\in\{1,2\}$ and let $u$ belong to the fermionic form domain of
$\AtomH{5}{3}$. If $u$ vanishes almost everywhere on $\{q_a\le b_a\}$,
then
\[
 \mathfrak q_{5,3}[u]-U_0\|u\|^2\ge\delta_a\|u\|^2.
\]
\end{lemma}

\begin{proof}
Let $\mathfrak h$ denote the Coulomb integral of
Set-up~\ref{setup:atoms} with $N=5$ and $Z=3$ on the full space
$H^1((\mathbb R^3)^5;\mathbb C^{32})$ without a symmetry restriction.
It agrees with $\mathfrak q_{5,3}$ on fermionic vectors. We apply
Lemma~\ref{lem:regional-bound} with $N=5$, $Z=3$, so that a core electron
contributes $-9/2$ and $A_j=3-\kappa-jR/(R+b)$. The three parameter
choices used are
\begin{equation}\label{eq:lithium-dianion-regional-values}
 \begin{aligned}
 M_0(26/25,26/25,25/39,5/3)&=\frac{25925}{6084},\\
 M_0(3/5,103/50,125/128,8/5)&=\frac{604295}{98304},\\
 M_1(103/50,103/50,50/103,2)&=\frac{131831}{21218}.
 \end{aligned}
\end{equation}
Indeed the corresponding $A_j$ are $428/351$, $1/2$ and $115/206$, so
the maximum in $M_j$ is attained at $h=2$ in each case, and the values
follow by rational arithmetic.

\emph{The first exterior gap.}
If $u=0$ on $\{q_1\le26/25\}$, then all five radii exceed $26/25$ on the
support of $u$. The first value in
\eqref{eq:lithium-dianion-regional-values} gives
\[
 \mathfrak q_{5,3}[u]-U_0\|u\|^2
 \ge\left(\frac{129}{40}
       +\frac{545603}{7605000000}\right)\|u\|^2.
\]

\emph{The second exterior gap.}
Suppose $u=0$ on $\{q_2\le b_2\}$.
Let $\theta(r)$ be zero for $r\le3/5$, affine from zero to $\pi/2$
on $[3/5,b_2]$, and equal to $\pi/2$ for $r\ge b_2$.
For $S\subset\{1,\ldots,5\}$ put
\[
 \chi_S=\prod_{i\in S}\cos\theta(r_i)
              \prod_{i\notin S}\sin\theta(r_i).
\]
Then $\sum_S\chi_S^2=1$, and the quadratic-form localization identity is
\[
 \mathfrak h[u]=\sum_S\mathfrak h[\chi_Su]
       -\frac12\int\sum_i|\theta'(r_i)|^2|u|^2.
\]
At most one radius lies below $b_2$ on the support of $u$. Hence the
localization error is at most
$\pi^2\|u\|^2/[8(b_2-3/5)^2]$, and $\chi_Su=0$ when $|S|\ge2$.
The term with $S=\varnothing$ has all five radii above $3/5$.
For $S=\{i\}$, the radius $r_i$ is below $b_2$ and the other four
are above $b_2$. The localized spinors are global $H^1$ functions. Their
vanishing conditions, sliced in the other variables, give the Dirichlet
traces required by Lemma~\ref{lem:regional-bound}. No symmetry of the
localized spinors is required.
The last two bounds in \eqref{eq:lithium-dianion-regional-values}, together
with
\[
 \frac{604295}{98304}<\frac{123}{20}<\frac{31}{5}
                      <\frac{131831}{21218},
\]
therefore give
\[
 \mathfrak q_{5,3}[u]
 \ge-\left(\frac{131831}{21218}
           +\frac{\pi^2}{8(b_2-3/5)^2}\right)\|u\|^2.
\]
Using $\pi<22/7$, the remaining comparisons are
\[
 \frac{131831}{21218}<\frac{310659}{50000},\qquad
 \frac{\pi^2}{8(b_2-3/5)^2}
 <\frac{151250}{261121}<\frac{14481}{25000},
\]
and
\[
 -U_0-\frac{310659}{50000}-\frac{14481}{25000}
 =\frac{3469143}{5000000}>\frac{3469}{5000}.
\]
This proves the second gap and completes the two cases.
\end{proof}

\begin{theorem}\label{thm:lithium-dianion}
Under Set-ups~\ref{setup:atoms} and~\ref{setup:execution},
$\AtomE{5}{3}=\AtomE{4}{3}$, and $\AtomH{5}{3}$ has no nonzero $L^2$
eigenfunction at any energy at or below $\AtomE{4}{3}$.
\end{theorem}

\begin{proof}
Use $U_0,b_a,\delta_a$ from
Lemma~\ref{lem:lithium-dianion-exterior-gaps}, and set
\[
 \beta=2,\qquad J=\{1,2\},\qquad
 \lambda_1=\frac{83}{250},\qquad \lambda_2=\frac{527}{1000}.
\]
Proposition~\ref{prop:lithium-upper} supplies the required upper bound on
the threshold:
\[
 \AtomE{4}{3}<-7.497020240<U_0.
\]
With $N=5$, $Z=3$, $U=U_0$ and $d_a=\delta_a$, let $B_a$ and
$M_{2,U_0}$ be the moment functions and weighted form defined in
Proposition~\ref{prop:quadratic-removal}. Its exterior hypotheses hold by
Lemma~\ref{lem:lithium-dianion-exterior-gaps}.
Lemma~\ref{lem:li5-weighted-form} in
Appendix~\ref{sec:09-geometric-certificates} uses precisely these constants
and moment functions, and gives
\[
 M_{2,U_0}[u]+\sum_{a=1}^2\lambda_a\int B_a(q_a)|u|^2
 \ge\frac1{100000}\|u\|^2
\]
for every compactly supported fermionic $u\in H^1$.
Thus all hypotheses of Proposition~\ref{prop:quadratic-removal} hold with
$\varepsilon=1/100000$. Its conclusion gives both the energy equality and
the exclusion of every $L^2$ eigenfunction at or below $\AtomE{4}{3}$.
\end{proof}

\section{Electron counts}\label{sec:08-counts}

This section completes the proof of Theorem \ref{thm:main}. We first treat every
electron count above the dianions (Proposition~\ref{prop:high-counts}).
Lieb's bound covers all of these cases except lithium with six electrons,
which needs a separate argument. We then combine the results of
Sections~\ref{sec:04-helium-dianion}--\ref{sec:07-lithium-dianion}
(Theorem~\ref{thm:main}).

We use Lieb's bound~\cite{lieb1984} in the following form, which includes
a possible eigenvalue at the removal threshold. See
\cite[Section~2.1, equations~(3)--(6)]{nam2012}.

\begin{theorem}[Lieb's ionization bound]\label{thm:lieb}
Let $N\geq2$ be an integer and $Z>0$.
If $\AtomE{N}{Z}$ is an eigenvalue of $\AtomH{N}{Z}$, then $N<2Z+1$.
\end{theorem}

\begin{proposition}\label{prop:high-counts}
Let $N\geq2$ be an integer and $Z>0$. Suppose either $Z=2$ and $N\geq5$,
or $Z=3$ and $N\geq6$.
Then $\AtomE{N}{Z}=\AtomE{N-1}{Z}$ and this energy is not an $L^2$
eigenvalue of $\AtomH{N}{Z}$.
\end{proposition}

\begin{proof}
Lieb's bound treats all cases except $(N,Z)=(6,3)$. For that case we
combine three ingredients. The first is a pointwise inequality for the
weighted electron repulsion. The second is Lieb's argument with a quadratic
weight, as in the proof of Proposition~\ref{prop:quadratic-removal}, which
bounds the mean radius of an eigenfunction. The third is an upper bound on
the repulsion energy from the virial theorem and the Pauli principle.

By Theorem~\ref{thm:hvz}, $\AtomE{N}{Z}\leq\AtomE{N-1}{Z}$, and a
strict inequality makes $\AtomE{N}{Z}$ a discrete eigenvalue.
Consequently, absence of a ground eigenvalue implies both conclusions.
Theorem~\ref{thm:lieb} gives this absence for $Z=2$, $N\geq5$, and for
$Z=3$, $N\geq7$.

\emph{The six-particle geometric inequality.}
For $X=(x_1,\ldots,x_6)\in(\mathbb R^3)^6$, put
\[
 R(X)=\sum_{i=1}^6 r_i,\qquad
 v(X)=\sum_{i<j}\frac{r_i^2+r_j^2}{d_{ij}}.
\]
We claim that, almost everywhere,
\begin{equation}\label{eq:counts-geometry}
 v(X)\geq\frac{2657}{800}R(X).
\end{equation}
Work away from the collision and zero-radius sets. For each pair $i<j$,
\begin{equation}\label{eq:counts-pair}
 \frac{r_i^2+r_j^2}{d_{ij}}
 \geq \frac{1223}{1600}(r_i+r_j)
 +\frac{153}{100}\frac{x_i\cdot x_j}{r_i+r_j}
 +\frac{189}{200}
   \frac{3(x_i\cdot x_j)^2-r_i^2r_j^2}{(r_i+r_j)^3}.
\end{equation}
To verify this, set $s=r_i+r_j$, $\theta=d_{ij}/s$,
$z=1-\theta^2$ and $t=4r_ir_j/s^2$.
The triangle inequalities give $0<\theta\leq1$ and $z\leq t\leq1$.
The difference between the two sides of \eqref{eq:counts-pair}, divided
by $s$, is
\[
 F(t)=\frac{1-t/2}{\theta}-\frac{1223}{1600}
 -\frac{153}{100}\left(\frac z2-\frac t4\right)
 -\frac{189}{200}\left(\frac{3z^2}{4}-\frac{3zt}{4}+\frac{t^2}{8}\right).
\]
This is concave in $t$, and its endpoint values satisfy
\begin{align*}
 800\theta F(1)
 &= (1-\theta)(3\theta-2)^2(63\theta^2+147\theta+100),\\
 1600\theta F(z)
 &=800\left(\theta-\frac{239}{400}\right)^2+\frac{23837}{600}
   +801\left(\theta-\frac23\right)^2\left(\theta+\frac43\right)
   +189\theta^3(1-\theta^2).
\end{align*}
Both are nonnegative, proving \eqref{eq:counts-pair}.

Write $I_3$ for the $3\times3$ identity matrix and
$\|\cdot\|_{\mathrm{HS}}$ for the Hilbert--Schmidt norm. Set
$\mathsf Q_i=\sqrt3\,x_ix_i^{\mathsf T}-r_i^2 I_3/\sqrt3$. Then
$\operatorname{tr}(\mathsf Q_i\mathsf Q_j)
=3(x_i\cdot x_j)^2-r_i^2r_j^2$ and
$\|\mathsf Q_i\|_{\mathrm{HS}}^2=2r_i^4$.
Expanding the squares in the following Laplace integrals gives
\begin{align*}
 0&\leq\int_0^\infty\left|\sum_{i=1}^6e^{-ur_i}x_i\right|^2\,du
   =\frac R2+2\sum_{i<j}\frac{x_i\cdot x_j}{r_i+r_j},\\
 0&\leq\int_0^\infty\frac{u^2}{2}
       \left\|\sum_{i=1}^6e^{-ur_i}\mathsf Q_i\right\|_{\mathrm{HS}}^2\,du
   =\frac R4+2\sum_{i<j}
       \frac{3(x_i\cdot x_j)^2-r_i^2r_j^2}{(r_i+r_j)^3}.
\end{align*}
Summing \eqref{eq:counts-pair} therefore gives
\[
 v\geq\left(5\frac{1223}{1600}
             -\frac{153}{400}-\frac{189}{1600}\right)R
   =\frac{2657}{800}R,
\]
as asserted.

\emph{A radius bound valid at threshold.}
Suppose that a normalized $\Psi\in\FermionSpace{6}$ satisfies
$\AtomH{6}{3}\Psi=E\Psi$, where $E=\AtomE{6}{3}$.
It belongs to the Coulomb form domain. Write
$\rho=|X|=(\sum_i r_i^2)^{1/2}$, and choose a smooth nonincreasing
$\chi:[0,\infty)\to[0,1]$ equal to one on $[0,1]$ and zero on
$[2,\infty)$. For $L>0$, set $\chi_L(X)=\chi(\rho/L)$,
$f_L=\chi_L\Psi$ and $K=\|\chi'\|_\infty$.
These cutoffs preserve antisymmetry.

For each label $i$, $r_i f_L$ is antisymmetric in the other five labels.
Since $E\leq\AtomE{5}{3}$, the quadratic form of the five-electron
Hamiltonian in these labels minus $E$ is nonnegative. The omitted
coordinate and its spin are integrated as parameters. Test the weak
eigenvalue equation
with $\rho^2\chi_L^2\Psi$ and split off these six nonnegative forms.
Using $\Delta\rho^2=36$ gives
\begin{align*}
 &\frac12\sum_{i=1}^6\int r_i^2|\nabla_i f_L|^2
       -9\|f_L\|^2+\int(v-3R)|f_L|^2\\
 &\qquad\leq\frac12\int
       \left(\rho^2|\nabla\chi_L|^2
              +2\chi_L X\cdot\nabla\chi_L\right)|\Psi|^2
 \leq2K^2\int_{\rho\geq L}|\Psi|^2.
\end{align*}
The last inequality uses $X\cdot\nabla\chi_L\leq0$ and
$\rho^2|\nabla\chi_L|^2\leq4K^2$ on the cutoff annulus.
All multipliers in the weak equation are bounded with bounded derivatives
and compact support, so the identity uses no moment assumption on $\Psi$.
Integration by parts, first for smooth functions and then by $H^1$
approximation on compact support, gives for each label $i$ and such a
function $f$
\[
 \int r_i^2|\nabla_i f|^2
 \geq\|x_i\cdot\nabla_i f\|^2
 =\left\|x_i\cdot\nabla_i f+\frac32f\right\|^2
   +\frac94\|f\|^2.
\]
Together with \eqref{eq:counts-geometry}, this yields
\[
 \frac{257}{800}\int R|f_L|^2
 \leq\frac94\|f_L\|^2+2K^2\int_{\rho\geq L}|\Psi|^2.
\]
Fatou's lemma and $f_L\to\Psi$ in $L^2$ now give
\begin{equation}\label{eq:counts-radius}
 0<S:=\int R|\Psi|^2\leq\frac{1800}{257}.
\end{equation}

\emph{Incompatible repulsion bounds.}
Define the finite expectations
\[
 T=\frac12\sum_{i=1}^6\int|\nabla_i\Psi|^2,\qquad
 U=\int\sum_{i=1}^6\frac{|\Psi|^2}{r_i},\qquad
 W=\int\sum_{i<j}\frac{|\Psi|^2}{d_{ij}}.
\]
Their finiteness follows from the Coulomb form domain and Hardy's
inequality. The fifteen pairs satisfy
\[
 \sum_{i<j}\frac1{d_{ij}}
 \geq\sum_{i<j}\frac1{r_i+r_j}
 \geq\frac{15^2}{5R}=\frac{45}{R}.
\]
Cauchy--Schwarz against the probability density $|\Psi|^2$, followed by
\eqref{eq:counts-radius}, gives
\begin{equation}\label{eq:counts-repulsion-lower}
 W\geq45\int R^{-1}|\Psi|^2\geq\frac{45}{S}
 \geq\frac{257}{40}.
\end{equation}

An elementary two-electron trial function bounds $T$ from below.
For $\alpha>0$ and $x\in\mathbb R^3$, set
$\phi_\alpha(x)=(\alpha^3/\pi)^{1/2}e^{-\alpha|x|}$.
The normalized determinant formed by pairing $\phi_\alpha$ with the
two orthonormal spin states has energy at $Z=3$ equal to
$\alpha^2-6\alpha+5\alpha/8$. Indeed, the angular average of
$|x-y|^{-1}$ at fixed radii $\xi,\eta>0$ is
$1/\max\{\xi,\eta\}$, and hence its
repulsion integral is
\[
 32\alpha^6\int_0^\infty \xi e^{-2\alpha\xi}
       \left(\int_0^\xi \eta^2e^{-2\alpha\eta}\,d\eta\right)\,d\xi
 =\frac{5\alpha}{8}.
\]
Choosing $\alpha=43/16$ and using Theorem~\ref{thm:hvz} successively gives
\[
 E\leq\AtomE{2}{3}\leq-\frac{1849}{256}<-\frac{25}{4}.
\]
The normalized dilations $\Psi_a(X)=a^9\Psi(aX)$, $a>0$, have energy
$a^2T+a(-3U+W)$, minimized at $a=1$. Thus
$2T-3U+W=0$, $E=-T$, and $T>25/4$.

By antisymmetry, each normalized spin orbital has occupation at most one.
Hence the one-particle density operator of $\Psi$ has trace six and lies
between zero and the identity. For each $\zeta>0$,
Theorem~\ref{thm:hydrogen} therefore gives
\[
 T-\zeta U\geq
       2\left(-\frac{\zeta^2}{2}\right)
       +4\left(-\frac{\zeta^2}{8}\right)
       =-\frac32\zeta^2.
\]
Optimizing in $\zeta$ yields $U\leq\sqrt{6T}$.
Put $\tau=\sqrt T>5/2$. Since $3\sqrt{3/2}<15/4$,
\[
 W=3U-2T\leq2\tau\left(3\sqrt{\frac32}-\tau\right)
   <2\tau\left(\frac{15}{4}-\tau\right)<\frac{25}{4};
\]
the last quadratic is decreasing for $\tau\geq5/2$ and equals $25/4$
at $\tau=5/2$. This contradicts \eqref{eq:counts-repulsion-lower}.
Thus the six-electron ground energy is not an eigenvalue, and HVZ gives
the remaining equality $\AtomE{6}{3}=\AtomE{5}{3}$.

\emph{Proof of Theorem \ref{thm:main}:}
Theorems~\ref{thm:helium-monoanion} and~\ref{thm:helium-dianion} give
$\AtomE{3}{2}=\AtomE{4}{2}=\AtomE{2}{2}$ and exclude eigenfunctions
at or below this energy for three and four electrons.
Proposition~\ref{prop:high-counts} gives
$\AtomE{N}{2}=\AtomE{N-1}{2}$ for every $N\geq5$ and excludes an
eigenfunction at that energy. Induction proves
$\AtomE{N}{2}=\AtomE{2}{2}$ for all $N\geq3$.
Theorem~\ref{thm:lithium-dianion} similarly starts the lithium induction
at $\AtomE{5}{3}=\AtomE{4}{3}$, including threshold exclusion, and
Proposition~\ref{prop:high-counts} supplies every $N\geq6$.
Hence $\AtomE{N}{3}=\AtomE{4}{3}$ for all $N\geq5$, with no
eigenfunction at that energy. Since no eigenvalue can lie below the
spectral infimum, these statements give both asserted kernel exclusions.

\emph{Strict binding and the counts.}
Theorem~\ref{thm:hydrogen} and Lemma~\ref{lem:helium-neutral-cap} give
\[
 \AtomE{2}{2}<-\frac{29}{10}<-2=\AtomE{1}{2}<\AtomE{0}{2}=0.
\]
The preceding equalities exclude every $N\geq3$ from the helium
strict-binding set. That set is exactly $\{1,2\}$, so
$\AtomCount{2}=2$.
Propositions~\ref{prop:lithium-lower} and~\ref{prop:lithium-upper} give
\[
 \AtomE{3}{3}-\AtomE{4}{3}
 >(-7.493955380)-(-7.497020240)=0.003064860.
\]
Thus four belongs to the lithium strict-binding set, whereas the energy
equalities exclude every $N\geq5$. Its supremum is therefore four,
irrespective of which smaller electron counts belong to that set.
\end{proof}

\StartTechnicalAppendices
\section{Geometric and radial certificates}\label{sec:09-geometric-certificates}

This appendix proves Lemma~\ref{lem:li5-weighted-form}, the positivity of
the weighted form that Section~\ref{sec:07-lithium-dianion} uses for the
lithium dianion. We first fix the conventions for the computer-assisted
checks. As in the introduction, a certificate is finite data from which a
program verifies a stated inequality. We also call such data a witness. An
exact reader is a program that checks a certificate in exact arithmetic.

The finite witnesses, polynomial coefficient lists, exact readers and completed
execution records used below are retained in the accompanying code/data
release. We identify each dataset by its mathematical contents. The checks
use exact integers and rationals, including signed floor division. A finite
binary64 input denotes its exact dyadic value. Either signed zero denotes
zero, and nonfinite inputs are rejected. Write $\operatorname{rn}_{64}$
for nearest binary64 rounding with even ties, followed by this exact
interpretation. Integer power comparisons certify
all radical enclosures. Locally, Set-up~\ref{setup:execution} means faithful
Python integer and rational operations, binary decoding, decompression,
file operations and execution records, with assertions enabled and identical
input bytes throughout each composed execution. Hashes identify artifacts.
They are not substitutes for byte preservation or successful evaluation.
The numerical accuracy of the witness-generating program is not used.

\subsection{The five-electron weighted form}

Several radial estimates below use the following square identity. For
$0\le l<u\le\infty$, a real function $b$ that is locally Lipschitz on
$(l,u)$, a real potential $V$, and $z\in H^1_{\mathrm{loc}}$ on $(l,u)$
for which the boundary terms exist,
\begin{equation}\label{eq:geometric-certificates-square}
 \int_l^u\left(\frac{|z'|^2}{2}+V|z|^2\right)
 =\frac12\int_l^u|z'-bz|^2
 +\int_l^u\left(V-\frac{b'+b^2}{2}\right)|z|^2
 +\frac12[b|z|^2]_l^u.
\end{equation}
It follows by expanding the square and integrating its real cross term,
so it also holds for complex $z$.

\begin{definition}\label{def:geometric-certificates-lithium-fields}
Let $h_s,h_p$ interpolate affinely the triples in
Table~\ref{tab:geometric-certificates-li-fields}, with constant continuation
at both ends. The entries of that table are integers and specify
$(1000r,1000h_s(r),1000h_p(r))$ exactly. Put
$p(r)=r^2+2$ and $\theta=27/100$.
For $\ell=0,1,\ldots$, let $K_\ell$ be the operator of the closed form
\[
 k_\ell[z]=\frac12\int_0^\infty p|z'|^2+
 \int_0^\infty\left[-\frac18-\frac6r+
            \frac{73\ell(\ell+1)p}{200r^2}\right]|z|^2
\]
on $\{z\in H^1_0(0,\infty):\int r^2|z'|^2<\infty\}$.
The trace at zero is zero, and the radial space has no spin factor.
\end{definition}

\begin{table}[ht]
\centering\small
\caption{Exact lithium radial fields. Read each group of three columns
from top to bottom, then pass to the next group.}
\label{tab:geometric-certificates-li-fields}
\begin{tabular}{rrr|rrr|rrr}
$1000r$&$1000h_s$&$1000h_p$&$1000r$&$1000h_s$&$1000h_p$&$1000r$&$1000h_s$&$1000h_p$\\\hline
25&0&0&1800&5791&5742&7200&7280&7120\\
88&175&180&2000&6059&5984&8100&7240&7099\\
150&356&347&2200&6264&6195&9000&7175&7029\\
285&733&753&2400&6452&6341&10500&7036&6913\\
420&1278&1255&2700&6667&6514&12000&6870&6748\\
570&1956&1933&3000&6807&6647&15000&6480&6374\\
720&2650&2655&3350&6919&6797&18000&6045&5966\\
860&3281&3287&3700&6976&6953&22000&5429&5376\\
1000&3851&3857&4200&7099&6959&26000&4828&4800\\
1125&4287&4310&4700&7182&7030&43000&2330&2318\\
1250&4676&4666&5250&7239&7086&60000&-433&-593\\
1425&5086&5092&5800&7271&7110&130000&-11484&-11390\\
1600&5451&5429&6500&7289&7129&200000&-23058&5000
\end{tabular}
\end{table}

\begin{lemma}\label{lem:geometric-certificates-lithium-radial}
For the operators and fields of Definition~\ref{def:geometric-certificates-lithium-fields},
\[
 K_0-h_s\ge-10.624,\qquad
 \NegIndex(K_0-h_s+7.793)\le1,\qquad
 \NegIndex(K_0-h_s+6.995)\le2,
\]
and, for every integer $\ell\ge1$,
\[
 K_\ell-h_p\ge-7.119,\qquad K_\ell-h_s\ge-7.280.
\]
\end{lemma}

\begin{proof}
We give the differential certificates for the first, second and angular-one
levels, and an explicit two-zero comparison for the third level.
For a field $h\in\{h_s,h_p\}$ and a level $e$, multiplication by $\sqrt p$
on the compact smooth radial core gives the potential
\begin{equation}\label{eq:geometric-certificates-li-potential}
 W_{e,\ell,h}=
 \frac{-1/8-h-e-6/r}{p}+\frac1{p^2}
                   +\frac{73\ell(\ell+1)}{200r^2}.
\end{equation}
The resulting form is $\int(|y'|^2/2+W_{e,\ell,h}|y|^2)$ on $H^1_0$.
Both forms have the compact smooth core, by Hardy's inequality and cutoff
at zero and infinity. The multiplication is a bijection on that core.
Approximation of negative finite-dimensional subspaces as in the preceding
proof shows equality of their negative indices. No bounded similarity on
the full $L^2$ spaces is asserted.

\emph{Endpoint and polynomial data.}
Set $r_*=1/40$ and $R_*=200$.
On $(0,r_*)$ both fields vanish, and
$W_{e,\ell,h}>-3/r+73\ell(\ell+1)/(200r^2)$ at the levels used below.
The positive function $r^\mu(1-3r/\mu)$ with $\mu=1$ for $\ell=0$
and $\mu=9/5$ for $\ell=1$ gives the respective origin trace coefficients
$680/37$ and $808/23$ through
\eqref{eq:geometric-certificates-square}. On $r\ge200$ the $s$ tests
satisfy $r^2W>28$, and the $p$ test at $e=-7.119$ satisfies
$r^2W>63/25$. These follow by inserting the constant end values
$h_s=-23.058$, $h_p=5$ in \eqref{eq:geometric-certificates-li-potential}
and using $r^2/p>999/1000$, $6r/p\le3/100$.
The tail functions $r^{-7}$ and $r^{-9/5}$ give trace coefficients
$7/400$ and $9/2000$, respectively.

Here is the finite algebraic test for the lithium radial datasets.
On a cell $[l,u]$ set $\delta=u-l$, $t=(r-l)/\delta$,
$J=r^2p^2$ and $H=2JW_{e,\ell,h}$.
Each cell contains no interior field knot. There are two types of barrier:
\begin{align*}
 b=P(t)/r:&\quad R_Q=H-p^2[(r/\delta)P'-P+P^2],\qquad
 W-\tfrac12(b'+b^2)=R_Q/(2J),\\
 b=F'(t)/(\delta F(t)):&\quad R_F=HF-JF''/\delta^2,\qquad
 W-\tfrac12(b'+b^2)=R_F/(2JF).
\end{align*}
The fixed polynomial coefficients are in $10^{-18}\mathbb Z$ and their
cell endpoints are in $10^{-6}\mathbb Z$. The accompanying complete
coefficient lists prove positivity of $R_Q$, or of both $F,R_F$, using
identities of the form
\begin{equation}\label{eq:geometric-certificates-positive-polynomial}
 D T(t)=c+\sum_{a_k\ge0}a_kt^k
                   +\sum_{a_k<0}(-a_k)(1-t^k),\qquad D,c>0.
\end{equation}
All quantities are integers after clearing denominators. Coefficient
convolution and differentiation check the identity. Each summand on its
right is nonnegative on $[0,1]$. This gives a positive residual on the
whole cell, without a rounding error or a sampled sign test.

The fixed lists have the coverage in
Table~\ref{tab:geometric-certificates-lithium-radial-cells} and the
junction properties described below.
\begin{table}[ht]
\centering\small
\caption{Polynomial cells for the lithium radial bounds.}
\label{tab:geometric-certificates-lithium-radial-cells}
\begin{tabular}{cclrr}
field&$\ell$&level and interval&type&cells\\\hline
$h_s$&0&$-10.624$, $[1/40,200]$&$Q$&63\\
$h_s$&0&$-7.793$, $[1/40,97/100]$&$F$&17\\
$h_s$&0&$-7.793$, $[98/100,200]$&$F$&44\\
$h_p$&1&$-7.119$, $[1/40,200]$&$Q$&69
\end{tabular}
\end{table}
The $Q$ rows match the endpoint values of $rb$, and hence of $b$.
For the $F$ rows the complete rational junction list gives
$b(l-)-b(l+)\ge0$. Such downward jumps contribute nonnegative traces
in \eqref{eq:geometric-certificates-square}.
At the right endpoint the values of $200b(200)$ are, in the order
ground $s$, right-hand second $s$, and $p$,
\[
 \frac{1056766439842756911}{125000000000000000},\qquad
 \frac{655514571348203063000000000}{81169011805581996247117017},\qquad
 \frac{4352114208735658733}{10^{18}}.
\]
All are positive and attach to the positive tail traces.
For the $p$ rows the initial value is
$r_*b(r_*)=1756521739130434782/10^{18}\le202/115
=2r_*(808/23)$. For the left-hand second $s$ rows the initial value
is at most $34/37=2r_*(680/37)$.

The ground $s$ certificate also contains a degree-$10$ origin polynomial
$g$ with $g(0)=0$, $g'(0)=1$, $g''(0)=-6$.
Its two identities \eqref{eq:geometric-certificates-positive-polynomial}
certify positivity of $g(r_*t)/(r_*t)$ and of
\[
 \frac{N(r_*t)g(r_*t)-D_0(r_*t)g''(r_*t)}{t^2},\qquad
 N(r)=2rp(r)(10499/1000)-12p(r)+2r,\quad D_0(r)=rp(r)^2.
\]
The numerator is divisible by $t^2$. Since $N=2D_0W_{-10.624,0,h_s}$,
these identities give the required origin differential inequality.
The listed rational endpoint comparison is
$r_*g'(r_*)/g(r_*)>925444130490188736/10^{18}$, the initial core value.
It is a downward junction, so the origin attaches without a negative trace.

For the second $s$ level put $r_c=97/100$ and impose $y(r_c)=0$.
The right-side seed is a degree-$10$ polynomial $g_c(x)$, $x=r-r_c$,
on $0\le x\le1/100$,
with $g_c(0)=0$, $g_c'(0)=1$. Its two retained positive identities concern
$g_c(t/100)/(t/100)$ and
\[
 \frac{H(97/100+t/100)g_c(t/100)
              -J(97/100+t/100)g_c''(t/100)}t.
\]
They prove a positive function and a nonnegative differential residual,
and the first right-side junction is downward. At the cut there is no
boundary debit: for $y(r_c)=0$,
$|y(r_c+x)|^2/x\le\int_{r_c}^{r_c+x}|y'|^2\to0$, while
$g_c'/g_c=1/x+O(1)$. Hardy's inequality also controls the square term.
Thus the two sides give nonnegativity on this single trace kernel.

These identities, all coefficients of the two seeds, and every junction
comparison are the fixed lithium radial certificate data in the code/data
release. The checks just described involve the complete lists, of lengths
$63,17,44,69$, and their seed identities. Summation of
\eqref{eq:geometric-certificates-square} proves the ground $s$ and $p$
floors and the second $s$ index bound. The latter follows because a
two-dimensional negative space would meet the one-trace kernel nontrivially.

\emph{The third $s$ level.}
Define
\[
 V_*(r)=\frac{r-27}{r(r+3)^2},\qquad
 g_*(r)=\frac{r(10r^2-45r+27)}{(r+3)^4},\qquad
 E_*(r)=\frac{47}{8}+\frac{27r-29}{(r+3)^2}+\frac1{r^2+2}.
\]
Direct differentiation gives $-g_*''/2+V_*g_*=0$.
Its only positive zeros are $(45\pm3\sqrt{105})/20$.
The square identity on the three intervals between these zeros proves
nonnegativity on the kernel of the two traces, hence index at most two.
Moreover $p(W_{-7,0,h_s}-V_*)=E_*-h_s$.
The exact bounds in Table~\ref{tab:geometric-certificates-lithium-third},
obtained from the field knots, prove $E_*-h_s\ge1/200$ on the entire half-line.
\begin{table}[ht]
\centering\small
\caption{Bounds for the third lithium $s$ level.}
\label{tab:geometric-certificates-lithium-third}
\begin{tabular}{c|cc}
interval&upper bound for $h_s$&lower bound for $E_*$\\\hline
$[0,57/100]$&$489/250$&$191/72$\\
$[57/100,5/4]$&$1169/250$&$191/40$\\
$[5/4,2]$&$6059/1000$&$49/8$\\
$[2,3]$&$6807/1000$&$55/8$\\
$[3,9]$&$7289/1000$&$527/72$\\
$[9,12]$&$287/40$&$2587/360$\\
$[12,18]$&$687/100$&$55/8$\\
$[18,22]$&$1209/200$&$51/8$\\
$[22,\infty)$&$5429/1000$&$47/8$
\end{tabular}
\end{table}
For the lower bounds, discard $1/p$ and use
$((27r-29)/(r+3)^2)'=(139-27r)/(r+3)^3$. Its minimum on a finite interval
is at an endpoint. For the first and last rows use respectively
$(27r-29)/(r+3)^2\ge-29/9$ and $\ge0$.
Therefore $W_{-6.995,0,h_s}\ge V_*$, which proves the stated index bound.
Finally the knotwise maximum of $h_s-h_p$ is $.161$, so
$K_1-h_s\ge-7.119-.161=-7.280$.
Increasing $\ell\ge1$ adds a nonnegative centrifugal term and proves the
remaining assertions.
\end{proof}

\begin{lemma}[Five-electron weighted form]\label{lem:li5-weighted-form}
Assume Set-up~\ref{setup:execution} for the specified Li5
certificate executions. Set $U_0=-37431243/5000000$ and
\[
 (\omega_1,b_1,\delta_1)=(83/250,26/25,129/40),\qquad
 (\omega_2,b_2,\delta_2)=(527/1000,103/50,3469/5000).
\]
Write $s_+=\max(s,0)$ for real $s$. For $t\ge0$ and $a\in\{1,2\}$ put
$B_a(t)=(t-b_a)_+^2-\min(t/b_a,1)/(2\delta_a)$.
For $x=(x_1,\ldots,x_5)$ set $r_i=|x_i|$, $d_{ij}=|x_i-x_j|$,
let $q_1\le\cdots\le q_5$ be the ordered radii, and put
$V(q)=\omega_1B_1(q_1)+\omega_2B_2(q_2)$.
Then every compactly supported antisymmetric
$u\in H^1((\mathbb R^3)^5;\mathbb C^{32})$ satisfies
\begin{multline*}
 \frac12\sum_{i=1}^5\int(r_i^2+2)|\nabla_i u|^2+
 \int\left[
 \sum_{i<j}\frac{r_i^2+r_j^2+2}{d_{ij}}
 -3\sum_{i=1}^5\left(r_i+\frac2{r_i}\right)\right]|u|^2\\
 +\int\left[-\frac{15}{2}-2U_0+V(q)\right]|u|^2
 \ge\frac1{100000}\|u\|^2.
\end{multline*}
All integrals are over $(\mathbb R^3)^5$ and sum spin components;
antisymmetry exchanges positions and spins simultaneously.
\end{lemma}

\begin{proof}
We prove the angular supports and their exact finite verification, close
the unbounded radius regions, and combine the resulting scalar inequalities
with Lemma~\ref{lem:geometric-certificates-lithium-radial}.
Use the fields, $p$ and $\theta$ of
Definition~\ref{def:geometric-certificates-lithium-fields}. At positive
ordered radii define the full angular form
\begin{equation}\label{eq:geometric-certificates-li-angular}
 \mathcal A(q)=\frac\theta2\sum_{i=1}^5(1+2/q_i^2)L_i^2
 +\sum_{i<j}\frac{2+q_i^2+q_j^2}{|q_i n_i-q_j n_j|}
 -3\sum_iq_i,
 \qquad L_i^2=-\Delta_{S^2,i}.
\end{equation}
Here $n_i\in S^2$ and, in the following angular calculations, write
$y_i=q_in_i$ and $d_{ij}^*=|y_i-y_j|$.
Its domain is the angular $H^1$ space with arbitrary spin components and
finite nonnegative Coulomb integral. No symmetry restriction is imposed
at this stage. Put
\[
 e=-43.953,\qquad e_s=-43.834,\qquad c_*=e-2U_0-15/8,
 \qquad \varepsilon_*=1/100000.
\]

\emph{Scalar geometry.}
We first establish the two inexpensive supports used in the finite check.
For ordered radii let
$\mathcal V_5=\sum_{i<j}(q_i^2+q_j^2)/d_{ij}^*$ and
$\mathcal W_5=\sum_{i<j}(d_{ij}^*)^{-1}$. Then
\begin{equation}\label{eq:geometric-certificates-cheap}
 \mathcal V_5-3\sum_iq_i\ge\sum_i a_i^*q_i,
 \qquad \mathcal W_5\ge\sum_{i=2}^5 t_i^*/q_i,
\end{equation}
where
\[
 a^*=(-231/100,-231/100,7/50,7/50,7/50),\qquad
 t^*=(0,1/2,154/125,971/500,53/20).
\]
Here is an algebraic proof of the constants. For positive $C,\lambda,d$,
\begin{equation}\label{eq:geometric-certificates-coulomb-tangent}
 \frac Cd-\frac32\lambda C^{2/3}+\frac12\lambda^3d^2
 =\frac{\lambda^3(d-C^{1/3}/\lambda)^2(d+2C^{1/3}/\lambda)}{2d}
 \ge0.
\end{equation}
Choose weights $\xi_i=829/1000$ for the first two radii and $767/1000$
for the other three. For a pair put $\zeta=\xi_i\xi_j$,
$z=(q_j-q_i)/(q_i+q_j)$, and $\lambda^3=4\zeta^3/(q_i+q_j)$.
The pair bound is
\[
 (q_i+q_j)\{3\zeta/2-\zeta^3+\mathcal F_\zeta(z)\}
 +\frac{4\xi_i^3\xi_j^3}{q_i+q_j}y_i\cdot y_j,
 \quad
 \mathcal F_\zeta(z)=\tfrac32\zeta[(1+z^2)^{2/3}-1]-\zeta^3z^2.
\]
The kernel square
$\int_0^\infty|\sum_i\xi_i^3e^{-tq_i}y_i|^2dt\ge0$
bounds the summed second term below by $-\sum_i\xi_i^6q_i$.
Also
\[
 \mathcal F_\zeta''(z)=2\zeta
  [(1+z^2/3)(1+z^2)^{-4/3}-\zeta^2]\ge0,
\]
because $\zeta^2<1/2<4/(3\,2^{4/3})$.
Use its tangent at $0$ within a weight group and at $31/40$ between
groups. With $A_*=.687241$, $B_*=.588289$, $\zeta_*=.635843$ and
$R_*=(2561/1600)^{1/3}$, the cross-group coefficients are
\[
 L_-=-\frac{1121\zeta_*}{3200R_*}+\frac{1841}{1600}\zeta_*^3,
 \qquad
 L_+=\frac{8799\zeta_*}{3200R_*}-\frac{3119}{1600}\zeta_*^3.
\]
The rational cube brackets $1.169<R_*<1.1699$ give
$.5435<\zeta_*/R_*<.544$. Also
$.257<\zeta_*^3<.2571$, $A_*^3<.325$, $B_*^3<.2036$.
Thus $L_->.105140625$ and $L_+>.99327084375$.
The inner coefficients of $\mathcal V_5$ exceed
$3A_*/2-2A_*^3+3L_->.696283375$, and the outer coefficients exceed
$3B_*-3B_*^3+2L_+>3.1406086875$. This proves the first bound in
\eqref{eq:geometric-certificates-cheap}.

For the second, put
$c(z)=\min\{1,[2(1-z)]^{-1/2}\}$ on $[-1,1)$ and $c(1)=1$.
The maximum of $1+t^2-2tz$ on $0\le t\le1$ is
$\max(1,2(1-z))$, so
$(d_{ij}^*)^{-1}\ge\min(q_i^{-1},q_j^{-1})c(n_i\cdot n_j)$.
For $2\le\nu\le5$, the tangent to $[2(1-z)]^{-1/2}$ at
$z=-1/(\nu-1)$ lies below $c$: its maximum is
$\tfrac32\sqrt{(\nu-1)/(2\nu)}\le1$.
For $\nu$ unit vectors, $\sum_{i<j}n_i\cdot n_j\ge-\nu/2$.
Summing this tangent yields $\binom\nu2\sqrt{(\nu-1)/(2\nu)}$.
Rational lower bounds for these four values are
$1/2,433/250,1837/500,1581/250$. Squaring verifies them.
Integrating over the sets $\{i:q_i^{-1}>t\}$ gives their successive
increments divided by $q_2,q_3,q_4,q_5$, which are exactly $t_i^*$.

On a box $Q=\prod_i[l_i,h_i]$, $0\le l_i<h_i$, let
$x_i^*=(l_i+h_i)/2$ and $k_i=\theta(1+2/h_i^2)$.
The two cheap supports for \eqref{eq:geometric-certificates-li-angular}
are consequently
\begin{equation}\label{eq:geometric-certificates-cheap-box}
 \sum_i a_i^*q_i+2\sum_{i=2}^5t_i^*/h_i,
 \qquad
 \sum_i a_i^*q_i+2\sum_{i=2}^5t_i^*(2/x_i^*-q_i/(x_i^*)^2).
\end{equation}
The reciprocal tangent is valid because its error is
$(q_i-x_i^*)^2/(q_i(x_i^*)^2)\ge0$.

\emph{Angular recovery inequalities.}
We record the form estimates that justify the remaining supports. For a
positive diagonal matrix $\mathsf D=\operatorname{diag}(d_i)$ and symmetric
$\mathsf A$, write
\[
 T_{\mathsf D}=\tfrac12\sum_i d_i L_i^2,\qquad
 U_{\mathsf A}=\tfrac12\sum_{i,j}\mathsf A_{ij}n_i\cdot n_j.
\]
For any real matrix $\mathsf B$, tangent vector fields
$\mathsf X_i=d_i^{-1}(I_3-n_in_i^T)\sum_j\mathsf B_{ij}n_j$ give
\begin{equation}\label{eq:geometric-certificates-matrix-completion}
 \mathsf A-\mathsf B-\mathsf B^T-\mathsf B^T\mathsf D^{-1}\mathsf B\ge0
 \quad\Longrightarrow\quad T_{\mathsf D}+U_{\mathsf A}\ge\operatorname{tr}\mathsf B.
\end{equation}
For a smooth angular spinor $\chi$, expand $\frac12\sum_i d_i\int|\nabla_i\chi+\mathsf X_i\chi|^2$.
Integration by parts gives
$\sum_i d_i\operatorname{div}_i\mathsf X_i
=2\operatorname{tr}\mathsf B-\sum_{ij}(\mathsf B+\mathsf B^T)_{ij}n_i\cdot n_j$,
and the tangent projections have norm at most one. The remaining matrix
contraction is nonnegative by applying its positive semidefiniteness
to each Cartesian component of the $n_i$. Density gives the inequality
for the entire angular form domain.

Two refinements will also be used. If $\mathsf A\ge0$, $t>0$ and
$\Lambda\ge\lambda_{\max}(\mathsf D^{-1/2}\mathsf A\mathsf D^{-1/2})$,
the symmetric choice $\mathsf B=t\mathsf A$, retaining the normal-component squares, gives
\begin{equation}\label{eq:geometric-certificates-collective}
 T_{\mathsf D}+U_{\mathsf A}\ge t\operatorname{tr}\mathsf A
       -\frac{\operatorname{tr}\mathsf D}{8t^2}(2t+t^2\Lambda-1)_+^2.
\end{equation}
To verify the penalty, write $U=U_{\mathsf A}\ge0$.
The square expansion is bounded below by
$t\operatorname{tr}\mathsf A+(1-2t-t^2\Lambda)U
 +2t^2U^2/\operatorname{tr}\mathsf D$.
Here $\mathsf A\mathsf D^{-1}\mathsf A\le\Lambda\mathsf A$ and weighted Cauchy--Schwarz bounds
the retained normal squares. Minimizing this quadratic for $U\ge0$
proves \eqref{eq:geometric-certificates-collective}.

For $\rho_i\ge0$, $\sum_i\rho_i\le1$, and $0\le t_i^2\le d_i/2$,
one has
\begin{equation}\label{eq:geometric-certificates-conditional}
 T_{\mathsf D}+U_{\mathsf A}\ge\sum_i(2t_i\sqrt{\rho_i\mathsf A_{ii}/2}-t_i^2),
 \qquad t_i\ge0.
\end{equation}
For a normalized slice in the $i$th angular variable let
$m_i=|\langle n_i\rangle|<1$.
Conditional averaging of a positive Gram form gives
$\langle U_{\mathsf A}\rangle\ge\mathsf A_{ii}(1-m_i^2)/2$.
Integration by parts against a coordinate on $S^2$, followed by
Cauchy--Schwarz, gives
$\int|\nabla_i\chi|^2\ge m_i^2/(1-m_i^2)$ on the normalized slice.
Set $v=1-m_i^2$. The contribution with weight $\rho_i$ is at least
$(\rho_i\mathsf A_{ii}/2)v+(d_i/2)(v^{-1}-1)$.
For $0<v\le1$ its minimum is $y$ if $y\le k$, and
$2\sqrt{ky}-k$ if $y\ge k$, where $y=\rho_i\mathsf A_{ii}/2$, $k=d_i/2$.
Both expressions are at least $2t_i\sqrt y-t_i^2$ when $t_i^2\le k$.
The weights spend at most all of $U_{\mathsf A}$, proving the claim after integrating
the slices. Zero conditional mass contributes zero.

\emph{Quadratic supports on a radius box.}
Choose rational $\lambda_{ij}>0$ and a symmetric rational $M\ge0$ with
$M_{ij}=\lambda_{ij}^3$ off the diagonal. Put
$\eta_i=(M_{ii}+\sum_{j\ne i}M_{ij})/2$,
$u_{ij}=(2+(x_i^*)^2+(x_j^*)^2)^{1/3}$, and choose rational
\[
 0\le\eta_{ij}\le
 \frac{\lambda_{ij}}{3(2+h_i^2+h_j^2)^{1/3}}.
\]
The common part of the support is
\begin{align}
 P_0(q)={}&\sum_{i<j}\Bigl\{
 \tfrac32\lambda_{ij}u_{ij}^2+
 \frac{2\lambda_{ij}}{u_{ij}}
     [x_i^*(q_i-x_i^*)+x_j^*(q_j-x_j^*)]\nonumber\\
 &\hspace{20mm}+\eta_{ij}[(q_i-x_i^*)^2+(q_j-x_j^*)^2]\Bigr\}
 -\sum_i\eta_iq_i^2-3\sum_iq_i.
 \label{eq:geometric-certificates-common-support}
\end{align}
The Hessian of $\tfrac32\lambda(2+|z|^2)^{2/3}$ is at least
$\tfrac{2\lambda}{3}(2+|z|^2)^{-1/3}I$.
Taylor's formula on the pair rectangle proves its quadratic lower bound
in \eqref{eq:geometric-certificates-common-support}.
The negative distance squares in
\eqref{eq:geometric-certificates-coulomb-tangent} sum to
$U_{RMR}-\sum_i\eta_iq_i^2$, where $R=\operatorname{diag}(q_i)$.
The remaining form is therefore a positive Gram potential with the
reserved angular kinetic energy. Add one of the following three recoveries.

The conditional recovery chooses $\rho_i\ge0$, $\sum_i\rho_i\le1$ and
$t_i\ge0$, $t_i^2\le k_i/2$, and adds
\[
 \sum_i[2t_i\sqrt{\rho_iM_{ii}/2}\,q_i-t_i^2].
\]
This is \eqref{eq:geometric-certificates-conditional}. It uses all reserved
angular kinetic energy and no pair recovery.

For the collective recovery choose $0<\alpha\le1$, $t>0$, and a positive
vector $z^*$, all rational. Put
$y_i^*=h_i/\sqrt{k_i}$ and $\mathsf C_{ij}=M_{ij}y_i^*y_j^*$.
Choose a rational $\Lambda$ bounding either $\operatorname{tr}\mathsf C$ or
$\max_i(\mathsf Cz^*)_i/z_i^*$, and set $v_*=2t+t^2\Lambda/\alpha-1$.
If every $l_i>0$, choose
\[
 P_{\rm en}\ge
 \frac{\alpha\sum_i\theta(1+2/l_i^2)}{8t^2}(v_*)_+^2;
\]
if some $l_i=0$, require $v_*\le0$ and put $P_{\rm en}=0$.
Add $t\sum_i M_{ii}q_i^2-P_{\rm en}$.
The matrix $\mathsf C$ is nonnegative entrywise and positive semidefinite.
Its largest eigenvalue is bounded by its trace and by the displayed
positive-vector bound: apply the eigenvector equation at an index
maximizing the absolute component divided by $z_i^*$.
The function $r/\sqrt{\theta(1+2/r^2)}$ is increasing, so the same
eigenvalue bound holds at every point of the box. Formula
\eqref{eq:geometric-certificates-collective} with the actual kinetic
diagonal $\alpha\operatorname{diag}(\theta(1+2/q_i^2))$ proves this
recovery. When a lower endpoint is zero, the verified inequality
$v_*\le0$ removes the penalty without an infinite endpoint estimate.

For the affine recovery choose $0<\alpha\le1$ and any rational matrix
$F$ satisfying, with $X=\operatorname{diag}(x_i^*)$ and
$\mathsf D=\alpha\operatorname{diag}(k_i)$,
\[
 \mathsf D-F^T(\mathsf D+XMX)F\ge0.
\]
Add
$\operatorname{tr}(\mathsf D(F-I))+\sum_i(F^TXM)_{ii}q_i$.
To prove this, set $E=XF$ and
$Y=F^T\mathsf D+E^TMR$. The constraint implies
$Y^T\mathsf D^{-1}Y\le\mathsf D+RMR$: stack
$\mathsf D^{1/2}F,M^{1/2}E$ and use that a matrix whose column Gram matrix is
at most $\mathsf D$ becomes a contraction after multiplication by $\mathsf D^{-1/2}$.
For $\mathsf B=Y-\mathsf D$ this is precisely the hypothesis of
\eqref{eq:geometric-certificates-matrix-completion}, whose trace is the
asserted affine function. No symmetry of $F$ is used.

\emph{Pair recoveries.}
For the collective and affine recoveries, the fraction $1-\alpha$ of
the reserved kinetic energy can be used as follows. An unused pair
contributes zero. For a used pair require $\alpha<1$ and $l_i,l_j>0$,
and choose rational $b_{ij}^*>0$, $\kappa_{ij}>0$, $\tau_{ij}\ge0$.
Choose $0<d_-\le d_+$ enclosing
$d_*(q)=(2+q_i^2+q_j^2)^{1/3}/\lambda_{ij}$ on the box, set
$s_h=h_i+h_j$, and require
\begin{align*}
 b_{ij}^*&\le
 \frac{2\lambda_{ij}^3l_i^2l_j^2(s_h+2d_-)}{s_h(s_h+d_+)^2},\\
 \kappa_{ij}&\le(1-\alpha)(k_i+k_j)/4,\qquad
 \kappa_{ij}(3\tau_{ij}+\tau_{ij}^2)\le2b_{ij}^*.
\end{align*}
Let $I_{ij}\subset[-1,1]$ enclose throughout the box
\[
 z_{ij}(q)=\operatorname{clip}_{[-1,1]}
 \frac{q_i^2+q_j^2-d_*(q)^2}{2q_iq_j}.
\]
Put $p_{ij}^*=\kappa_{ij}(1-\tau_{ij})/2$ and require
$b_{ij}^*+p_{ij}^*>0$. Define $z_{ij}^*$ as the minimum of $z^2$ on
$I_{ij}$ if $p_{ij}^*\ge0$, and its maximum otherwise. The allowed
rational pair constant is
\begin{equation}\label{eq:geometric-certificates-pair-gain}
 0\le g_{ij}\le\max\left\{0,
 \frac{\kappa_{ij}\tau_{ij}}2+
       \frac{b_{ij}^*p_{ij}^*z_{ij}^*}{b_{ij}^*+p_{ij}^*}\right\}.
\end{equation}
Indeed the exact remainder in
\eqref{eq:geometric-certificates-coulomb-tangent} can be written
\[
 \frac{\lambda_{ij}^3}{2}
 \frac{d_{ij}^*+2d_*}{d_{ij}^*(d_{ij}^*+d_*)^2}((d_{ij}^*)^2-d_*^2)^2.
\]
The prefactor decreases as $d_{ij}^*$ increases. Replacing $d_{ij}^*$ by
$q_i+q_j$, and then using the stated endpoint bounds, puts this
remainder above $b_{ij}^*(n_i\cdot n_j-z_{ij}(q))^2$.
Clipping the center decreases distance from every point of $[-1,1]$.

Allocate $(1-\alpha)k_i/4$ of the $i$th kinetic coefficient to each
incident pair, scaling the two coefficients down together if their sum
exceeds $\kappa_{ij}$. Each electron occurs in four pairs, so the
allocations do not exceed the available kinetic form. With
$\widehat z=z_{ij}(q)$, $v_{ij}=n_i\cdot n_j$ and
\[
 \sigma_{ij}=\frac{(1+\tau_{ij})b_{ij}^*\widehat z}{b_{ij}^*+p_{ij}^*},
 \qquad F_{ij}(v_{ij})=\exp(-\tau_{ij}v_{ij}^2/2+\sigma_{ij}v_{ij}),
\]
the angular square identity bounds the pair form below by
\[
 \frac{\kappa_{ij}\tau_{ij}}2+
 \frac{b_{ij}^*p_{ij}^*\widehat z^2}{b_{ij}^*+p_{ij}^*}
 +\left(b_{ij}^*-\frac{\kappa_{ij}(3\tau_{ij}+\tau_{ij}^2)}2\right)
       \left(v_{ij}-\frac{b_{ij}^*\widehat z}{b_{ij}^*+p_{ij}^*}\right)^2.
\]
This follows by differentiating $F_{ij}$ on each sphere and using
$1-v_{ij}^2\le1$ in the negative square term. The last coefficient is
nonnegative, and the original pair form is also nonnegative.
Minimizing over the center interval proves
\eqref{eq:geometric-certificates-pair-gain}, for either sign of $p_{ij}^*$.

\emph{Integer enclosures and scalar signs.}
Each support just constructed is separable quadratic. Lower its constant,
linear and quadratic coefficients separately to rational values and write
the result as $P_Q(q)=c_Q+\sum_i(m_{Qi}q_i+v_{Qi}q_i^2)$.
This remains a lower support because $q_i,q_i^2\ge0$.
The exact reader uses the scale $S_*=2^{160}$.
An integer interval $[L,H]$ denotes $[L/S_*,H/S_*]$. Rational inputs
are enclosed by floor and ceiling. Products use the four endpoint
products with outward rounding, and division requires a positive lower
denominator. Squares include zero when the interval does. Square-root
endpoints are certified by comparisons with $LS_*,HS_*$, and cube-root
endpoints by comparisons with $LS_*^2,HS_*^2$. Thus the radical bounds
are integer inequalities. Even a dyadic input finer than $2^{-160}$ is
enclosed outward. Induction over the finite expression proves inclusion
with all rounding errors accounted for.

The reader requires positive lower pivots in interval symmetric
elimination of $M$ and, for an affine recovery, of
$\mathsf D-F^T(\mathsf D+XMX)F$. Each trailing interval contains the exact Schur
complement, since division has a positive pivot. Triangular congruence
then proves positivity of the exact matrices. A zero-containing pivot
or an inconclusive domain or sign check rejects the record.
The curvature $\eta_{ij}$ is the lower enclosure endpoint of its bound.
For collective recovery the reader takes the smaller of upward bounds
for the trace and the positive-vector expression, and an upward bound
for $P_{\rm en}$. For pair gains it checks every displayed constraint
and takes a downward bound in \eqref{eq:geometric-certificates-pair-gain}.
If its lower distance enclosure is zero, $1/\lambda_{ij}$ is an admissible
positive $d_-$. The implemented bound with zero in the numerator is smaller
and remains sufficient. Unused pairs require zero $\tau_{ij}$ and
contribute zero.

For each coordinate and field $h\in\{h_s,h_p\}$ the reader obtains
a rational lower bound $\mu_{i,h}$ for
\[
 \min_{l_i\le r\le h_i}
 \left[m_{Qi}r+v_{Qi}r^2+h(r)
   +\mathbf1_{\{i=1\}}\omega_1B_1(r)
   +\mathbf1_{\{i=2\}}\omega_2B_2(r)\right].
\]
It splits at every field knot and the moment kinks $b_1,b_2$.
On each segment the expression is
$\mathfrak a r^2+\mathfrak b r+\mathfrak c$.
Both endpoints are evaluated; when $\mathfrak a>0$, the vertex value
$\mathfrak c-\mathfrak b^2/(4\mathfrak a)$ is also included if $-\mathfrak b/(2\mathfrak a)$ lies in the segment.
With interval coefficients the vertex is included whenever its enclosure
intersects the segment. If the enclosure of $\mathfrak a$ straddles zero, natural
interval evaluation on the entire segment is included; if its upper
endpoint is nonpositive, endpoints suffice. Taking the least lower endpoint
over all these candidates proves $\mu_{i,h}$ without missing a minimum.
For each marked index $j$ in the record, the test is
\begin{equation}\label{eq:geometric-certificates-marked-test}
 c_*+c_Q+\mu_{j,h_p}+\sum_{i\ne j}\mu_{i,h_s}>\varepsilon_*.
\end{equation}
The reader implements it by a signed integer lower numerator strictly
greater than $\lceil S_*/100000\rceil$.

\emph{The tree and its implementation.}
The fixed lithium witness starts with the eight bytes \texttt{LI5AF001}
and the binary64 value $1280$. Its root is $[0,1280]^5$, with all five
marks active. A node starts with \texttt{N}, has at most five acceptance
records, and supplies for each a nonempty subset of its remaining marks.
Each subset is removed after its successful scalar tests. If marks remain,
a split at coordinate $\iota$ and exact dyadic $l_\iota<\mu<h_\iota$ has children
\[
 \begin{array}{ll}
 Q_{\rm left}:& h_i\longmapsto\min(h_i,\mu)\quad(i\le\iota),\\
 Q_{\rm right}:& l_i\longmapsto\max(l_i,\mu)\quad(i\ge\iota).
 \end{array}
\]
Other endpoints are unchanged. Both children inherit the remaining marks.
The parser starts with nondecreasing lower and upper endpoint vectors.
These properties persist, and strict containment makes every child width
positive: $l_i\le l_\iota<\mu$ for $i\le\iota$ and $\mu<h_\iota\le h_i$ for $i\ge\iota$.
A terminal tag \texttt{L} requires an empty remaining set. Otherwise the
tag is \texttt{S} and a split is mandatory.

An ordered point in a parent belongs to the left child if $q_\iota\le\mu$
and to the right child if $q_\iota\ge\mu$. Fixing a point and a mark, either
an ancestor discharged the mark or it descends to a child containing the
point. The finite tree ends only with all inherited marks discharged.
This proves coverage of every mark, including split faces.
The implementation traverses in preorder with a stack, pushing the right
child first. Emptying that stack, checking the end tag \texttt{E}, its
success byte and the two footer counts, and requiring the byte cursor
to equal the stream length prove complete consumption. Partial and
trailing payloads fail. All binary64 values are checked for finiteness.

For specificity, support kinds $0,1$ encode the two expressions in
\eqref{eq:geometric-certificates-cheap-box}, in reverse displayed order.
Kind $2$ is conditional recovery, with five nonnegative integer numerators
for $\rho_i$ divided by $100000$ and five dyadic $t_i$.
Kinds $3$ through $12$ are collective recovery with successive values
\[
 \alpha=1,.98,.95,.90,.80,.70,.60,.45,.30,.15;
\]
their six dyadic parameters are $t$ and the five entries of $z^*$.
Kinds $13,14,15$ are affine recovery with $\alpha=1,.9,.7$ and $25$
row-major entries of $F$. Every node using a Gram support has the shared
$15$-entry payload of ten $\lambda_{ij}$ and five diagonal entries of $M$.
Collective kinds above $3$ and affine kinds above $13$ also carry ten
values each of $b_{ij}^*,\kappa_{ij},\tau_{ij}$ in lexicographic pair order.
These payloads determine the formulas above. No fitted polynomial or
stored numerical lower bound is accepted as a support.

The parser writes each support-bearing node once, with its node number,
inherited mask, reconstructed endpoints and unchanged payload, into shards
beginning \texttt{LI5FS001}. The exact reader reconstructs every support
from that payload and writes its node, kind, mask and one signed integer
per marked inequality only after the tests have passed. The aggregator
matches these records against every parser-produced shard, checks all
signs, rejects repeated or omitted shards and extra or missing sign bytes,
and requires the seen shard set to equal the manifest's entire set.
Thus its recordwise checks establish completeness, rather than inferring
it from a count or a minimum.

\emph{Completed evaluation.}
The preserved witness has $161995$ nodes and $80998$ leaves.
The complete parser execution produced $50$ shards containing $98264$
support-bearing rows and $114350$ supports. Two independent arithmetic
executions consumed shard ranges $[0,1)$ and $[1,50)$, with no row limit.
The first checked $2000$ rows, $2163$ supports and $7399$ marks.
The second checked $96264$ rows, $112187$ supports and $310180$ marks.
Both returned normally after their complete selected shards, and the
aggregator consumed the resulting streams in full on the same preserved
parser outputs. The support counts in order of kinds $0$ through $15$ are
\[
 (781,194,23528,4716,636,2225,4095,195,392,0,0,0,0,23359,33275,20954).
\]
All $317579$ marked inequalities were evaluated. Their least integer lower
numerator, with denominator $S_*$, is
\[
 14642612913971135831382177054644942892259552
       >\lceil2^{160}/100000\rceil.
\]
These are results of the complete evaluations whose exact input, reader,
and producer-to-consumer records are retained in the code/data release.
The execution assumptions stated at the beginning of this appendix apply
to the actual linked bytes and runs. The enclosure and implementation
arguments above make these evaluations proofs of all finite support and
marked-sign predicates. The witness generator's floating calculations
are not premises.

\emph{Scalar closure on all radii.}
For $0<q_1\le\cdots\le q_5\le1280$, take $G(q)$ to be the maximum
of $-3\sum_iq_i$ and all certified supports whose boxes contain $q$.
This finite, measurable maximum bounds \eqref{eq:geometric-certificates-li-angular}
below. Because every mark was discharged somewhere on its containing
path, it satisfies
\begin{equation}\label{eq:geometric-certificates-all-marks}
 G(q)+c_*+V(q)+h_p(q_j)+\sum_{i\ne j}h_s(q_i)\ge\varepsilon_*
 \qquad(1\le j\le5)
\end{equation}
on the compact ordered cone.

For the exterior, a global pointwise support is
\[
 G_\infty(q)=-6(q_1+q_2)+\frac3{20}(q_3+q_4+q_5).
\]
To check it, use the tangent proof of
\eqref{eq:geometric-certificates-cheap} with equal pair parameter
$3/5$ on the three outer points. The scalar term
$\mathcal F_{3/5}\ge0$ follows from
$(1+z^2)^{2/3}\ge1+z^2/2$, and the kernel square gives
$\mathcal V_3\ge(144/125)(q_3+q_4+q_5)$.
Each inner-outer pair contributes at least $q_j-q_i$ by the triangle
inequality. Adding the six such pairs, discarding the inner pair, and
subtracting $3\sum_iq_i$ gives outer coefficient $19/125>3/20$.
Nonnegative reciprocal and kinetic terms preserve this lower bound.
Enlarge $G$ by its maximum with $G_\infty$ on the compact cone and use
$\max(-3\sum_iq_i,G_\infty)$ outside it.

The field table gives $h_s,h_p\ge-24$ and $h_s+3r/20,h_p+3r/20\ge0$.
At knots $60,130,200$ the respective smallest latter values are
$8.407,8.016,6.942$. All earlier knot values are nonnegative, and the
affine and constant continuations preserve these estimates.
Completing the square gives
\[
 \omega_a B_a(r)-6r\ge
 -6b_a-9/\omega_a-\omega_a/(2\delta_a),
\]
which is greater than $-34$ for $a=1$ and $-30$ for $a=2$.
Since $c_*>-31$, when $q_5\ge1280$ every marked scalar expression
with $G_\infty$ is greater than
$-31-58-54+(3\cdot1280/20-24)=25$.
Thus \eqref{eq:geometric-certificates-all-marks} holds on the entire cone.

For the all-$s$ expression, $h_p-h_s\le.094$ on $[0,130]$, by the
knot differences. Since $e_s-e=.119$, using mark $1$ proves
\begin{equation}\label{eq:geometric-certificates-all-s}
 G(q)+e_s-2U_0-15/8+V(q)+\sum_i h_s(q_i)\ge\varepsilon_*
\end{equation}
when $q_1\le130$. If $q_1\ge130$, both functions
$\omega_aB_a(r)-6r$ increase there, and their values at $130$
exceed $41351/10$ and $72841/10$. The all-$s$ expression is then
greater than $(41351+72841)/10-120-31>11000$.
This proves \eqref{eq:geometric-certificates-all-s} everywhere needed.

\emph{The fermionic weighted form.}
Pass to reduced radial measure by
\[
 \psi(r,n,\sigma)=\Bigl(\prod_i r_i\Bigr)
                    u(r_1n_1,\ldots,r_5n_5,\sigma),
\]
where $\sigma\in\{1,2\}^5$ indexes the spin components.
This is unitary and preserves antisymmetry. For one coordinate,
\[
 \frac12\int p|\partial_r\psi-\psi/r|^2
 =\frac12\int p|\partial_r\psi|^2+\int|\psi|^2,
\]
since $p'/(2r)=1$. The original constant $-15/2$ therefore becomes
$-5/2$. Allocating $-1/8$ to each of the five radial forms leaves
$-15/8$. Split the angular kinetic energy into shares $1-\theta$ and
$\theta$, and apply the full-angular bound
$\mathcal A(q)\ge G(q)$ before any angular projection. The left side
in the statement is bounded below by
\[
 \sum_i\langle\psi,K_{L_i}\psi\rangle+
       \int [G(q)-2U_0-15/8+V(q)]|\psi|^2,
\]
where $K_{L_i}$ denotes the angular direct sum of the $K_\ell$ in the
$i$th coordinate.

This new form commutes with every labeled angular projection. In a tuple
$(\ell_1,\ldots,\ell_5)$ having a nonzero angular momentum, choose one
such label $m$, independently of the radii. Subtract $h_p(r_m)$ from
its operator and $h_s$ from the other four. By
Lemma~\ref{lem:geometric-certificates-lithium-radial}, the marked energy
is at least $-7.119$. Each unmarked non-$s$ operator is at least
$-7.793$. For an $s$ operator, let $Q_b$ be the spectral projection of
$K_0-h_s$ onto $(-\infty,-7.793)$. Then
\[
 K_0-h_s\ge-7.793+(-10.624+7.793)Q_b.
\]
The radial rank of $Q_b$ is at most one, and its spin-inclusive rank at
most two. The true $s$ labels remain antisymmetric in radial and spin
variables, so their total occupation of this subspace is at most two.
The four unmarked energies are therefore at least
$2(-10.624)+2(-7.793)$. Together with the marked energy they give $e$.
The fixed labeled radius $r_m$ is some $q_j$, so the five inequalities
\eqref{eq:geometric-certificates-all-marks} restore the fields and give
$\varepsilon_*\|\psi\|^2$ on this tuple. No field is assigned to a
differential operator according to radial rank.

In the all-$s$ tuple let also $Q_c$ project below $-7$.
Its radial rank is at most two by the stronger bound at $-6.995$.
Spectral calculus gives
\[
 K_0-h_s\ge-7+(-7.793+7)Q_c+(-10.624+7.793)Q_b.
\]
The spin-inclusive occupation bounds are four and two. Thus the five
one-body energies sum to at least
$2(-10.624)+2(-7.793)-7=e_s$, and
\eqref{eq:geometric-certificates-all-s} gives the same final bound.

Finally the angular constant test in $\mathcal A(q)\ge G(q)$ gives
\[
 -3\sum_iq_i\le G(q)\le
 \sum_{i<j}\frac{r_i^2+r_j^2+2}{\max(r_i,r_j)}-3\sum_i r_i,
\]
because the spherical average of $|r_in_i-r_jn_j|^{-1}$ is
$1/\max(r_i,r_j)$. On bounded radius sets these bounds and the Hardy
inequality control the multiplication terms by
$C(1+\sum_i1/r_i)$. They justify integration of the angular form bound,
smooth approximation away from the coordinate origins, and finite angular
truncation. Pair Coulomb terms have the same control in relative
coordinates. Summing all angular tuples, then closing the form on the
compactly supported physical $H^1$ domain, proves the stated inequality
for every spin component and every allowed fermionic vector.
\end{proof}

\section{The helium interior certificate}\label{sec:10-helium-interior-certificate}

This appendix proves the interior bound that
Section~\ref{sec:05-helium-monoanion} uses for the helium monoanion.

\begin{lemma}[Helium interior gaps]\label{lem:he3-interior}
Assume Set-up~\ref{setup:execution} for the specified original
S134/P41 computations. Let $B_7=\{x\in\mathbb R^3:|x|<7\}$,
$K_7=(B_7)^3$, and $z=-2903724372/10^9$.
For antisymmetric $v\in H^1(K_7;\mathbb C^8)$ define
\[
 q_<[v]=\frac12\sum_{i=1}^3\int_{K_7}|\nabla_i v|^2+
 \int_{K_7}\left[-2\sum_{i=1}^3\frac1{|x_i|}
                    +\sum_{i<j}\frac1{|x_i-x_j|}\right]|v|^2.
\]
Let $S$ denote the full sector with total orbital angular momentum
$0$, total spin $1/2$ and even parity, and $P$ the full sector with
total orbital angular momentum $1$, total spin $1/2$ and odd parity.
Let $dS$ be Euclidean surface measure on the three exposed faces of
$\partial K_7$; their intersections have measure zero.
All integrals sum spin components. Set
$\eta_S=16131/7000000$ and $\eta_P=95183/14000000$.
Then, for each $J\in\{S,P\}$ and every such $v$ in sector $J$,
\[
 q_<[v]+\frac1{16}\int_{\partial K_7}|\operatorname{Tr}v|^2\,dS
 \ge (z+\eta_J)\|v\|_{L^2(K_7)}^2.
\]
The assertion includes every magnetic component of each sector.
\end{lemma}

\begin{proof}
We first identify the complete reference spectral subspaces and their
physical normalization. We then compare their inverse-repulsion matrices
with exact polynomial cubatures, bound the errors in the recorded
evaluations, and certify the decimal centers by integer residuals.
A quadratic-form comparison converts the resulting matrix ceilings into
the asserted gaps.

\smallskip\noindent
\emph{Fixed inputs and execution assumptions.}
The accompanying code/data release contains the original S134 and P41
orbital tables, the two complete integer current tensors, eight Gaussian
mesh tables, the two decimal centers and triangular integer witnesses,
and the complete executions and auxiliary certificates used below.
The orbital coefficients have denominator $2^{96}$. Their energy
midpoints are exact means of the rational endpoints in the tables.
Each current tensor has $42\cdot3\cdot10^3=126000$ signed integers.
The Gaussian endpoints have denominator $2^{196}$. These data specify
the fixed instance. None of their asserted approximation errors is
accepted merely from its input annotation.

The fixed profile parameters are given in
Table~\ref{tab:helium-interior-certificate-errors}. Here $n,m$
are the state and angular-surface dimensions, respectively;
$n_1,n_2,n_3$ are the radial orders and $n_a$ the angular order.
The remaining symbols denote the numerical bounds justified below.

\begin{table}[ht]
\centering
\begin{tabular}{c|cc}
parameter&S&P\\ \hline
$(n,m)$&$(134,47)$&$(41,21)$\\
$(n_1,n_2,n_3,n_a)$&$(122,98,60,25)$&$(107,83,51,17)$\\
$h_0$&24&16\\
$M$&$.365$&$.803$\\
$e_f$&$4.44\cdot10^{-6}$&$1.69\cdot10^{-8}$\\
$\zeta$&$1.9\cdot10^{-14}$&$5.3\cdot10^{-15}$\\
$e_T$&$9.2\cdot10^{-12}$&$2.27\cdot10^{-12}$\\
$\rho$&$6.4\cdot10^{-12}$&$1.7\cdot10^{-15}$\\
$d_D$&$4\cdot10^{-16}$&$8.5\cdot10^{-17}$\\
$d$&$2.1$&$2$\\
Center error bound&
$.0000204636$&$.000000224031$
\end{tabular}
\caption{The original cubature profiles and their error bounds.
The first four local caps concern computed multipliers, multiplier
errors, weighted angular pairs and radial cells. Subscripts $J$
are suppressed in the table and in the assembly estimates.}
\label{tab:helium-interior-certificate-errors}
\end{table}

Here is the execution contract in Set-up~\ref{setup:execution} for this
instance. It applies to the original complete run and the retained
auxiliary audits.
\begin{enumerate}[label=(R\arabic*)]
\item The loaded Julia 1.12.6 and its LinearAlgebra revision
\texttt{7249e662d66b53da6c933}\allowbreak%
\texttt{5ea748eac2750c2924f} faithfully implement
their pinned sources. The ILP64 OpenBLAS 0.3.29 library faithfully
implements the Cooperlake/SkylakeX binary64 NN and TN kernels, their
ordinary and small variants, the generic compile-time alternatives,
and the GEMV alternatives described below. Dispatch, the ILP64
interface, strides, indexing, allocation and memory access are correct.
This includes the correspondence of the loaded code with these sources.
\item Every participating operating-system thread, including a thread
to which a Julia task migrates, remains in binary64 round-to-nearest,
ties-to-even mode, with gradual underflow and with flush-to-zero and
denormals-are-zero disabled. Scalar, vector and fused operations obey
these semantics. Loads, stores, copies and permutations preserve
values. Fusion and reassociation of the specified classical sum graphs
are allowed; extra signed terms, reduced precision, approximate
operations and other transformations are excluded.
\item Julia respects lexical loop-local allocation and thread joins.
Each BLAS call has one computational thread; concurrent calls from
different Julia tasks are reentrant with disjoint scratch storage and
safe initialization and dispatch. S requests six Julia threads and P
four. Shared inputs remain immutable, diagnostics preserve inputs and
floating-point state, and group reduction follows the join.
\item DelimitedFiles revision
\texttt{db79c842f95f55b1f8d8037c0d3363ab21cd3b90} uses the ordinary
deterministic shortest-round-trip printer, without a precision-limiting
I/O override. Each printed finite decimal, interpreted as a rational,
rounds back to the binary64 value printed. Equal numerical entries
print equal rationals; signed zeros denote zero. Files and records are
preserved faithfully.
\end{enumerate}
In the local routines, primitive addition, subtraction, multiplication,
division and square root are correctly rounded. A multiply-add either
has one fused rounding or has separately rounded multiplication and
addition, as specified below. The compensated integer-power graph is
specified below as well. BigInt and rational arithmetic, integer
square-root certification, decoding, TOML/JSON/text operations and
finite file and subprocess operations are faithful. Assertions and
failure propagation are enabled. Decimal integer conversions are total
on these inputs. Rational-to-BigFloat conversions round to nearest at
precision at least 192, with the particular precision changes described
below. Repeated calls to the Gaussian-node, cosine and angular-table
routines on identical inputs have the same deterministic implementation
and operation graph. In particular, the same tridiagonal eigensolver
input returns the same ordered binary64 nodes and weights independently
of the calling task. Their accuracy is proved by endpoint comparisons,
not assumed. These conditions are assumptions about execution.
Version strings, hashes and separate-process diagnostics do not prove
them, and the historical diagnostics did not inspect every assembly
thread's floating-point control state.

\smallskip\noindent
\emph{The complete reference spectrum.}
Let $h$ be the scalar one-electron form operator on $B_7$ with nuclear
charge two and boundary term $\|\operatorname{Tr}w\|^2/16$.
Let $H_0=\sum_{i=1}^3(h\otimes I_{\mathbb C^2})^{(i)}$ on the
antisymmetric space over $K_7$. Put
\[
 \delta_S=\frac52,\qquad \delta_P=1,\qquad
 C_J=z+\delta_J,\qquad D_J=(C_J-H_0)_+^{1/2}.
\]
Spherical separation, with reduced radial measure $dr$, gives
\begin{equation}\label{eq:helium-interior-certificate-radial}
 q_\ell[w]=\int_0^7\left\{\frac{|w'|^2}{2}
       +\left(\frac{\ell(\ell+1)}{2r^2}-\frac2r\right)|w|^2\right\}dr
       -\frac{|w(7)|^2}{112},
 \qquad w\in H^1(0,7),\quad w(0)=0.
\end{equation}
Indeed the radial kinetic integration contributes $-|w(7)|^2/14$,
and $1/16-1/14=-1/112$. The operator boundary condition is
$w'(7)=w(7)/56$. Hardy's inequality
$\|w/r\|_2\le2\|w'\|_2$ and the trace inequality show that a shifted
form norm controls $H^1(0,7)$. Hence each channel has compact resolvent.

We give the spectral cutoff argument, since completeness of the
finite matrices is essential. For a positive comparison function $\varphi$,
integration by parts gives
\begin{equation}\label{eq:helium-interior-certificate-ground-transform}
 \begin{aligned}
 q_\ell[w]={}&\frac12\int_0^7\varphi^2|(w/\varphi)'|^2+
 \int_0^7\frac{-\varphi''/2+
       [\ell(\ell+1)/(2r^2)-2/r]\varphi}{\varphi}|w|^2\\
 &+\left(\frac{\varphi'(7)}{2\varphi(7)}-\frac1{112}\right)|w(7)|^2.
 \end{aligned}
\end{equation}
It suffices first to use $w$ vanishing near zero and then pass by
$H^1$ density and Hardy's inequality. The physical radial function
$e^{-2r}(1+15r^{16}/(23\,7^{15}))$ satisfies the physical Robin
condition and has local energy at least
\[
 -2-\frac{136}{23\,7^{15}}\left(\frac{119}{30}\right)^{14}
 >-2.0004.
\]
This proves $h>-2.0004I$. The trial $e^{-2r}$ has energy strictly
below $-2$, since its boundary correction is $-15/16$ times its
positive boundary norm.

There is precisely one spatial level below
$B_*=-47881/87500>-11/20$. Here are comparison functions which
verify this assertion without a numerical spectral assumption.
For $\ell\ge1$, apply
\eqref{eq:helium-interior-certificate-ground-transform} at $\ell=1$
to
$r^2e^{-r}(1+41r^7/(15\,7^7))$ and then use monotonicity in $\ell$.
Its local energy is at least
$-1/2-41\,25^5/(3\,42^6)>-21/40>B_*$.
In the $\ell=0$ channel impose $w(1)=0$, a single linear condition.
On $(0,1)$ use $r(1-r)e^{-r}$, of local energy $-1/2$.
On $(1,7)$ use
$r(r-1)e^{-r}(1+17(r-1)^6/(7\,6^6))$.
Its logarithmic derivative at seven is $1/56$, and its local energy
is bounded below by
$-1/2-4131/87500=B_*$: with $s=r-1$, the negative correction is
at most
$6[17/(7\,6^6)]s^4(9/2-s)_+$, whose maximum is $4131/87500$.
The negative spectral subspace below $B_*$ thus has dimension at
most one. Together with the trial above, this isolates the simple
core shell $s=(0,1)$ with $-2.0004<e_s<-2$.
It has two spin states and can be occupied at most twice.

Further applications of
\eqref{eq:helium-interior-certificate-ground-transform} give
\[
 h_3\ge-\frac18,\qquad h_4>\frac1{100},\qquad
 h_5>\frac1{10},\qquad h_9>\frac45.
\]
For these four comparisons take respectively
\[
 r^4e^{-r/2},\quad
 r^5e^{-2r/5}(1-83r^2/7987),\quad
 r^6e^{-r/3}(1-85r^2/6517),\quad
 r^{10}e^{-r}(1-23r^2/1911).
\]
All are positive on $(0,7]$. The last three have logarithmic
derivative $1/56$ at seven, and the first leaves boundary coefficient
$3/112$. For the middle two the local-energy lower bounds are
$-2/25+747/7987>1/100$ and $-1/18+1020/6517>1/10$.
For the last, the bound is $9/14+115/637>4/5$.
These inequalities follow by completing the square in, respectively,
$1-2r/5+(9/2)(83/7987)r^2$,
$1/2-r/3+6(85/6517)r^2$, and
$3-r+(15/2)(23/1911)r^2$.
Also $h_\ell\ge h_5+[\ell(\ell+1)-30]/98$ for $\ell\ge5$.

Every shell in the S deficit has energy below $18/5$, since
$18/5-2(2.0004)>C_S$. No degree $\ell\ge9$ occurs:
with no core its configuration energy exceeds $4/5-11/10>C_S$;
with one core, angular momentum zero requires the other two
degrees to agree, giving energy $>-2.0004+8/5>C_S$;
with two cores the remaining degree is zero.
With no core every shell is below $C_S+11/10$.
With one core and common nonzero degree $\ell$, use the lower
bounds just proved for its partner. The resulting sufficient
cutoffs and exact counts are in
Table~\ref{tab:helium-interior-certificate-counts}.
For P, $3B_*>C_P$ forces a core. Angular momentum one and odd parity
then require adjacent remaining degrees $\ell,\ell+1$.
The bounds for $h_4,h_5$ exclude $\ell\ge4$, since
$-2.0004+1/100+1/10>C_P$. The partner bounds $-11/20$ and
$h_3\ge-1/8$ give precisely the P cutoffs in the table.

\begin{table}[ht]
\centering
\begin{tabular}{c|rrrrrrrrr}
$\ell$&0&1&2&3&4&5&6&7&8\\ \hline
S cutoff&$18/5$&$43/20$&$43/20$&$69/40$&$8/5$&$3/2$&$11/8$&$5/4$&$43/40$\\
S count&7&5&4&3&3&2&2&1&1\\
P cutoff&$13/20$&$21/10$&$13/20$&$13/20$&$9/40$&--&--&--&--\\
P count&4&5&3&2&1&--&--&--&--
\end{tabular}
\caption{Complete radial support cutoffs and eigenvalue counts.}
\label{tab:helium-interior-certificate-counts}
\end{table}

For precision about the finite spectral checks, the regular solution at
energy $E$ is
\[
 y_{\ell,E}(r)=(r/7)^{\ell+1}\sum_{k\ge0}a_k(r/7)^k,\qquad
 a_{-1}=0,\quad a_0=1,\quad
 a_k=-\frac{28a_{k-1}+98Ea_{k-2}}{k(k+2\ell+1)}.
\]
The Robin expression is
$\mathcal B_\ell(E)=(\ell+7/8)\sum a_k+\sum k a_k$.
The singular independent solution fails the form condition at zero,
so its zeros are precisely the simple channel eigenvalues.
At truncation 260, let
$T=\max(|a_{259}|,|a_{260}|)$.
For all test energies, $-3\le E\le41/8$, each subsequent pair
of coefficients is bounded by a quarter of its predecessor pair.
The series tail is at most $T$ on $[0,1]$, and the differentiated
tail at one is at most $520T$.
Thus strict signs are certified by the truncated values with these
explicit allowances.

At a cutoff, evaluate the regular series at $k/56$, $1\le k\le56$.
In physical radius the spacing is $1/8$. There is no zero in the
first cell and at most one in any later cell. Indeed integration of
the equation between zeros, followed by Cauchy--Schwarz in the first
cell or the Dirichlet inequality in later cells, gives contradictions
to
$4/8+(41/8)/64<1$ and
$(2(41/8)+32)/64<\pi^2$, respectively.
Consequently the count of interior zeros is the number of sample
sign changes, starting with the positive sign at zero.
The number of eigenvalues below $E$ is this count plus one when
$\mathcal B_\ell(E)/y_{\ell,E}(7)<0$.
For an elementary justification of the last rule, impose zero traces
at the interior zeros in
\eqref{eq:helium-interior-certificate-ground-transform}.
This bounds the negative index by the number of imposed traces,
with one more trace at seven if the boundary coefficient is negative.
For the reverse inequality use the disjoint nodal pieces of
$y_{\ell,E'}$ for $E'<E$ sufficiently close to $E$, including the
last piece exactly when that coefficient is negative. Their span
has strictly negative form at $E$. Simple zeros persist under this
small energy change. This proves the counting rule.

The complete integer sign certificates in the release verify this
rule at all fourteen cutoffs and opposite Robin signs at every
noncore bracket in Table~\ref{tab:helium-interior-certificate-brackets}.
Their arithmetic can be checked as follows. For S use degree 80
and scale $10^{24}$, for P degree 60 and scale $10^{18}$.
Writing a test energy as $p/q$, the stored integers obey
\[
 -28q c_{k-1}-98p c_{k-2}
 =qk(k+2\ell+1)c_k+\rho_k,\qquad
 0\le\rho_k<qk(k+2\ell+1).
\]
Each sample is evaluated by integer Horner divisions with divisor 56,
retaining all remainders. For S, $|a_k|\le20^k/k!$,
$20^{79}/79!<10^{-12}$, and propagation of coefficient rounding
is bounded by $e^{20}<10^9$.
The total sample error is $<10^{-11}$ and the Robin error $<10^{-9}$.
The corresponding stored integers have magnitudes $>10^{13}$ and
$>8\cdot10^{15}$, the latter before division by $8\cdot10^{24}$.
For P use $15^k/k!$, $15^{59}/59!<10^{-10}$ and
$e^{15}<4\cdot10^6$. The errors are $<10^{-9}$ and $<10^{-7}$.
The integers exceed $10^9$ and $8\cdot10^{11}$ in magnitude.
The finite recurrence, remainder and strict-sign tests involve every
listed cutoff, every bracket endpoint and every sample.
They give the counts in Table~\ref{tab:helium-interior-certificate-counts}.
The disjoint brackets exhaust those counts, so each contains exactly
one eigenvalue.

\begin{table}[ht]
\centering\small
\begin{tabular}{c|l}
$\ell$&ordered noncore eigenvalue brackets\\ \hline
0&$(-.505,-.504),(-.240,-.239),(.206,.207),(.923,.924),
 (1.865,1.866),(3.022,3.023)$\\
1&$(-.503,-.502),(-.247,-.246),(.123,.124),(.753,.754),(1.602,1.603)$\\
2&$(-.246,-.245),(.003,.004),(.518,.519),(1.258,1.259)$\\
3&$(-.113,-.112),(.271,.272),(.898,.899)$\\
4&$(.023,.024),(.543,.544),(1.283,1.284)$\\
5&$(.177,.178),(.830,.831)$\\
6&$(.350,.351),(1.136,1.137)$\\
7&$(.544,.545)$\\
8&$(.759,.760)$
\end{tabular}
\caption{Radial brackets for S; P uses the initial numbers of levels
specified by its row of counts, including the core in degree zero.}
\label{tab:helium-interior-certificate-brackets}
\end{table}

\smallskip\noindent
\emph{Physical bases and orbital transport.}
Write $a=(\ell,k)$ for a shell, $e_a$ for its eigenvalue,
$f_a$ for a real normalized radial eigenfunction, and $m_a$ for
its fixed rational midpoint. Let
\[
 \widehat f_a(r)=2^{-96}\sum_k q_{a,k}T_k(2r/7-1),
 \qquad T_0=1,\quad T_1(x)=x,\quad
 T_{k+1}(x)=2xT_k(x)-T_{k-1}(x).
\]
All 28 rows are used for S, and P uses the common first
$4,5,3,2,1$ rows in degrees $0,1,2,3,4$.
The maximal polynomial degrees are 37 for S and 32 for P.
The following certified bounds hold with a common phase on shared rows:
\begin{equation}\label{eq:helium-interior-certificate-orbitals}
 \|f_a-\widehat f_a\|_2<10^{-15}+\sqrt7\,10^{-17},
 \qquad |e_a-m_a|<41\cdot10^{-18}.
\end{equation}
Here is the residual certificate underlying these bounds.
The release supplies auxiliary denominator-$2^{120}$ Chebyshev
polynomials $p_a$ and rational centers $\mu_a$. Put $x=r/7$,
expand $p_a(7x)=\sum_k \mathsf P_kx^k/2^{120}$, and set
$d_a=\min(\ell+1,2)$. Define the corrected polynomial by
\[
 g_a(x)=2^{-120}\left[
   \sum_{k\ge d_a}\mathsf P_kx^k
   -\frac{x^{d_a}}{8d_a-1}
      \sum_{k\ge d_a}(8k-1)\mathsf P_k
 \right].
\]
It has a factor $x^{d_a}$, and differentiation gives
$8g_a'(1)-g_a(1)=0$. Thus the radial function $r\mapsto g_a(r/7)$
vanishes at zero and satisfies the Robin condition at seven.
Its second derivative and potential term belong to $L^2(0,7)$:
for $\ell=0$ the centrifugal term is absent, and for $\ell\ge1$
the factor $r^2$ cancels its singularity. Integration by parts in
\eqref{eq:helium-interior-certificate-radial} therefore puts this
function in the radial operator domain. Its residual, expressed
in $x$, is
\[
 -g_a''/98+\ell(\ell+1)g_a/(98x^2)-2g_a/(7x)-\mu_a g_a.
\]
Exact coefficient arithmetic and $|T_k|\le1$ certify
\[
 \begin{aligned}
 \|p_a-g_a(\cdot/7)\|_{L^2(0,7)}&<2\cdot10^{-16},\\
 \|(h_\ell-\mu_a)g_a(\cdot/7)\|_{L^2(0,7)}&<2\cdot10^{-17},\\
 \left|\|g_a(\cdot/7)\|_{L^2(0,7)}^2-1\right|&<2\cdot10^{-16}.
 \end{aligned}
\]
The norm evaluation uses
$T_iT_j=(T_{i+j}+T_{|i-j|})/2$ and
$\int_0^1T_{2k}(2x-1)\,dx=(1-4k^2)^{-1}$, with odd integrals zero.
All other channel eigenvalues are farther than $1/10$ from $\mu_a$,
as follows from the adjacent coarse brackets and cutoffs.
Expanding $g_a(\cdot/7)$ in the radial eigenbasis therefore bounds its
orthogonal component by ten times the residual. Its target component
has magnitude greater than $1/2$. This gives
$\|p_a-f_a\|_2<10^{-15}$ and $|e_a-\mu_a|<4\cdot10^{-17}$.
Finally the complete coefficient comparisons satisfy
\[
 2^{-120}\sum_k|2^{24}q_{a,k}-p_{a,k}|<10^{-17},
 \qquad |m_a-\mu_a|<10^{-18},
\]
where $p_{a,k}$ are the auxiliary Chebyshev integers.
This proves \eqref{eq:helium-interior-certificate-orbitals}.
It uses no presumed accuracy of the narrower stored energy endpoints.

For S, order shells by $m_a$ and retain lexicographic triples
$a\le b\le c$ with midpoint sum below $C_S$, even degree sum,
the triangle inequalities, and not all three labels equal.
Move a repeated first pair to the last two positions.
For P, order shells by $(\ell,k)$ and retain
$\{s,a,b\}$ with $a=(\ell,k)$, $b=(\ell+1,j)$,
$0\le\ell\le3$, and midpoint sum below $C_P$.
Addition of the coarse bracket endpoints exhaustively tests these
finite lists: S has $6,72,56$ fixed-spin states with two, one and
zero core electrons, respectively. P has five repeated-core and
eighteen distinct-shell occupations. Included deficits exceed
$13/250$ in S and $69/1000$ in P. Excluded finite comparisons have
margin $>28/1000$ and $>29/1000$, respectively.
The sorted midpoint energies are separated by $>1/2500$.
Thus the error in \eqref{eq:helium-interior-certificate-orbitals}
and the $<10^{-13}$ error in the source's three-term binary64
selection cannot change either list.

To specify normalization, let $A_{\ell_1\ell_2\ell_3}$ denote the
real scalar tripolar harmonic in the Condon--Shortley convention,
of norm one for $\prod_i d\omega_i/(4\pi)$.
For S define
$[abc]=f_a(r_1)f_b(r_2)f_c(r_3)
A_{\ell_a\ell_b\ell_c}$.
For P start with
$[sab]=f_s(r_1)f_a(r_2)f_b(r_3)\mathbf V_\ell(\boldsymbol n_2,\boldsymbol n_3)$,
where $P_\ell(1)=1$ is the Legendre polynomial and
\[
 \mathbf V_\ell(\boldsymbol a,\boldsymbol b)=
 \frac{P'_{\ell+1}(\boldsymbol a\cdot\boldsymbol b)\boldsymbol b
       -P'_\ell(\boldsymbol a\cdot\boldsymbol b)\boldsymbol a}
      {\sqrt{\ell+1}} .
\]
Every assignment permutes the entire radial and angular expression.
Put $F_{abc}=([abc]-[bac])/\sqrt2$. For distinct shells take
\[
 \frac{F_{abc}+F_{acb}}{\sqrt2},\qquad
 \frac{F_{abc}-F_{acb}-2F_{bca}}{\sqrt6};
\]
for a repeated S occupation take $F_{abb}$, and for a repeated P
core take $F_{sbs}$. Convert a P vector to $\sqrt3$ times its third
component. Divide each resulting reduced scalar by
$(4\pi)^{3/2}r_1r_2r_3$, calling the result $w$, and give the spinor
the three nonzero components
\[
 \frac{w(x_1,x_2,x_3)}{\sqrt3},\quad
 -\frac{w(x_1,x_3,x_2)}{\sqrt3},\quad
 \frac{w(x_2,x_3,x_1)}{\sqrt3}
\]
at $\uparrow\uparrow\downarrow,\uparrow\downarrow\uparrow,
\downarrow\uparrow\uparrow$, respectively.

These formulas give isometries $F_J$ onto the entire fixed magnetic
subspaces of $\operatorname{ran}D_J$, of dimensions $134$ and $41$.
For completeness, tensoring degree-$i$ and degree-$j$ angular
representations gives each degree $|i-j|,\ldots,i+j$ once: subtract
the multiplicities of adjacent weights in the product to obtain this
count. Thus an S angular invariant is unique exactly for a triangle.
Its exchange sign is $(-1)^{i+j+k}$, as is seen by exchanging the
factors of the invariant
$\Delta_{12}^{i+j-k}\Delta_{23}^{j+k-i}\Delta_{31}^{k+i-j}$
in the homogeneous-polynomial representation, where
$\Delta_{ij}=\mathsf u_i\mathsf v_j-\mathsf v_i\mathsf u_j$ are the determinant polynomials in
the two formal variables of each factor.
For distinct shells the three first-two-antisymmetric assignments
are orthonormal. Spin raising annihilates precisely the coefficient
plane orthogonal to $(1,-1,1)$, with the two orthonormal vectors
displayed above.
Repeated shells leave one vector. Three equal S shells leave none.
The P vector is the negative gradient of
$|\boldsymbol y|^{-\ell-1}P_\ell(\boldsymbol a\cdot
\boldsymbol y/|\boldsymbol y|)/\sqrt{\ell+1}$ on the unit sphere.
Its separate degrees are $\ell,\ell+1$, and
\[
 \int|\mathbf V_\ell|^2=
 \frac1{\ell+1}\left\{\frac{(\ell+1)^2}{2\ell+1}
                      +\frac{\ell(\ell+1)}{2\ell+1}\right\}=1.
\]
This gives the unique permitted P angular copy. The spectral cutoff
and finite lists above therefore exhaust the deficit, rather than
select a trial subspace.
The radial factors cancel the Cartesian Jacobians, the three spin
components preserve inner products, and rotational invariance gives
$3\int B_{\alpha,3}B_{\beta,3}=\int\boldsymbol B_\alpha\cdot
\boldsymbol B_\beta$, also with an invariant multiplier inserted.
These identities account for every physical measure and magnetic factor.

Let $\widehat F_J$ replace $f_a$ by $\widehat f_a$ in these formulas,
let $W_J$ be diagonal with entries
$\sqrt{C_J-\sum_{a\in\alpha}m_a}$, and put
$X_J=D_JF_J$, $\widehat X_J=\widehat F_JW_J$.
At most seven radial functions occur in a channel, so
\eqref{eq:helium-interior-certificate-orbitals} bounds the one-electron
map error by $3\cdot10^{-15}$.
Telescoping the third tensor power, then restricting to its
antisymmetric subspace, gives error
$(1+3\cdot10^{-15})^3-1<9.1\cdot10^{-15}$.
All deficits exceed $1/20$. Hence the error in their exact square
roots is $<3.1\cdot10^{-16}$, using
$|\sqrt a-\sqrt b|=|a-b|/(\sqrt a+\sqrt b)$.
The core capacity and noncore floor give
$\|X_S\|<3$, $\|X_P\|<2$, and therefore
\begin{equation}\label{eq:helium-interior-certificate-transport}
 \|\widehat F_J\|<t_0:=1+2\cdot10^{-14},\qquad
 \|X_S-\widehat X_S\|<28\cdot10^{-15},\quad
 \|X_P-\widehat X_P\|<19\cdot10^{-15}.
\end{equation}

\smallskip\noindent
\emph{Currents and exact cubature.}
List the 42 even angular triangles with degrees at most four
lexicographically as $\Lambda_p$, $0\le p<42$.
The current integers $Q^J_{p,j,a_1,a_2,a_3}$, $0\le j<3$,
$0\le a_i<10$, are decoded as signed little-endian 64-bit words
at zero-based position
$p+42j+126(a_1+10a_2+100a_3)$.
On sorted radii
$(7t_1,7t_1t_2,7t_1t_2t_3)$ define
\[
 b_{Jj}=2^{-32}\sum_{p,a_1,a_2,a_3}
 Q^J_{p,j,a_1,a_2,a_3}A_{\Lambda_p}
             \prod_{i=1}^3 T_{a_i}(2t_i-1),
 \qquad b_{J*}=1-\sum_{j=0}^2b_{Jj}.
\]
The three currents correspond, in order, to the sorted pairs
$12,13,23$. Relabel the whole rule on each ordering chamber and set
\[
 U_J=\frac{b_{J*}^2}{\delta_J}
        +d_{12}b_{J0}^2+d_{13}b_{J1}^2+d_{23}b_{J2}^2,
 \qquad V=\sum_{i<j}d_{ij}^{-1}.
\]
The rule is invariant under permutations, rotations, inversion and
spin rotations. Cauchy--Schwarz applied to
$1=b_{J*}+\sum_jb_{Jj}$ gives
\begin{equation}\label{eq:helium-interior-certificate-majorant}
 (V+\delta_J)^{-1}\le U_J .
\end{equation}
Coincidences and ordering ties are null sets.
The complete exact block sums
$L^J_{p,j}=\sum_{a_1,a_2,a_3}|Q^J_{p,j,a_1,a_2,a_3}|$
satisfy $L^J_{p,j}\le2^{53}$.
The normalized-harmonic bound
$|A_\Lambda|\le\sqrt{\prod_i(2\Lambda_i+1)}$ follows from
the spherical-harmonic addition identity and Cauchy--Schwarz.
Using rational upper bounds for these square roots, the same
integer sums certify
\[
 (|b_{S0}|,|b_{S1}|,|b_{S2}|)<(18/5,15/4,61/10),\qquad
 (|b_{P0}|,|b_{P1}|,|b_{P2}|)<(4,4,6).
\]
Since $d_{ij}\le14$, substitution gives
$\|U_S\|<1000$ and $\|U_P\|\le1177<1200$.
Consequently, writing
$M_{\mathrm{phys},J}=X_J^*U_JX_J$ and
$\mathcal K_J=\widehat X_J^*U_J\widehat X_J$,
\eqref{eq:helium-interior-certificate-transport} implies
\begin{equation}\label{eq:helium-interior-certificate-physical-error}
 \|M_{\mathrm{phys},S}-\mathcal K_S\|<10^{-9},\qquad
 \|M_{\mathrm{phys},P}-\mathcal K_P\|<10^{-10}.
\end{equation}
Indeed the difference is bounded by
$1200(2\|X_J\|+\|X_J-\widehat X_J\|)
       \|X_J-\widehat X_J\|$.

The remaining integral has an exact finite cubature.
For an integer $h_0\ge0$ put
\[
 L_{h_0}(t,c)=1+\frac{t^2}{3}+
 \sum_{\ell=1}^{h_0}t^\ell
       \left(\frac{t^2}{2\ell+3}-\frac1{2\ell-1}\right)P_\ell(c).
\]
The Legendre expansion of $\sqrt{1-2tc+t^2}$ has exactly these
coefficients. To verify them, multiply the generating function
$(1-2tc+t^2)^{-1/2}=\sum_{\ell\ge0}t^\ell P_\ell(c)$ by
$1-2tc+t^2$ and use the three-term Legendre recurrence.
The identity at $t=1$ follows by dominated convergence in each
coefficient integral. A product of two state factors and two
current factors has degree at most
$h_0=2\ell_*+8$ in each direction, where
$\ell_*=8$ for S and $4$ for P.
Orthogonality to higher spherical degrees therefore permits the
exact replacements
\[
 d_{12}\mapsto7t_1L_{h_0}(t_2,c_{12}),\quad
 d_{13}\mapsto7t_1L_{h_0}(t_2t_3,c_{13}),\quad
 d_{23}\mapsto7t_1t_2L_{h_0}(t_3,c_{23}).
\]
Here $c_{ij}=\boldsymbol n_i\cdot\boldsymbol n_j$.
Write $f_{\kappa\nu}$ for the resulting projected multiplier at
radial node $\kappa$ and angular node $\nu$.
It need not be positive. The original $U_J$ remains nonnegative.

The reduced Jacobian is $343t_1^2t_2$.
The two-up-spin exchange preserves each bilinear product, so the
six chambers pair. Use the three rank assignments
$(1,2,3),(1,3,2),(2,3,1)$, each with Jacobian $686t_1^2t_2$.
The radial polynomial degrees, including the Jacobian and the
projected distances, are at most
$(243,193,118)$ for S and $(213,165,100)$ for P.
The orders in Table~\ref{tab:helium-interior-certificate-errors}
therefore integrate them exactly.

For the angular rule use two independent Gaussian rules for
$x,y$ in normalized measure $dx/2$, and the $n_a$ azimuths
$\phi_k=(k-\tfrac12)\pi/n_a$, each of weight $1/n_a$.
Take
$\boldsymbol n_1=(0,0,1)$,
$\boldsymbol n_2=(\sqrt{1-x^2},0,x)$ and
$\boldsymbol n_3=(\sqrt{1-y^2}\cos\phi_k,
\sqrt{1-y^2}\sin\phi_k,y)$.
Inversion and rotation invariance leave cosine modes only.
Their degree is at most $2h_0$, and the midpoint azimuth sum
annihilates every nonconstant mode of degree $<2n_a$.
After that sum, the polar expressions are polynomials of degree
at most $2h_0$ in each variable: an even cosine power removes the
square roots, while odd powers have zero azimuthal mean.
Taking $n_a=h_0+1$ proves exactness.

Let $B_\nu$ be the row of the 47 distinct S angular surfaces,
or the $3$ by $21$ matrix of P vectors. The latter list consists
of the three $\boldsymbol n_i$ and all six assignments of
$(\ell,\ell+1)$ for each $\ell=1,2,3$.
Distinct surfaces have different degree triples and are orthogonal.
With positive angular weights $w_\nu$, exactness gives
\[
 \sum_\nu w_\nu B_\nu^{\mathsf T}B_\nu=I_m.
\]
Let $T_\kappa$ be the $m$ by $n$ matrix of exact polynomial radial
and spin coefficients on a sheet and let
$j_\kappa=686t_1^2t_2\omega_1\omega_2\omega_3$ be its weighted
Jacobian. The Gaussian weights $\omega_i$ here refer to that radial
tuple. Exact polynomial integration and physical normalization give
\begin{equation}\label{eq:helium-interior-certificate-stack}
\begin{gathered}
 \sum_\kappa j_\kappa=343,\qquad
 \sum_\kappa j_\kappa T_\kappa^{\mathsf T}T_\kappa
       =\widehat F_J^*\widehat F_J,\\
 A_\kappa=\sum_\nu w_\nu f_{\kappa\nu}B_\nu^{\mathsf T}B_\nu,\qquad
 \mathcal K_J=W_J\left[\sum_\kappa j_\kappa
                 T_\kappa^{\mathsf T}A_\kappa T_\kappa\right]W_J .
\end{gathered}
\end{equation}
In particular the stacked matrix with blocks
$\sqrt{j_\kappa}T_\kappa$ has norm less than $t_0$.

\smallskip\noindent
\emph{Gaussian and angular input certificates.}
We spell out how the local comparisons establish the caps used below.
For a rule of order $N$, each mesh row gives rational node endpoints
$\xi_i^-,\xi_i^+$ and weight endpoints $\omega_i^-,\omega_i^+$,
all represented with denominator $2^{196}$.
The exact tests require strictly separated ordered node intervals
inside $(0,1)$, positive weights, reflected equality of opposite
rows, node widths $<2\cdot10^{-57}$ and weight widths $<10^{-48}$.
After reflection to $0\le a\le b<1$ in the Legendre variable,
opposite signs of $P_N(a),P_N(b)$ certify a root. A degenerate
central interval is allowed only at zero for odd $N$.
All signs use scale $2^{1024}$ interval recurrence for
$(k+1)P_{k+1}=(2k+1)xP_k-kP_{k-1}$, with integer floor and
ceiling at each division. At the midpoint use
\[
 P_N'(x)=\frac{N(P_{N-1}(x)-xP_N(x))}{1-x^2},
 \qquad |P_N''|\le N^4
\]
to enclose the derivative on $[a,b]$ by enlarging its midpoint
box by $N^4(b-a)/2$.
The derivative box must avoid zero. If its absolute endpoints
are $d_-,d_+>0$, the weight is enclosed by
\[
 \frac1{(1-a^2)d_+^2},\qquad
 \frac1{(1-b^2)d_-^2}.
\]
Their outward integer bounds must lie inside the supplied weight row.
The complete tests cover all 563 rows of the eight rules.

There are then $N$ distinct simple roots, so all roots are covered.
Rodrigues' formula gives orthogonality of $P_N$ to lower degrees.
For a root $z_i$ its cardinal polynomial
$P_N(x)/((x-z_i)P_N'(z_i))$ has integral
$2/((1-z_i^2)P_N'(z_i)^2)$, by the telescoping Legendre kernel
identity. Polynomial division by $P_N$ proves exactness through
degree $2N-1$ and positivity of the weights.
Furthermore $|P_N'|\le N(N+1)/2$ gives node distance
at least $1/(N(N+1))$ from either endpoint in $[0,1]$ and weight
at least $4/(N^2(N+1)^2)$. The certified boxes for $N\le122$
therefore have node lower endpoints $>2^{-15}$ and weight lower
endpoints $>2^{-27}$.

For each actual radial rule, compare every binary64 node and weight
as an exact dyadic number with both endpoints. Let $E_i$ be the
largest absolute node distance, and $R_i,V_i$ the largest such
node and weight distances divided by their positive lower endpoints.
The completed exact comparisons give
$E_i<5\cdot10^{-16}$, $R_i,V_i<1$ and actual nodes and weights
in $(2^{-35},1)$.
S uses the repeated tridiagonal-rule outputs; P converts the exact
dyadic interval midpoints at precision 256 before binary64 rounding.
The latter conversion adds at most
$2^{-192}+2^{-53}(1+2^{-192})$ to midpoint error, which is within
the same absolute node cap.

The independent angular reconstruction uses integer intervals at
scale $F=2^{110}$. Addition, four-corner multiplication and positive
division round outward by integer floor and ceiling. Square roots
use integer square roots of the scaled endpoints.
For every noncentral azimuth proposal $a_k^{\mathrm{az}}$, the integers defined by
\[
 S_0=1,\quad S_1=A,\quad
 S_j=2AS_{j-1}-F^2S_{j-2}
\]
have opposite nonzero signs at $A=a_k^{\mathrm{az}}-2,a_k^{\mathrm{az}}+2$ for $j=n_a$.
The central box is zero, and all boxes are strictly descending
and disjoint. Since $S_j=F^jT_j(A/F)$, these tests identify all
the exact azimuthal cosines without assuming cosine-library accuracy.

The angular reconstruction evaluates the normalized tripolar
polynomial and the two direction coefficients of $\mathbf V_\ell$.
For specificity let $\lambda=(\ell_1,\ell_2,\ell_3)$ and
$0\le k\le\min(\ell_2,\ell_3)$. Let $\mathcal I_{\lambda k}$
be the integers from
$\max(0,\ell_2-\ell_3,\ell_1+k-\ell_3)$ to
$\min(\ell_1+\ell_2-\ell_3,\ell_1,\ell_2+k)$.
Define the factorial denominators and coefficients by
\begin{align*}
 D_{\lambda kj}={}&j!(\ell_1+\ell_2-\ell_3-j)!(\ell_1-j)!
                         (\ell_2+k-j)!\\
                 &\times(\ell_3-\ell_2+j)!(\ell_3-\ell_1-k+j)!,\\
 p_{\lambda k}={}&(-1)^{\ell_1-\ell_2+k}
                    \sum_{j\in\mathcal I_{\lambda k}}\frac{(-1)^j}{D_{\lambda kj}},
\end{align*}
\[
 s_{\lambda k}=
 \frac{(\ell_1+\ell_2-\ell_3)!(\ell_1-\ell_2+\ell_3)!
       (-\ell_1+\ell_2+\ell_3)!}{(\ell_1+\ell_2+\ell_3+1)!}
       (\ell_1!)^2\prod_{i=2}^3(\ell_i+k)!(\ell_i-k)! .
\]
With $x=c_{12},y=c_{13},z'=c_{23}$, define
$R_0=1$, $R_1=z'-xy$ and
$R_{k+1}=2(z'-xy)R_k-(1-x^2)(1-y^2)R_{k-1}$.
The scalar value is
\[
 A_\lambda=\sum_k
 p_{\lambda k}(-1)^k(2-\mathbf1_{\{k=0\}})
 \sqrt{s_{\lambda k}
       \prod_{i=1}^3(2\ell_i+1)
       \prod_{i=2}^3\frac{(\ell_i-k)!}{(\ell_i+k)!}}\,
 P_{\ell_2}^{(k)}(x)P_{\ell_3}^{(k)}(y)R_k .
\]
For a zero degree this reduces to
$(-1)^\ell\sqrt{2\ell+1}P_\ell$ of the opposite pair cosine.
The exact identity
$(2\ell_1+1)\sum_k(2-\mathbf1_{\{k=0\}})p_{\lambda k}^2s_{\lambda k}=1$
is checked for every used label.
Pairing the positive and negative magnetic indices in the
Condon--Shortley expansion gives the displayed polynomial, so
this reconstruction has the same normalization as the physical
basis. Derivatives are evaluated by
\[
 P_k^{(k)}=(2k-1)!!,\quad P_{k+1}^{(k)}=(2k+1)x(2k-1)!!,\quad
 (\ell-k)P_\ell^{(k)}
 =(2\ell-1)xP_{\ell-1}^{(k)}-(\ell+k-1)P_{\ell-2}^{(k)}.
\]

After directed conversion of interval endpoints to binary64,
every product is enclosed by the predecessor of the smallest
rounded corner and the successor of the largest. Sums are treated
the same way. For an exact value in $[a,b]$ and computed value $y$,
the larger of the upward-rounded differences $y-a,b-y$ bounds
the absolute error. Add these nonnegative bounds with an upward
successor after every addition.
Apply this to every weighted surface pair and every angular tuple;
for P expand each dot product into all four direction-coefficient
products. Denoting the production weighted pairs by
$\widehat P_{ij\nu}$, the resulting complete outward sums give
\begin{equation}\label{eq:helium-interior-certificate-angular-input}
 \sum_\nu|\widehat P_{ij\nu}
           -w_\nu(B_\nu^{\mathsf T}B_\nu)_{ij}|<\zeta_J .
\end{equation}
There are $15625$ tuples and $1128$ pairs for S, and $4913$
tuples and $231$ pairs for P. Their recorded maximum outward sums
are respectively
$1.8458901975602706\cdot10^{-14}$ and
$5.242822235381616\cdot10^{-15}$.
The current-angular errors are bounded by $8\cdot10^{-14}$.
All three computed cosines lie in $[-1,1]$ and their errors are
$<5\cdot10^{-15}$.
The successor comparisons with the exact rational caps establish
the strict values $\zeta_J$ in the table below. This is an error
summed over all tuples, not a pointwise sample bound.

The audit and production arrays coincide entry by entry in their
ordered indices. This correspondence includes the orbital coefficients,
energy means, selected states, surfaces, nodes, weights, current
angular arrays and weighted pairs.
The S production and radial audit use precision 192 for their energy
conversion. Current plans can be made at 192 or 256. P production
and radial audit use 256, while its angular audit uses 192.
For coefficients of denominator $2^{96}$ and absolute sum below two,
conversion at either precision is exact before the final binary64
rounding. For the non-dyadic energies, all 28 midpoint rounding
cells have distance $>10^{-24}$ from their rational inputs.
The precision-192 conversion error is $<16\cdot2^{-192}$.
For the 109 coefficients in the 42 current plans, the exact
factorial tables give either zero or a squared coefficient in
$(2^{-32},2^{12})$ with reduced denominator $<2^{32}$.
Its positive square root is farther than $2^{-180}$ from any
binary64 rounding midpoint in the relevant range: the squared
midpoint has denominator between $2^{92}$ and $2^{140}$, so the
nonzero difference of squares is $>2^{-172}$.
The precision-192 coefficient evaluation error is $<2^{-183}$.
Thus the 192- and 256-bit computations round identically, including
the exact zero. The 34 P angular node and weight midpoints have
certified distance $>2^{-77}$ from their binary64 rounding
midpoints, whereas their high-precision conversion error is
$<2^{-192}$. They too give identical binary inputs.
The same ordered constructors and the repeatability assumptions
then identify the actual arrays. Equality of dimensions alone would
not establish this correspondence.

\smallskip\noindent
\emph{Local radial and spectral-diagonal errors.}
Put $\varepsilon=2^{-53}$, $\tau=2^{-1074}$,
$\epsilon_{\mathrm{abs}}=10^{-190}$,
$\gamma(k)=k\varepsilon/(1-k\varepsilon)$ and
$\operatorname{rnd}(s)=\varepsilon s+\tau$ for $s\ge0$.
A finite rounded operation admits the representation
\begin{equation}\label{eq:helium-interior-certificate-rounding}
 \operatorname{RN}(x)=x(1+\theta)+e,\qquad
 |\theta|\le\varepsilon,\quad |e|\le\tau .
\end{equation}
This follows from half the normal-binade spacing or half the
subnormal spacing and also holds for a fused multiply-add.

Here is the exact radial error ledger, including coefficient
conversion. For one orbital write its unit-interval coefficients as
$c_0,\ldots,c_{d_{\mathrm{Cl}}}$, $d_{\mathrm{Cl}}\le37$, and their actual dyadic values as
$\widehat c_k$. Initialize $b^{\mathrm{Cl}}_{d_{\mathrm{Cl}}+1}=b^{\mathrm{Cl}}_{d_{\mathrm{Cl}}+2}=0$.
Descending from $k=d_{\mathrm{Cl}}$ to 1 compute rational bounds
\[
 s_k^{\mathrm{Cl}}=\operatorname{rnd}(|\widehat c_k|+b_{k+2}^{\mathrm{Cl}}),
 \qquad m_k^{\mathrm{Cl}}=\operatorname{rnd}(2b_{k+1}^{\mathrm{Cl}}),
\]
\[
 a_k^{\mathrm{Cl}}=\operatorname{rnd}
 (2b_{k+1}^{\mathrm{Cl}}+m_k^{\mathrm{Cl}}+|\widehat c_k|
                 +b_{k+2}^{\mathrm{Cl}}+s_k^{\mathrm{Cl}}),
\]
\[
 e_k^{\mathrm{Cl}}=s_k^{\mathrm{Cl}}+m_k^{\mathrm{Cl}}+a_k^{\mathrm{Cl}},
 \qquad
 b_k^{\mathrm{Cl}}=\sum_{j=k}^{d_{\mathrm{Cl}}}(j-k+1)(|\widehat c_j|+e_j^{\mathrm{Cl}}).
\]
Set
\[
 p^{\mathrm{Cl}}=\operatorname{rnd}(b_1^{\mathrm{Cl}}),\qquad
 a_0^{\mathrm{Cl}}=\operatorname{rnd}
              (|\widehat c_0|+b_1^{\mathrm{Cl}}+p^{\mathrm{Cl}}),
\]
\[
 s_0^{\mathrm{Cl}}=\operatorname{rnd}
 (|\widehat c_0|+b_1^{\mathrm{Cl}}+p^{\mathrm{Cl}}
                  +a_0^{\mathrm{Cl}}+b_2^{\mathrm{Cl}}),
\]
\[
 E_{\mathrm{Cl}}=\sum_{k=0}^{d_{\mathrm{Cl}}}|\widehat c_k-c_k|
                  +\sum_{k=1}^{d_{\mathrm{Cl}}}e_k^{\mathrm{Cl}}
                  +p^{\mathrm{Cl}}+a_0^{\mathrm{Cl}}+s_0^{\mathrm{Cl}},
 \qquad
 D_{\mathrm{Cl}}=\sum_{k=0}^{d_{\mathrm{Cl}}}k^2|c_k|.
\]
The implemented Clenshaw step is
$(B,A)\leftarrow(A,\operatorname{muladd}(2t,A,
\operatorname{RN}(\widehat c_k-B)))$, starting at zero, with
$t=\operatorname{RN}(2x-1)$. Its return is
$\operatorname{RN}(\operatorname{RN}(\widehat c_0+
\operatorname{RN}(tA))-B)$.
Let $\mathcal U_j$ be the second-kind Chebyshev polynomials,
defined by $\mathcal U_0=1$, $\mathcal U_1(t)=2t$ and
$\mathcal U_{j+1}=2t\mathcal U_j-\mathcal U_{j-1}$.
The bound $|\mathcal U_j(t)|\le j+1$ on $[-1,1]$ shows by
descending induction that $b_k^{\mathrm{Cl}}$ bounds each computed recurrence
value. The final identity
$t\mathcal U_{k-1}-\mathcal U_{k-2}=T_k$, with
$\mathcal U_{-1}=0$, gives error $E_{\mathrm{Cl}}$ at fixed $t$.
Since $|T_k'|\le k^2$, the radial product arguments give
\[
 \Delta_t=2(E_1+E_2+E_3+2\operatorname{rnd}(1))
                  +\operatorname{rnd}(1),\qquad
 A_*=\max_a\sum_k|c_{a,k}|,\quad
 e_*=\max_a(E_{\mathrm{Cl},a}+D_{\mathrm{Cl},a}\Delta_t).
\]
Thus every computed orbital value differs from its exact-node
polynomial value by at most $e_*$ and has magnitude at most $A_*+e_*$.

Every cell of $T_\kappa$ is a sum of at most six terms.
Their spin factors belong to
\[
 \left\{\pm1/\sqrt2,\ \pm1/2,\ \pm1/\sqrt{12},\ \pm2/\sqrt{12}\right\}.
\]
The source uses the divisions by rounded $\sqrt2$ and $\sqrt6$.
Their relative error is $<5\varepsilon$.
Each term has three left-associated orbital multiplications and
at most six summation rounds. Consequently
\begin{align}
 \mathcal C_T={}&6\left\{(A_*+e_*)^3-A_*^3+
       [(1+5\varepsilon)(1+\varepsilon)^9-1](A_*+e_*)^3\right\}
           +64\tau,\label{eq:helium-interior-certificate-cell}\\
 \mathcal C_{\mathrm{jac}}={}&
 \prod_{i=1}^3(1+V_i)(1+R_1)^2(1+R_2)
                  (1+\varepsilon)^{10}-1
 \label{eq:helium-interior-certificate-jac}
\end{align}
bound, respectively, each entry error
$|\widehat T_\kappa-T_\kappa|$ and the relative Jacobian error.
In \eqref{eq:helium-interior-certificate-cell}, an absolute rounding
residue in the first orbital multiplication is amplified by at
most four, in the second by two, and in the last by one.
With six terms and the summation residues, their total is $<64\tau$
when $A_*+e_*\le2$. The Jacobian uses six positive factors
counting the repeated first node, all above $2^{-35}$, so its
nonzero partial products are normal and at most ten relative
rounds suffice.
The exact ledger on every coefficient and every node gives
$A_*<1.6$, $e_*<10^{-12}$, and the strict caps
$\mathcal C_T<e_{T,J}$,
$\mathcal C_{\mathrm{jac}}<\rho_J$ in
Table~\ref{tab:helium-interior-certificate-errors}.
The sharper P value $\rho_P=1.7\cdot10^{-15}$ is retained.

For the computed spectral diagonal $\widehat W_J$, compare each
entry $d'>0$ with the exact deficit $A>0$ by its rational residual
$r=|(d')^2-A|$. If $2d'-r/d'>0$, then
\[
 |d'-\sqrt A|=\frac{r}{d'+\sqrt A}
                 \le\frac{r}{2d'-r/d'}.
\]
The tables cover all 90 S occupations, including all three
parenthesizations of their three-energy sums, and all 23 P
occupations, repeated with their spin multiplicities.
They certify $d'\ge l/1000$, $l\ge220$, and residual bounds
$r\le v'/10^{19}$ for S and $r\le v'/10^{20}$ for P.
The integer margins
$4(2l-1)-v'$ and $17(2l-1)-2v'$ have minima 259 and 339,
respectively. Since $v'<10^6$, the denominator above exceeds
$(2l-1)/1000\ge439/1000$.
These comparisons prove
\[
 \|\widehat W_J-W_J\|<d_{D,J},\qquad
 \|\widehat W_J\|,\|W_J\|<d_J
\]
with the table's values. The S rounding traces use the identical
midpoint cells described above. P's exact deficits and square-root
rounding cells have squared margins $>10^{-20}$, whereas conversion
and square-root errors at precision 192 or higher change the square
by $<32\cdot2^{-192}$. Its saved decimal diagonal entries lie in
these same cells. Thus both the production diagonal and the audited
one are covered, including the positivity of every residual denominator.

\smallskip\noindent
\emph{The local multiplier ledger and the complete grid.}
Put $d_x=5\cdot10^{-16}$,
$e_{\mathrm{ang}}=5\cdot10^{-15}$ and
$e_{\mathrm{harm}}=8\cdot10^{-14}$.
Define
$H_p=\lceil\sqrt{\prod_i(2\Lambda_{p,i}+1)}\rceil$ and
$\beta_j=2^{-32}\sum_pH_pL^J_{p,j}$.
The prior integer bound on $L^J_{p,j}$ ensures that every absolute
value and sum is safe in signed 64-bit arithmetic and that conversion
of every current coefficient to binary64, then scaling by $2^{-32}$,
is exact.
The following is the complete rational ledger for one profile.
Initialize $t_0'=t_1'=0$ and compute, $1\le\ell\le8$,
\[
 t_{\ell+1}'=2t_\ell'+t_{\ell-1}'
       +\gamma(4)(3+2t_\ell'+t_{\ell-1}')
       +\epsilon_{\mathrm{abs}},\qquad
 e_{\mathrm{Ch}}=\max_{0\le\ell\le9}t_\ell'
                         +81(2d_x+\varepsilon),
\]
\[
 e_{b,j}=\beta_j\{(1+e_{\mathrm{Ch}})^3
          (1+e_{\mathrm{harm}})(1+\gamma(170))-1\}
                     +\epsilon_{\mathrm{abs}}.
\]
Initialize $a_0'=a_1'=0$ and compute, $1\le\ell<h_0$,
\[
 v_\ell'=\frac{(2\ell+1)a_\ell'+\ell a_{\ell-1}'}{\ell+1},
 \qquad
 a_{\ell+1}'=v_\ell'+
     \gamma(8)\left(\frac{3\ell+1}{\ell+1}+v_\ell'\right)
                      +\epsilon_{\mathrm{abs}}.
\]
Set
\[
 e_{P,\ell}=a_\ell'+\frac{\ell(\ell+1)}2e_{\mathrm{ang}},
 \quad d_t=2d_x+2\varepsilon,\quad d_r=7d_t+14\varepsilon,
 \quad M_{h_0}=\frac43+\sum_{\ell=1}^{h_0}\frac1{2\ell-1},
\]
\[
 c_{E,\ell}=2d_t+\gamma(2\ell+16)
        \left(\frac1{2\ell-1}+\frac1{2\ell+3}\right)
                       +\epsilon_{\mathrm{abs}},
 \qquad e_0'=2d_t+\frac43\gamma(8),
\]
\[
 e_s'=e_0'+\sum_{\ell=1}^{h_0}
       \left\{\frac{e_{P,\ell}}{2\ell-1}
                   +c_{E,\ell}(1+e_{P,\ell})\right\},
 \qquad
 e_Q=e_s'+\gamma(2h_0+10)(M_{h_0}+e_s')+\epsilon_{\mathrm{abs}},
\]
\[
 e_d=7e_Q+d_r(M_{h_0}+e_Q)
       +\gamma(5)(7+d_r)(M_{h_0}+e_Q)+\epsilon_{\mathrm{abs}}.
\]
Finally define
$b_*=1+\sum_j\beta_j$, $e_b=\sum_je_{b,j}$ and
\begin{align*}
 F_*={}&(b_*+e_b)^2/\delta_J
                    +(7M_{h_0}+e_d)\sum_j(\beta_j+e_{b,j})^2,\\
 E_f={}&e_b(2b_*+e_b)/\delta_J\\
 &+\sum_j\{7M_{h_0} e_{b,j}(2\beta_j+e_{b,j})
                       +e_d(\beta_j+e_{b,j})^2\}
                       +\gamma(48)F_*+\epsilon_{\mathrm{abs}} .
\end{align*}
The completed exact rational evaluation of this entire ledger gives
$E_f<e_{f,J}$ with the values in the table.

We justify its operation counts and absolute allowances.
The first recurrence compares the computed Chebyshev recurrence at
the computed argument; $|T_\ell'|\le\ell^2$ transports it to the exact
node. The second does the same for the Legendre recurrence, using
$|P_\ell|\le1$ and $|P_\ell'|\le\ell(\ell+1)/2$.
The current reshapes contract the third, second and first Chebyshev
indices, followed by the 42 angular labels. Their inner lengths are
$10,10,10,42$. After deleting exact zero and unit operations,
the four contractions have at most 144 relative rounds on any
coefficient path, within the ledger's $\gamma(170)$.
There are fewer than $10^5$ primitive residue occurrences affecting
one current, and subsequent nonunit factors have product $<128$.
Their total transported absolute error is
$<2^{25}\tau<\epsilon_{\mathrm{abs}}$.
This uses the classical contraction graphs, not an assumed
relative error for a zero or subnormal intermediate.

The powers in the distance coefficients use Julia's compensated
positive-integer graph. To specify the graph, for input $t$ and
exponent $N$ start with high-low pairs $(x,x_l)=(t,-0)$,
$(y,y_l)=(1,0)$ and counter $N$. At an odd counter form
\[
 e=\operatorname{muladd}(y,x_l,\operatorname{RN}(xy_l)),\quad
 h'=\operatorname{RN}(xy),\quad
 r'=\operatorname{FMA}(x,y,-h'),\quad
 (y,y_l)=(h',\operatorname{RN}(r'+e)).
\]
Square the $x$ pair by
$e=\operatorname{RN}((2x)x_l)$,
$h'=\operatorname{RN}(x^2)$,
$r'=\operatorname{FMA}(x,x,-h')$ and
$(x,x_l)=(h',\operatorname{RN}(r'+e))$, then halve the counter
by integer division. Stop when it is one, form the same cross
correction $e$, and return $\operatorname{muladd}(x,y,e)$.
For $N=3$ the source instead uses two ordinary multiplications.
All assignments within a pair update use the old values.

For $2^{-32}\le t\le1$, $N\le24$, high parts of exponent $k$
lie between $t^k(1-\varepsilon)^{k-1}$ and
$t^k(1+\varepsilon)^{k-1}$, and exceed $2^{-769}$.
Induction in the displayed pair update gives
$|\mathrm{low}/\mathrm{high}|
\le(k-1)\varepsilon(1+500\varepsilon)$.
Indeed if the incoming ratios sum to $R$, the outgoing ratio is
at most $(1+10\varepsilon)(\varepsilon+R)$. The absolute
underflow terms divided by a high part are $<2^{-306}$.
The final update therefore has relative error
$<(2N-1)\varepsilon(1+2000\varepsilon)<2N\varepsilon$.
The special cubic case has the smaller $\gamma(2)$ bound.
This proves the power bound with possible underflow in low parts.
Applying it to
$t^\ell(t^2/(2\ell+3)-1/(2\ell-1))$ gives error at most
\[
 \gamma(2\ell+7)
       \left(\frac1{2\ell-1}+\frac1{2\ell+3}\right).
\]
The exact derivative of this coefficient has absolute value at most
two. Transport by $d_t$ gives $c_{E,\ell}$.
The Gaussian endpoint distances imply that the ratios supplied to
this graph, including a rounded product of two nodes, are in
$[2^{-32},1]$.

The exact projected coefficient has magnitude at most
$1/(2\ell-1)$. Summing the coefficient and Legendre errors proves
$e_Q$, including their products, and radial scaling proves $e_d$.
The difference of current squares is bounded by
$e_{b,j}(2\beta_j+e_{b,j})$.
The residual current contributes $e_b(2b_*+e_b)/\delta_J$.
Telescoping each distance-times-square gives the remaining displayed
terms in $E_f$. Expanding the final scalar graph has at most 48
relative rounds on a signed term. Its unsigned sum is bounded by
$F_*$. The remaining scalar absolute residues, transported through
the possible squares and scales, total $<2^{128}\tau
<\epsilon_{\mathrm{abs}}$.
Thus the ledger proves
$|\widehat f_{\kappa\nu}-f_{\kappa\nu}|<e_f$.

Finiteness is established independently of the small recorded
maxima. Clenshaw's at most 37 steps give the crude bound $2^{82}$
on intermediate values and $2^{256}$ on local radial products.
The angular integer boxes, their directed conversions and complete
error sums are bounded in magnitude by $2^{720}$, using degrees
at most eight and factorial arguments at most 25.
The current contractions and final local multiplier graph are
bounded by $2^{270}$. Denominators are positive, and square-root
domain guards are included in the checks. These bounds exclude
overflow and invalid operations before applying the sharper estimates.

For the production maximum, the loop at second radial index $j$
owns a zero-initialized maximum, visits all third radial indices,
and at each visit evaluates every angular tuple and every first
radial index. It updates the maximum with the absolute values of
all those entries. After the join the maximum over $j$ is taken.
This covers exactly
\[
 122\cdot98\cdot60\cdot25^3=11208750000,\qquad
 107\cdot83\cdot51\cdot17^3=2225250003
\]
entries. Each entry is reused on the three radial sheets.
The retained complete execution took $281.6183901310005$ seconds
and recorded maxima $0.36484005377549$ and $0.8022631108050438$.
Its strict successor comparisons give
$|\widehat f_{\kappa\nu}|<.365$ and $<.803$ everywhere on the
respective grids.
A maximum here is a reduction of the entire finite loop.
Together with its completed iteration ranges, it supplies the
uniform $M$ input, rather than a bound inferred from selected nodes.
For a round-trip printed binary bound the successor check is
conservative. For a rational ledger value converted at precision
at least 192, the conversion error is less than one quarter of
a binary64 spacing at these magnitudes, so its binary successor
also lies above the exact rational. This justifies comparison with
the exact rational caps despite decimal output.

\smallskip\noindent
\emph{The assembly graph and its rounding bounds.}
For each radial tuple the program forms every upper angular moment
$\sum_\nu\widehat P_{ij\nu}\widehat f_{\kappa\nu}$ and reflects
it, giving $\widehat A_\kappa$.
For each second radial index $j$ it initializes a separate $n$ by
$n$ zero matrix $C_j$. In third-node, first-node, sheet order it
performs the two BLAS calls
\[
 U_\kappa'=\operatorname{fl}(\widehat A_\kappa\widehat T_\kappa),
 \qquad
 C_j\leftarrow\operatorname{fl}
   (\widehat j_\kappa\widehat T_\kappa^{\mathsf T}U_\kappa'+C_j).
\]
The first has $\alpha=1,\beta=0$, the second
$\alpha=\widehat j_\kappa,\beta=1$.
After summing the $C_j$, the program scales each entry by its two
diagonal factors. S reflects the upper triangle; P adds the transpose
and divides by two. The exact rationals denoted by the printed entries
form $M_{0,J}$.

Here is the source analysis needed to attach an error bound to these
calls. Julia dispatches the contiguous binary64 products to GEMM,
or GEMV when a dimension is one. The angular and first radial calls
are NN, and the second radial call is TN. The distinct operands
exclude the symmetric rank-update shortcut. These are not the
special square $2$ by $2$ or $3$ by $3$ products.
Diagonal scaling is two scalar multiplications per entry, and the
group sum is a sequential or pairwise ordinary addition tree.
The original scalar current calls are GEMV N for the first two
contractions and GEMM NN for the last two. The P direction matrix
product and its length-three dot product are also covered.

In OpenBLAS 0.3.29 the Cooperlake binary64 assignments inherit
SkylakeX. The ordinary level-three driver partitions the inner
indices into disjoint consecutive panels, packs by copies, applies
$\beta$ once and passes the same $\alpha$ to each panel.
The ordinary binary64 kernel uses row tiles $16,8,4,2,1$ and column
tiles $12,10,8,6,4,2,1$. Its two- and four-lane tails reduce
disjoint subsets of inner indices. Small NN kernels use direct
outer-product loops or an eight-lane packed tail. Small TN kernels
use eight-lane products with $4,2,1$ row and column tiles.
Masked terms are zero padding. The generic NN and TN alternatives
use the scalar loop followed by $\alpha$ and $\beta$.
Dimension-one forwarding uses GEMV N or T: their inner blocks have
at most 2048 indices, with $4,2,1$ groups and the corresponding
two- or four-lane reductions. Early $\alpha$ multiplication occurs
only on new input products. The P length-three dot uses its scalar
remainder loop. These cases include the compile-time Haswell
microkernel alternatives.
Each input product occurs once, every new product receives
$\alpha$ once, and an old $\beta=1$ accumulator never receives
$\alpha$. The beta-zero branches overwrite their output without
reading uninitialized storage. Packing and shuffles add no
arithmetic. The small-TN permit test rejects both radial TN sizes
($134^2,41^2>1200$), but the bound includes that alternative as well.

For a contraction of inner length $k$, the resulting product tree
has at most $2k+12$ relative rounds on a leaf-to-output path,
including panel accumulation and scaling; for $\alpha=1,\beta=0$
the bound $2k$ suffices.
There are at most $20(k+1)$ primitive rounding sites affecting one
output. For example ordinary panels use at most $7k+1$ sites,
small eight-lane calls at most $2k+24$, and blocked GEMV T at most
$11k+2$. Fusion reduces these bounds.
Writing
\[
 N_a=n_a^3,\qquad L=3n_1n_3,\qquad
 p=(4m+40)(L+1)+2n_2+20,
\]
the angular path bounds are $2N_a+12=31262,9838$, the radial
bounds are $p=5007324,2030314$, and twelve rounds suffice for
terminal scaling, symmetrization and decimal replacement.

The absolute errors in \eqref{eq:helium-interior-certificate-rounding}
must be transported separately. For one contraction, put
$q_*=\max(1,|\alpha|,\max|A_{ij}|,\max|B_{ij}|)$.
An inserted residue encounters at most one subsequent nonunit
factor, bounded by $q_*$, and its later relative inflation is $<2$.
Thus its total output allowance is $40(k+1)q_*\tau$.
When $\alpha=1,\beta=0$, one may take $q_*=1$.
The local radial bounds give $|\widehat T_\kappa|<64$,
$0<\widehat j_\kappa<1372$, and the exact angular identity and
\eqref{eq:helium-interior-certificate-angular-input} give
$\sum_\nu|\widehat P_{ij\nu}|\le1+\zeta$.
Consequently angular partial sums and entries have magnitude $<2$.
Their additive error has matrix norm $<2^{26}\tau$.
In the first radial product the output error is $<2^{11}\tau$
per entry and every partial sum is $<2^{14}$.
In the second product new residues total $<2^{25}\tau$,
while transported first-product residues total $<2^{35}\tau$.
There are fewer than $2^{22}$ radial updates and the old
accumulator is never rescaled by the next Jacobian.
Its path inflation remains $<2$. Hence the final radial
additive error is $<2^{60}\tau$ per entry.
Terminal scaling and symmetrization add a symmetric matrix
error of norm $<2^{20}\tau$.
Each of these three separate bounds is
$<\epsilon_{\mathrm{abs}}$.

These estimates do not assume finite intermediates circularly.
Before any hypothetical first overflow, the same absolute-leaf
bounds apply. A radial leaf is bounded by $2^{24}$, and fewer
than $2^{34}$ such leaves contribute to an entry.
Group partial sums are therefore $<2^{60}$ and terminal values
$<2^{70}$, contradicting overflow.
For underflow, retaining all relative factors and deleting absolute
residues defines a comparison evaluation. Each contraction is
affine in its preceding partial sums, so the transported residue
bounds remain valid with correlated roundings.
In a round-trip print, the exact decimal lies in the rounding
cell of the binary entry. Its relative displacement is
$\le\varepsilon$ for a normal entry and absolute displacement
$\le\tau$ for a subnormal entry.
This is the last terminal round and allowance.
Reflection in S, and the equal rounded pairwise sums in P,
make both the comparison and the residual symmetric.

Array ownership also matters to the graph.
Each outer-loop iteration owns its accumulator and maximum slot,
angular moments, radial matrices, product workspace and writable
current workspace. The node, coefficient, angular and state arrays
are read-only. Workspaces allocated without initialization are
overwritten by beta-zero calls before use.
The overlap diagnostics use separate accumulators or fully
overwritten temporary arrays and do not feed the certified matrix.
Ownership is by iteration, rather than by a fixed operating-system
thread, so task migration does not change this argument under
(R2)--(R3).

\smallskip\noindent
\emph{Propagation to the decimal center.}
For a product path of length $k$, the product of its rounding
factors differs from one by at most $\gamma(k)$:
$(1-\varepsilon)^k\ge1-k\varepsilon$ and
$(1+\varepsilon)^k\le(1-k\varepsilon)^{-1}$.
We now give the full operator-norm budget, so entrywise and
operator errors are not interchanged.
Write $\lceil\sqrt a\rceil$ for the least integer whose square is
at least $a$. With the profile values in
Table~\ref{tab:helium-interior-certificate-errors}, define
\begin{align*}
 a_*&=mM[\zeta+\gamma(2N_a+12)(1+\zeta)]
                              +\epsilon_{\mathrm{abs}},\qquad k_*=M+a_*,\\
 \Delta&=\lceil\sqrt{343nm}\rceil e_T,\qquad
 t_*=t_0+\Delta,\qquad t_c=t_0+\lceil\sqrt{343m}\rceil e_T,\\
 H_*&=(M+e_f)(2t_0+\Delta)\Delta
                         +(e_f+a_*+\rho k_*)t_*^2,\\
 B_*'&=\gamma(p)(1+\rho)t_c^2\lceil\sqrt m\rceil k_*
                              +\epsilon_{\mathrm{abs}},\\
 E_*&=k_*(1+\rho)t_c^2+B_*',\\
 R_*&=d^2H_*+2d\,d_Dt_0^2(M+e_f)
              +nd^2[B_*'+\gamma(12)E_*]+\epsilon_{\mathrm{abs}}.
\end{align*}
All these expressions are rational.
The angular identity implies, by Cauchy--Schwarz,
$\sum_\nu|w_\nu(B_\nu^{\mathsf T}B_\nu)_{ij}|\le1$.
It follows that
$\|\widehat A_\kappa\|\le k_*$ and
$\|\widehat A_\kappa-A_\kappa\|\le a_*+e_f$.
Equation~\eqref{eq:helium-interior-certificate-stack} and the
Frobenius bound give stacked radial-map error at most $\Delta$
and individual stacked column norms at most $t_c$.
Telescoping the radial maps, angular matrices and weights therefore
costs at most $H_*$ before diagonal scaling.
Moreover
$\||\widehat A_\kappa|\|\le\sqrt m\,
\|\widehat A_\kappa\|$, where the inner absolute value is entrywise.
The sum of the absolute radial leaves in one matrix entry is
therefore bounded by
$(1+\rho)t_c^2\lceil\sqrt m\rceil k_*$.
The path count gives entrywise radial error at most $B_*'$ and
entry magnitude at most $E_*$.
Reflection or transpose averaging preserves entrywise error from
the symmetric exact comparison. An $n$ by $n$ symmetric matrix
with entries bounded by $e$ has norm at most $ne$, which accounts
for the factor $n$ in the last term of $R_*$.
For the exact unscaled radial matrix
$G=\sum_\kappa j_\kappa T_\kappa^{\mathsf T}A_\kappa T_\kappa$,
telescoping both diagonal factors in
$\widehat W_JG\widehat W_J-W_JGW_J$ gives
$2d\,d_Dt_0^2(M+e_f)$.
Thus
\begin{equation}\label{eq:helium-interior-certificate-center-error}
 \|\mathcal K_J-M_{0,J}\|\le R_* .
\end{equation}

The integer square-root ceilings in this order are
$(1470,127,7)$ for S and $(544,85,5)$ for P.
Evaluating the nonnegative budget with upward rational rounding
to $10^{-24}$, and enlarging
$\epsilon_{\mathrm{abs}}$ to $10^{-30}$ for this evaluation only,
gives the certified upper values
\begin{align*}
 R_{*,S}&\le\frac{1278973577592006297}{62500000000000000000000}
            <.0000204636,\\
 R_{*,P}&\le\frac{22403063932239163}{100000000000000000000000}
            <.000000224031 .
\end{align*}
The order of upward evaluation is $\gamma(2N_a+12),\gamma(p),
\gamma(12),a_*,H_*,B_*',E_*$, the diagonal term, then $R_*$.
Each expression is nondecreasing in the earlier upper bounds.
The complete integer numerator/denominator and rounding-remainder
tables in the release certify every such rounding.
The strict margins to the displayed caps are respectively
$1422407993703/62500000000000000000000$ and
$36067760837/100000000000000000000000$.

\smallskip\noindent
\emph{Exact center residuals.}
The complete original execution regenerates both centers from the
stated inputs, with the validated S parameters
$(7,5/2,10,4;122,98,60,25)$ and P's exact, non-bare branch
$(107,83,51,17)$.
The selected angular degrees are at most eight, so S's
degree-100 filter removes no state.
It removes pre-existing working centers before production.
The retained new files and the certificate centers have equal
complete bytes and equal entrywise parsed binary64 values in the
same basis order. Full orbital-table regeneration is likewise
compared with the original parsed data.
The local audits use the same constructors, inputs and index
orders as production, as detailed above.
Under the preservation and repeatability assumptions this
identifies the decimal-rational $M_{0,J}$ in
\eqref{eq:helium-interior-certificate-center-error} with the
following residual certificate. Hashes serve only to identify
artifacts. Equality of hashes is not used as a mathematical
matrix identity.

Parse all center fields as exact decimal rationals, allowing an
optional sign, decimal fraction and decimal exponent.
The parser enforces printable ASCII, tabs and LF or CRLF,
exactly $n$ noncomment data rows and exactly $n$ nonempty numeric
fields in each row. No columns are skipped.
The integer witness has exactly $i+1$ signed integer entries
in zero-based row $i$, and is zero above the diagonal.
Call it $Y_J$. It is an arbitrary integer matrix. Positivity,
invertibility and accuracy of a proposed floating Cholesky factor
are unnecessary.
Set $g=10^{12}$, $(b_S',b_P')=(99913,99440)$ and
\[
 A_{ij}'=\operatorname{rne}(gM_{0,J,ij}),\qquad
 R_{ij}'=(b_J'-1)10^{19}\mathbf1_{\{i=j\}}
                 -gA_{ij}'-\sum_{k=0}^{\min(i,j)}Y_{J,ik}Y_{J,jk},
\]
where $\operatorname{rne}$ denotes nearest-integer rounding with
even ties. Define
$r_*=\max_i\sum_j|R_{ij}'|$ and
$e_{\mathrm{dec}}=\max_{ij}|M_{0,J,ij}-A_{ij}'/g|$.
Every entry in both triangles participates in the residual
calculation. An independent upper-triangle accumulation, adding
each off-diagonal residual to both rows, gives the same complete
row list and the same exact rational rounding error.
The retained exact evaluations are
\[
\begin{array}{c|r|c}
J&r_*&e_{\mathrm{dec}}\\ \hline
S&48147215284892&
249985617507/500000000000000000000000\\
P&15565316152274&
2497913/5000000000000000000
\end{array}
\]
so all 175 row sums are $<10^{15}$.
The symmetry proved above means that the checker's rational
symmetrization leaves the center unchanged.
Writing $c_J=b_J'/10^5$, the residual identity and row-sum norm
bound imply
\[
 c_JI-M_{0,J}\ge
 \left(10^{-5}-\frac{r_*}{g^2}-ne_{\mathrm{dec}}\right)I
                         +\frac{Y_JY_J^{\mathsf T}}{g^2}>0.
\]
The scalar is positive even on replacing
$r_*$ by $10^{15}$ and $e_{\mathrm{dec}}$ by $1/(2g)$.
This is the triangular-witness simplification: the proof uses
integer products and row sums, irrespective of how the witness
was found. In particular,
\[
 M_{0,S}<.999130I,\qquad M_{0,P}<.994400I .
\]
Combining these ceilings with
\eqref{eq:helium-interior-certificate-physical-error} and
\eqref{eq:helium-interior-certificate-center-error} gives
\[
 M_{\mathrm{phys},S}<.9991504646I<.999151I,\qquad
 M_{\mathrm{phys},P}<.994400224131I<.994401I .
\]

\smallskip\noindent
\emph{The full-sector form inequalities.}
The complete fixed magnetic bases transfer these ceilings to
$D_JU_JD_J$. The other spin and orbital magnetic components have
identical matrices, since $D_J$ and $U_J$ commute with the
corresponding rotations. Entries between distinct magnetic
components vanish. The magnetic multiplicities are two for S
and six for P. On the orthogonal complement of
$\operatorname{ran}D_J$ this operator is zero.
Thus on the full sectors
$D_JU_JD_J\le\mathfrak b_J I$, with
$\mathfrak b_S=.999151$, $\mathfrak b_P=.994401$.

Put $\mathcal A_J=V+\delta_J$. It is positive with
$\mathcal A_J\ge(\delta_J+3/14)I$, because each pair distance
in $B_7$ is at most fourteen.
Equation~\eqref{eq:helium-interior-certificate-majorant} yields
$D_J\mathcal A_J^{-1}D_J\le\mathfrak b_JI$.
The bounded operator $\mathcal A_J^{-1/2}D_J$ and its adjoint
therefore have norm at most $\sqrt{\mathfrak b_J}$.
Applying the adjoint to $\mathcal A_J^{1/2}v$ gives
$\|D_Jv\|^2\le\mathfrak b_J\|\mathcal A_J^{1/2}v\|^2$.
Spectral calculus gives $H_0-C_J\ge-D_J^2$. Therefore on the
Coulomb form domain,
\[
 q_<[v]+\frac1{16}\|\operatorname{Tr}v\|_{L^2(\partial K_7)}^2
       -z\|v\|^2
 \ge(1-\mathfrak b_J)\|\mathcal A_J^{1/2}v\|^2
 \ge(1-\mathfrak b_J)(\delta_J+3/14)\|v\|^2.
\]
The Coulomb terms are form bounded on $H^1(K_7)$, so the
inequality extends there by form continuity. No operator Robin
boundary condition is imposed on $v$.
Finally
$(1-.999151)(5/2+3/14)=16131/7000000$ and
$(1-.994401)(1+3/14)=95183/14000000$.
The complete spectral count controls the omitted configurations,
the physical transport controls the orbital replacements, and the
local and assembly estimates control the passage from exact
cubature to the certified centers. These give the asserted
inequalities for every vector in the stated full sectors.
\end{proof}

\section{Lithium integral certificates}\label{sec:11-lithium-integrals}

This appendix defines the trial functions and sources used in
Section~\ref{sec:06-lithium-binding} (Definition~\ref{def:li-trials}). It
then proves the rational enclosures of their moments
(Lemma~\ref{lem:li-physical-moments}).

\begin{definition}[Fixed lithium trials and sources]\label{def:li-trials}
For $x_i\in\mathbb R^3$, $1\le i\le3$, put $r_i=|x_i|$,
$d=(r_1,r_2,r_3,|x_1-x_2|,|x_1-x_3|,|x_2-x_3|)$,
and let $A_{13}=1-P_{13}$, where $P_{13}$ exchanges positions
$1$ and $3$. For $a\in(0,\infty)^3$ and $\nu\in\mathbb Z_{\ge0}^6$
put $F_{a,\nu}=e^{-\sum_i a_i r_i}\prod_{k=1}^6d_k^{\nu_k}$.
Let $(\nu,c_\nu)$ be the 100 exponent/integer pairs in
Table~\ref{tab:li-s-trial}, and let $(b_t)_{t=1}^{140}$ be the ordered
integers in Table~\ref{tab:li-p-trial}. Write $x_{i,3}$ for the
third Cartesian coordinate of electron $i$. Define the ordered
mode triples $(a_t,\nu_t,i_t)$, $1\le t\le140$, as follows.
The first 112 modes have $i_t=3$: for each rate triple
$(14/5,14/5,13/20)$, $(14/5,14/5,6/5)$,
$(31/10,12/5,4/5)$, $(12/5,31/10,4/5)$, in that order,
use the factors $1,d_1,\ldots,d_6,d_jd_k$
($1\le j\le k\le6$, lexicographically).
The last 28 modes use rates $(14/5,14/5,3/4)$ and
$(14/5,14/5,5/4)$, in order; for each use $i_t=1$ then $2$,
each with factors $1,d_1,\ldots,d_6$.
The multi-index $\nu_t$ is the exponent vector of the indicated factor.
Define
\[
 u_S=10^{-14}\sum_\nu c_\nu A_{13}F_{(14/5,14/5,17/20),\nu},
 \qquad
 u_P=10^{-18}\sum_{t=1}^{140}b_t A_{13}
                    [x_{i_t,3}F_{a_t,\nu_t}].
\]
The first sum ranges over the 100 pairs of Table~\ref{tab:li-s-trial},
read left to right.

Set $Q=8/3$. For $2\le n\le6$ put
\[
 s_n=A_{13}\left[
 e^{-Qr_1-Qr_2-Qr_3/n}
 \sum_{j=0}^{n-1}\frac{(-2Q/n)^j}{j!}
                 \binom{n}{n-1-j}r_3^j\right],
 \quad
 C_{S,n}=\frac{Q^3}{\pi}\frac{(2Q/n)^{3/2}}{4n\sqrt\pi}.
\]
Put
\[
 t_2=A_{13}[x_{3,3}e^{-Qr_1-Qr_2-Qr_3/2}],\qquad
 t_3=A_{13}[x_{3,3}(1-Qr_3/6)e^{-Qr_1-Qr_2-Qr_3/3}],
\]
\[
 C_{P,2}=\frac{Q^3}{\pi}\sqrt{\frac{(Q/2)^5}{2\pi}},\qquad
 C_{P,3}=\frac{Q^3}{\pi}\sqrt{\frac{4(Q/3)^5}{3\pi}},
\]
Define $p_{S,n}=C_{S,n}s_n$ for $2\le n\le6$ and
$p_{P,n}=C_{P,n}t_n$ for $n\in\{2,3\}$.
All square roots are positive. Spatial norms use ordinary Lebesgue
measure. Each trial and source $f$, which satisfies $P_{13}f=-f$,
is represented isometrically
as a physical spinor with $\uparrow\downarrow\uparrow$ component
$f/\sqrt3$, extended by signed simultaneous permutations to the
other two strings with two up spins, and zero on the remaining
spin strings. Use the same symbols for these spinors.
The labels $S$ and $P$ here distinguish the two trial families: their
orbital angular momenta are $0$ and $1$, respectively, their orbital
magnetic number is zero, their parities are even and odd, respectively,
and their spin magnetic number is $1/2$. No total-spin restriction is imposed.
\end{definition}

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}cr@{\quad}cr@{\quad}cr@{\quad}cr@{}}
\caption{Lithium $S$ trial: ordered pairs $(\nu,c_\nu)$, read left to right. The six digits of $\nu$ give the exponents of $d_1,\ldots,d_6$. The coefficient of $A_{13}F_{(14/5,14/5,17/20),\nu}$ is $10^{-14}c_\nu$.}\label{tab:li-s-trial}\\
\hline
$\nu$ & $c_\nu$ & $\nu$ & $c_\nu$ & $\nu$ & $c_\nu$ & $\nu$ & $c_\nu$\\
\hline
\endfirsthead
\caption[]{Lithium $S$ trial: ordered pairs $(\nu,c_\nu)$, read left to right. The six digits of $\nu$ give the exponents of $d_1,\ldots,d_6$. The coefficient of $A_{13}F_{(14/5,14/5,17/20),\nu}$ is $10^{-14}c_\nu$. (continued)}\\
\hline
$\nu$ & $c_\nu$ & $\nu$ & $c_\nu$ & $\nu$ & $c_\nu$ & $\nu$ & $c_\nu$\\
\hline
\endhead
\hline
\endfoot
\hline
\endlastfoot
\texttt{000000} & 192578507642049 & \texttt{100000} & -18637105584193 & \texttt{010000} & -4893191508198 & \texttt{001000} & -377772895588427\\
\texttt{000100} & 21687913877446 & \texttt{101000} & 55883362330885 & \texttt{011000} & 64991563194886 & \texttt{002000} & -38457760107399\\
\texttt{001100} & -97869737076541 & \texttt{000200} & -2817165576809 & \texttt{000110} & -6574049558047 & \texttt{000011} & -21175160412110\\
\texttt{210000} & 128411633891504 & \texttt{201000} & -111268970809246 & \texttt{200100} & 85958547690281 & \texttt{200001} & -11135646743619\\
\texttt{120000} & -33435030557499 & \texttt{111000} & 99213941867312 & \texttt{102000} & 22771619995637 & \texttt{101100} & -40915170411464\\
\texttt{101010} & -33137323291035 & \texttt{100110} & -15706633630960 & \texttt{100020} & 13271380434227 & \texttt{100011} & 8708426264134\\
\texttt{021000} & -33637679816705 & \texttt{020001} & -96379393879640 & \texttt{010101} & -35130689066215 & \texttt{010002} & 5752002624058\\
\texttt{002100} & -14573043963146 & \texttt{001200} & 86372395390789 & \texttt{001101} & -39908942457146 & \texttt{000300} & -41645540686493\\
\texttt{000201} & 36940233903379 & \texttt{000102} & 7502802960424 & \texttt{000021} & 3160700248761 & \texttt{300100} & -63250958657558\\
\texttt{220000} & -41890829949681 & \texttt{210100} & -114611305957702 & \texttt{201100} & 33697170918180 & \texttt{201010} & -17594454979840\\
\texttt{200110} & 96496437822204 & \texttt{200020} & -6023803910370 & \texttt{130000} & -49526101674321 & \texttt{121000} & 109082871822618\\
\texttt{120100} & -97003483595728 & \texttt{112000} & 6662575813563 & \texttt{111100} & -42994396428613 & \texttt{111010} & 5261593757741\\
\texttt{110200} & 102382385187551 & \texttt{100210} & -61857093841605 & \texttt{100003} & -421408036738 & \texttt{030001} & 16481601753808\\
\texttt{022000} & -23563953921328 & \texttt{020101} & 121205576172158 & \texttt{011002} & 1806540114768 & \texttt{010201} & -65251992063050\\
\texttt{010003} & -1563301644880 & \texttt{002200} & 14483571075089 & \texttt{001300} & -49994233247290 & \texttt{001102} & 4084328942332\\
\texttt{000400} & 34836644219690 & \texttt{000310} & 8704218112017 & \texttt{000301} & -7540626026929 & \texttt{000220} & 1416699560466\\
\texttt{000040} & -144518102488 & \texttt{401000} & 5004468341455 & \texttt{320000} & -26938458762230 & \texttt{311000} & -16259637468816\\
\texttt{310100} & 76817730215707 & \texttt{301100} & -16853901957893 & \texttt{230000} & 34638676982410 & \texttt{211010} & 12384132460967\\
\texttt{210110} & -35174471648651 & \texttt{202100} & 5279457589922 & \texttt{200300} & 4306233837560 & \texttt{200210} & -20559937525297\\
\texttt{200030} & 684896568552 & \texttt{131000} & -26028992998374 & \texttt{130100} & 53347598075651 & \texttt{121100} & -24773719544820\\
\texttt{120200} & 10934434016173 & \texttt{111200} & 26102826113440 & \texttt{111110} & -11143103209542 & \texttt{110300} & -52094422510428\\
\texttt{110210} & 24973988134754 & \texttt{100310} & 21086139523661 & \texttt{050000} & 5869589803234 & \texttt{030110} & -2399864140321\\
\texttt{030101} & -24678742221128 & \texttt{023000} & 718307824117 & \texttt{022100} & 7839439226000 & \texttt{020201} & -17103988441973\\
\texttt{013100} & -541959493170 & \texttt{010301} & 22558696338943 & \texttt{002300} & -3794756813227 & \texttt{002201} & -388502500303\\
\texttt{001400} & 9048105445461 & \texttt{000500} & -6805192162237 & \texttt{000410} & -4526294280747 & \texttt{000104} & -170281908585\\
\end{longtable}
\endgroup

\begingroup
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}rrrrr@{}}
\caption{Lithium $P$ trial: successive integers $b_t$, read left to right in the mode order of Definition~\ref{def:li-trials}. The coefficient of mode $t$ is $10^{-18}b_t$.}\label{tab:li-p-trial}\\
\hline
$t$ & $b_t$ & $b_{t+1}$ & $b_{t+2}$ & $b_{t+3}$\\
\hline
\endfirsthead
\caption[]{Lithium $P$ trial: successive integers $b_t$, read left to right in the mode order of Definition~\ref{def:li-trials}. The coefficient of mode $t$ is $10^{-18}b_t$. (continued)}\\
\hline
$t$ & $b_t$ & $b_{t+1}$ & $b_{t+2}$ & $b_{t+3}$\\
\hline
\endhead
\hline
\endfoot
\hline
\endlastfoot
1 & -120015870113720000 & -5527719335490280000 & -5662662512097800000 & 186960680244002000\\
5 & 8993657481192360000 & 98711850003572900 & 194083685119928000 & 232359157147092000\\
9 & 887314913863710000 & 467761626184719000 & 196480110615253000 & -172039858373383000\\
13 & -12662948266792200 & -179329958693696000 & 169456497556216000 & 158124641883264000\\
17 & 106771804491281000 & 16061905386670600 & -98175363322029100 & -545263189686892000\\
21 & 13237502766589500 & 51642919598783700 & -627437759755436000 & 4512159831252850\\
25 & 37625439684789800 & -32487525562657900 & 49351572655156400 & -49796552667561200\\
29 & -229036377859776000 & -1439576674902220000 & -8135482863011680000 & 4503775487779260000\\
33 & 7517381434037780000 & -14823664189105800 & -621137013893765000 & 310741670530606000\\
37 & 2255510321923590000 & -825346181192189000 & -365230774580283000 & 708810332821348000\\
41 & -652864814227281000 & -24564618439033400 & -3057666884818770000 & 990392680619719000\\
45 & -492573803101796000 & 956933229999546000 & 1929900881087360000 & 2796120011114770000\\
49 & -249434812347310000 & -226786886787875000 & -1491807709059100000 & 206995224193631000\\
53 & 189556961807521000 & -351229476439412000 & 316334819589271000 & -453976751964670000\\
57 & 3867279158789010000 & 1370756521039610000 & 9641774677603950000 & -3418116940985900000\\
61 & -8762790980746690000 & 355658931719882000 & -112416908162737000 & -187364998886040000\\
65 & 307814858046278000 & 100137319601905000 & -652904699417170000 & -38550485008248200\\
69 & -77087997812530800 & -1920733570648110000 & 109637964067611000 & 1236605291154880000\\
73 & 74764536721586000 & 94990533335603500 & 524887971724604000 & 115363373071532000\\
77 & -224987633941586000 & -64168674989026800 & 508559138614380000 & -39733921285032700\\
81 & 7788471490130710 & 88814579642896900 & -84895271159553000 & 48270722631235900\\
85 & 124474002247613000 & 6232093768174070000 & 2375559818539930000 & -2510325407821860000\\
89 & -6783982643852250000 & 371120307392657000 & 1354444402963760000 & -1048106464222570000\\
93 & -477595009973174000 & 29630064983615600 & 808180795456249000 & -40943101887638200\\
97 & -125834307341012000 & -47601453984732800 & -120020287293432000 & -439909122232083000\\
101 & 88065815728008700 & 59447311705798700 & 411993905925623000 & 17219661067493700\\
105 & 29577249255805000 & -339613999279857000 & 509378795942874000 & 10691020494274200\\
109 & -88322402063989500 & 37903998405299800 & -62188273102382800 & 127034235858460000\\
113 & -351015977798309000 & -85738453397099300 & -83769320762075600 & -103928148905266000\\
117 & 79327390110805700 & -554173931860421 & 156401268414680000 & 42381359401224900\\
121 & 13903846915434600 & 28602294905942200 & 173299294555551000 & 48493875456655500\\
125 & -62897580204762500 & -113554182280085000 & -140903867796034000 & 313730933322561000\\
129 & 470068723557144000 & 1090711016080320000 & -416801262744941000 & 53182997120479400\\
133 & -836467615918667000 & 216214282604895000 & -38009874696524800 & -143874674567923000\\
137 & -709080785460829000 & -216177827252217000 & 195116461020833000 & 381035505002165000\\
\end{longtable}
\endgroup

\subsection{Physical expansion and arithmetic conventions}

The complete integer arrays, rational group inputs, returned integral
intervals and independent readers used below are supplied in the lithium
part of the accompanying code/data release. We specify their mathematical
contents and the predicates checked by the readers here. In particular,
the trial coefficients in Tables~\ref{tab:li-s-trial}
and~\ref{tab:li-p-trial} are interpreted as rationals.

\begin{setup}[Integral executions]\label{setup:lithium-integrals-execution}
We specialize Set-up~\ref{setup:execution} as follows. The exact computations
use unbounded integers, reduced rational arithmetic, integer factorials,
binomial coefficients, floor division and integer square roots. Parsing,
ordered containers, finite iteration, compression, file operations and
preservation of the recorded inputs, sources, outputs and executions are
assumed faithful; assertions are enabled. Caches retain results for the same
arguments and arithmetic environment.

The native radial executions use the specified C++ operation sequence,
signed 32-bit C and interface integers, binary64 doubles, matching argument
and return interfaces, and writable result buffers. Compilation, loading
and dispatch are faithful. Elementary binary64 operations and rational
conversions round to nearest with even ties, with gradual underflow and
flush-to-zero and denormals-are-zero disabled. There is no reassociation,
fused contraction, disruptive excess precision or concurrent change of
the floating environment. Adjacent-number operations, binary decomposition
and scaling by powers of two have their specified exact meanings.

The double-logarithmic calculation uses the same binary64 semantics for
each NumPy component operation, with faithful shapes, indices and
broadcasting. A reduction of $m$ nonnegative entries performs at most
$m-1$ additions, in any order. Any participating threads preserve these
operations and data ownership. The retained environment uses CPython
3.12.3 and GCC 13.3.0; native compilation uses
\texttt{-O2 -fno-fast-math -ffp-contract=off}.
The supplement records the remaining environment and source versions.
These are execution assumptions. Integral accuracy, admissibility of
arguments, coverage and normalization are proved below.
\end{setup}

For intervals we use endpointwise addition and the four-corner product
\[
 [a,b][c,d]=[\min\{ac,ad,bc,bd\},\max\{ac,ad,bc,bd\}].
\]
This convention retains the signs of all coefficients. A rational string
denotes its exact rational value. A numeric token in a saved binary64
interval denotes the exact dyadic value obtained by nearest-even parsing.
It need not equal the rational decimal written in that token.

\begin{definition}[Scalar integral arrays]\label{def:lithium-integrals-arrays}
For positive integers $R_i$, integers $n_i,p_{ij}$ and
$k=(R_1,R_2,R_3,n_1,n_2,n_3,p_{12},p_{13},p_{23})$, put
\begin{equation}\label{eq:lithium-integrals-master}
 \mathcal I(k)=(4\pi)^{-3}\int_{(\mathbb R^3)^3}
 e^{-\sum_iR_ir_i/180}\prod_i r_i^{n_i}
 \prod_{i<j}d_{ij}^{p_{ij}}\,dX.
\end{equation}
A coefficient dictionary is a finite rational sum of the scalar
primitives $F_{a,\nu}$ in Definition~\ref{def:li-trials}, or of
$x_{i,3}F_{a,\nu}$. After formal differentiation, we allow integer
distance exponents $\nu\in\mathbb Z^6$, interpreting the same primitive
formula away from collisions. The denominator of a dictionary is the least
common multiple of
its reduced coefficient denominators; the zero dictionary has denominator
one. Let $U_T$ be the dictionary of $u_T$ and $V_T$ the dictionary
obtained by applying the formal differential expression
$H_3(3)+15/2$ to $u_T$. Let $S_n,T_n$ be those of $s_n,t_n$.
The ordered base pairs are
\[
\begin{split}
 S:&\ (U_S,V_S),(V_S,V_S),(S_2,U_S),(S_2,V_S),
                 (S_3,V_S),\ldots,(S_6,V_S),\\
 P:&\ (U_P,V_P),(V_P,V_P),(T_2,U_P),(T_2,V_P),(T_3,V_P).
\end{split}
\]
The extra pairs are $(U_S,U_S),(U_S,S_3),\ldots,(U_S,S_6)$ and
$(U_P,U_P),(U_P,T_3)$.

For a pair $(f,g)$, multiply its dictionaries, adding rates and powers.
In a vector product replace $x_{i,3}x_{j,3}$ by
$(r_i^2+r_j^2-d_{ij}^2)/6$, with $d_{ii}=0$.
Set $D_c=\operatorname{den}(f)\operatorname{den}(g)$ in $S$ and
$D_c=6\operatorname{den}(f)\operatorname{den}(g)$ in $P$.
Multiply the coefficients by $D_c$ and the rates by $180$.
Replace each key by the lexicographically least of its six simultaneous
electron permutations, and add its signed integer weights. Delete a key
only when its entire column vector is zero. Denote the resulting base
key sets by $\mathcal L_T$, their weights by $W_c(k)$, and the extra
sets by $\mathcal L_T^+$. Missing column entries have weight zero.
The source factor $C_c$ is one for a norm or a trial--residual product,
and is the positive $C_{T,n}$ of Definition~\ref{def:li-trials} for a
column involving that source.
\end{definition}

\subsection{Integral formulas and error bounds}

Write $P_\ell$ for the Legendre polynomial normalized by
$P_\ell(1)=1$. For $p\ge-2$ and $0<t<1$ define
\[
 A_\ell^{(p)}(t)=\frac12\int_{-1}^1
       (1+t^2-2tx)^{p/2}P_\ell(x)\,dx,
 \qquad B_\ell(t)=t^{-\ell}A_\ell^{(-2)}(t).
\]
For a radial order $\sigma=(h,m,b)$ the pair ratios are
$t_{hm}=s,t_{mb}=v,t_{hb}=sv$ under
$r_h=R,r_m=Rs,r_b=Rsv$. Put
\[
 \kappa=9+\sum_i n_i+\sum_{i<j}p_{ij},\qquad
 C_\sigma=n_b+2,\qquad D_\sigma=n_m+n_b+p_{mb}+5.
\]
These letters denote scalar degrees, not source constants or column
denominators. All ordered integrals below have positive rational rates.
The conditions on the clusters that we use are
\begin{equation}\label{eq:lithium-integrals-clusters}
 9+\sum_i n_i+\sum_{i<j}p_{ij}>0,\qquad
 n_i+n_j+p_{ij}>-6\ (i<j),\qquad \sum_{i<j}p_{ij}>-6.
\end{equation}
For $j\ge0$ write $\mathsf h_j=\sum_{i=1}^j1/i$, with
$\mathsf h_0=0$.

\begin{lemma}[Angular reduction]\label{lem:lithium-integrals-angular}
Suppose $R_i>0$ are integers, $n_i,p_{ij}\ge-2$ are integers and
\eqref{eq:lithium-integrals-clusters} holds. Suppose further that there
are at most two pair powers $-2$, and that if there are two then the
remaining pair power is nonnegative and even. The master integral is
finite.
Its normalized angular average at distinct radii is
\begin{equation}\label{eq:lithium-integrals-angular-average}
 \prod_{i<j}r_{\mathrm{large}(ij)}^{p_{ij}}
 \sum_{\ell\ge0}(2\ell+1)\prod_{i<j}A_\ell^{(p_{ij})}(t_{ij}).
\end{equation}
If $p\ge-1$, $A_\ell^{(p)}$ is a rational polynomial with no
powers below $\ell$, and it vanishes for $2\ell>p$ when $p$ is even.
For $p=2m-1$, $m\ge0$, it equals
$\sum_{j=0}^m c_jt^{\ell+2j}$, where
\begin{equation}\label{eq:lithium-integrals-odd-coefficients}
 c_0=\frac{(-1)^m(2m-1)!!}{\prod_{j=0}^m(2\ell+1-2j)},\qquad
 c_{j+1}=-c_j\frac{(m-j)(2\ell+1-2m+2j)}{(j+1)(2\ell+3+2j)}.
\end{equation}
Here $(-1)!!=1$. For the inverse-square coefficient,
\begin{equation}\label{eq:lithium-integrals-inverse-square}
 B_\ell(t)=\sum_{j\ge0}
 \frac{\prod_{i=1}^{\ell}(2j+2i)}{\prod_{i=0}^{\ell}(2j+2i+1)}t^{2j},
 \qquad 0<B_\ell(t)\le1-\log(1-t).
\end{equation}
An even pair power makes \eqref{eq:lithium-integrals-angular-average}
terminate at the smallest half of an even pair power.
\end{lemma}

\begin{proof}
Rodrigues' formula gives
\[
 \int_{S^2}P_\ell(\omega\cdot u)P_j(\omega\cdot v)
             \frac{d\omega}{4\pi}
 =\frac{\mathbf1_{\ell=j}}{2\ell+1}P_\ell(u\cdot v).
\]
For example, the rotation-invariant reproducing kernel of degree $\ell$
spherical harmonics is $(2\ell+1)P_\ell$. Its trace determines this
coefficient. Applying the identity twice gives
\eqref{eq:lithium-integrals-angular-average}.
To compute a coefficient, expand $P_\ell(x)=\sum_{j=0}^\ell b_jx^j$
and substitute $y=1+t^2-2tx$. For $p\ge-1$ the result is
\begin{equation}\label{eq:lithium-integrals-angular-polynomial}
 \sum_{j=0}^\ell b_j\sum_{i=0}^j
 \frac{(-1)^i\binom ji(1+t^2)^{j-i}
 [(1+t)^{p+2i+2}-(1-t)^{p+2i+2}]}
 {2^{j+1}(p+2i+2)t^{j+1}}.
\end{equation}
Analyticity at zero cancels negative powers, and Legendre orthogonality
cancels powers below $\ell$. Orthogonality also proves termination for
even $p$. The leading coefficient for $p=2m-1$ is
$(-1)^\ell4^\ell\ell!\prod_{j=0}^{\ell-1}(m-\frac12-j)/(2\ell+1)!$.
It equals $c_0$ in \eqref{eq:lithium-integrals-odd-coefficients},
including when $\ell<m$. Projecting
$\Delta|x-e_3|^{2m-1}=2m(2m-1)|x-e_3|^{2m-3}$ onto degree $\ell$
shows that the remaining coefficients obey the displayed recurrence:
the radial operator sends $t^{\ell+2j}$ to
$2j(2\ell+2j+1)t^{\ell+2j-2}$.

Direct integration gives
$A_0^{(-2)}=\log((1+t)/(1-t))/(2t)$ and
$A_1^{(-2)}=(1+t^2)A_0^{(-2)}/(2t)-1/(2t)$.
The Legendre recurrence then proves the positive series
\eqref{eq:lithium-integrals-inverse-square} by induction. Its coefficient
is at most $1/(2j+1)$, which gives its logarithmic majorant.
All angular series converge absolutely at distinct radii.

For $\ell\ge m$, expansion of a beta integral gives
\[
 A_\ell^{(2m-1)}(t)=c_0t^\ell
 \frac{\int_0^1z^{\ell-m-1/2}(1-z)^m(1-t^2z)^m\,dz}
      {\int_0^1z^{\ell-m-1/2}(1-z)^m\,dz}.
\]
The quotient lies in $[0,1]$. This proves the sign $(-1)^m$ and the
bound $|A_\ell^{(2m-1)}(t)|\le|c_0|t^\ell$ used in the tails below.
The conditions on the clusters imply $C_\sigma,D_\sigma\ge0$.
After the scale integral, a finite angular term is bounded by a constant
times $s^{D_\sigma}v^{C_\sigma}$ times at most two logarithmic
majorants. For two distinct ratios in $\{s,v,sv\}$ their product is
bounded by $(1-\log(1-s))(1-\log(1-v))$. This is integrable.
An infinite angular sum has either three odd powers or one inverse-square
power and two odd powers. In the first case, the beta bounds and the
factor $2\ell+1$ give a summable $O(\ell^{-2})$ envelope after any
fixed initial segment. In the second, the two odd coefficients give
$O((2\ell+1)^{-2})$, and the product of all three ratios to power
$\ell$ is $(sv)^{2\ell}$. The remaining sum is bounded by a constant
times $1-\log(1-sv)$. Multiplication by the inverse-square majorant
again gives a bound by a constant times
$(1-\log(1-s))(1-\log(1-v))$, whichever edge has power $-2$.
The scale integral contributes a bounded factor, since its denominator
is at least the largest-radius rate. These bounds prove absolute
integrability and justify termwise integration.
\end{proof}

\begin{lemma}[Ordered radial integrals]\label{lem:lithium-integrals-radial}
Let $a,b,c>0$ be rational, and let $\alpha,\beta,\gamma$ be integers with
$\gamma\ge0$, $d=\beta+\gamma+1\ge0$ and
$s=\alpha+\beta+\gamma+3\ge1$. Define
\[
 J=\int_{0<z<y<x}x^\alpha y^\beta z^\gamma e^{-ax-by-cz}\,dz\,dy\,dx,
 \quad \lambda=a+b+c,\quad \xi=\frac{b+c}{\lambda},\quad
 \eta=\frac c\lambda.
\]
Then, with $(s)_j=s(s+1)\cdots(s+j-1)$ and $(s)_0=1$,
\begin{align}
 t_j&=\frac{(s)_j\gamma!}{(d+j+1)!}
       \sum_{i=0}^j\frac{(d+i)!}{(\gamma+i+1)!}\xi^{j-i}\eta^i,
 &f_j&=\frac{(s)_j\xi^j}{j!(d+1)(\gamma+1)},\notag\\
 J&\in\frac{(s-1)!}{\lambda^s}
 \left[\sum_{j=0}^N t_j,
       \sum_{j=0}^N t_j+\frac{f_{N+1}}{1-\rho_N}\right],
 &\rho_N&=\frac{\xi(s+N)}{N+1}<1.\label{eq:lithium-integrals-radial-series}
\end{align}
If $\alpha,\beta,\gamma\ge0$, the exact rational alternative is
\begin{equation}\label{eq:lithium-integrals-rational-chamber}
 J=\sum_{i=0}^{\alpha}\sum_{j=0}^{\beta+i}
 \frac{\alpha!(\beta+i)!(\gamma+j)!}
 {i!j!a^{\alpha+1-i}(a+b)^{\beta+i+1-j}\lambda^{\gamma+j+1}}.
\end{equation}
For a master with $n_i\ge-2$, $p_{ij}\ge-1$ all odd, and
\eqref{eq:lithium-integrals-clusters}, put
$m_{ij}=(p_{ij}+1)/2$, $M=\max m_{ij}$, $h=2+\sum m_{ij}$ and
\[
 b_L=\frac{\prod_{i<j}(2m_{ij}-1)!!}
 {2(h-1)(2L+1-2M)^{h-1}},\qquad L\in\mathbb Z,\quad L\ge M.
\]
The absolute error after angular index $L$ is at most $b_L$ times
the sum over the six radial orders of $J$ with baseline degrees
$(n_h+2+p_{hm}+p_{hb},n_m+2+p_{mb},n_b+2)$ and the shift
$(-2L-2,0,2L+2)$, with the correspondingly ordered rates $R_i/180$.
\end{lemma}

\begin{proof}
Set $x=R,y=Ru,z=Ruv$ and integrate $R$. The remaining denominator is
\[
 \lambda^s[1-\xi(1-u)-\eta u(1-v)]^s.
\]
Its binomial expansion has nonnegative terms. Integrating the term of
degree $j$ by beta integrals gives $t_j$, and bounding its argument by
$\xi$ gives $t_j\le f_j$. The ratios
$f_{j+1}/f_j=\xi(s+j)/(j+1)$ decrease to $\xi<1$. Hence the
geometric remainder is \eqref{eq:lithium-integrals-radial-series}.
Repeated integration from $x=y$ and then $y=z$ gives
\eqref{eq:lithium-integrals-rational-chamber}.

For the angular tail multiply the three beta-integral bounds in the
preceding proof. Cancel one factor $2\ell+1$ and bound the remaining
$h$ factors below by $2\ell+1-2M$. Since
$t_{12}t_{13}t_{23}=(r_b/r_h)^2$, summing the decreasing coefficient
by its integral on $[L,\infty)$ gives $b_L(r_b/r_h)^{2L+2}$.
Every resulting radial integral has nonnegative lowest degree and
middle-plus-lowest degree plus one, with total shape $\kappa$.
The same is true for the finite angular terms: their polynomial exponents
are nonnegative. This proves integrability and the asserted remainder.
\end{proof}

\begin{lemma}[Native radial arithmetic]\label{lem:lithium-integrals-native}
Assume the native execution model of
Set-up~\ref{setup:lithium-integrals-execution}. In
Lemma~\ref{lem:lithium-integrals-radial}, suppose
$(a,b,c)=(R_h,R_m,R_b)/180$ with $233\le R_i\le1116$,
$0\le\gamma,d\le256$ and $1\le s\le32$.
The positive interval recurrence described in the proof returns an
enclosure of $J$ within $4096$ iterations. It has no integer overflow,
invalid denominator or nonfinite numerical operand. For masters with
$-2\le n_i\le10$, $-1\le p_{ij}\le10$, $1\le\kappa\le32$ and
these rate bounds, the finite angular wrapper and the all-odd wrapper
at $M+1\le L\le24$ return enclosures.
Their sequential signed contraction remains enclosing and finite for
at most $2^{24}$ terms with rational coefficients of magnitude at most
$2^{128}$.
\end{lemma}

\begin{proof}
\emph{Outward recurrence.}
Write $\operatorname{RN}$ for nearest-even binary64 rounding and
$\operatorname{pred},\operatorname{succ}$ for the adjacent numbers.
For nonnegative expressions use
$\max\{0,\operatorname{pred}(\operatorname{RN}(x))\}$ and
$\operatorname{succ}(\operatorname{RN}(x))$ as lower and upper bounds.
Rounding cells lie between their adjacent representable numbers, including
at zero and in the subnormal range. Addition, multiplication and division
of positive intervals therefore enclose their exact operations.

Set $\chi=c/(b+c)$. The native loop maintains intervals for $t_j,f_j$
of \eqref{eq:lithium-integrals-radial-series}, its last summand
$\upsilon_j=(s)_j\gamma!\eta^j/[(d+j+1)(\gamma+j+1)!]$, and
$\sum_{i<j}t_i$. Initially $t_0=\upsilon_0=f_0=1/[(d+1)(\gamma+1)]$.
At iteration $j$ it first adds $t_j$, updates
$f_{j+1}=\rho_j f_j$, and, if the upper endpoint of $\rho_j$ is
less than one, bounds the remainder by
\[
 \operatorname{succ}\!\left(\operatorname{RN}
 \frac{(f_{j+1})_+}
 {\operatorname{pred}(\operatorname{RN}(1-(\rho_j)_+))}\right).
\]
The denominator is greater than $2^{-54}$. The loop returns when this
bound is less than the rounded product of the current lower sum and
the binary64 literal $10^{-15}$. It then multiplies the enclosing sum
by the interval for $(s-1)!/\lambda^s$, built by successive factors
$i/\lambda$. The comparison only chooses a return time. Enclosure
already follows from the remainder formula. Otherwise the updates are
\[
 a_j=\frac{\xi(s+j)}{d+j+2},\qquad
 b_j=\frac{\chi(d+j+1)}{\gamma+j+2},\qquad
 \upsilon_{j+1}=a_jb_j\upsilon_j,\quad t_{j+1}=a_jt_j+\upsilon_{j+1}.
\]
Cancellation of factorials in the exact series proves these identities,
and induction proves the interval invariant. A failure return is never
used as an interval.

\emph{Range and termination.}
All integer expressions, including those formed before the guard, have
magnitude at most $4353$ on this box. With $\mu=2^{-1074}$ an outward
scalar operation has absolute error at most $2^{-50}|x|+2\mu$.
The constructed upper ratio satisfies $\xi_+<29/32$ since
$\xi\le2232/2465$ and $29\cdot2465-32\cdot2232=61$.
An induction with
$K_j=4(1+2^{-20})^j\binom{s+j-1}{j}$ gives
\[
 (\upsilon_j)_+,(f_j)_+\le K_j,\qquad (t_j)_+\le(j+1)K_j,\qquad
 K_j<2^{406}\quad(0\le j\le4096).
\]
Indeed each recurrence factor incurs a relative multiplier below
$1+2^{-40}$. The larger multiplier $1+2^{-20}$ absorbs those errors
and the additive $2\mu$ terms. The accumulated sum is below $2^{432}$,
the scale below $2^{156}$, and the returned value below $2^{640}$.
For termination the sharper envelope bound is
\[
 (f_N)_+<4(29/32)^N\binom{s+N-1}{N}
       +4\mu N\binom{s+N-1}{N}.
\]
At $N=4096$ use $29^8<2^{39}$ and
$\binom{s+N-1}{N}<2^{403}$: the envelope is below $2^{-106}$.
At $j=4095$ the ratio is below $15/16$, the remainder below
$2^{-100}$, and the lower sum remains above $2^{-18}$.
The stopping threshold exceeds $2^{-69}$, so the return occurs.

\emph{Angular and signed arithmetic.}
The exact angular lists are
\eqref{eq:lithium-integrals-angular-polynomial} and
\eqref{eq:lithium-integrals-odd-coefficients}. Equal radial powers
are collected before conversion. Signed rational conversion uses both
neighbors of its rounded value. Signed multiplication takes the four
rounded corner products and then their exterior neighbors. Addition
widens each rounded endpoint once. These rules enclose through
cancellation. The odd wrapper adds the symmetric tail interval of
Lemma~\ref{lem:lithium-integrals-radial}, with its upper endpoint
rounded outwards.

Here $m_{ij}\le5$. The largest angular exponent is $L+2m_{ij}\le34$,
so each native call has lowest degree at most $80$ and combined degree
at most $103$. A tail call has bounds $62$ and $85$. The finite
wrapper has smaller bounds. The coefficient absolute sum of an odd
edge is at most $9!!\,4^5<2^{20}$; for even edges the Legendre
recurrence and binomial expansion give the same bound. There are fewer
than $2^{16}$ terms in a wrapper and every collected coefficient has
magnitude below $2^{80}$. The preceding outward-error estimate bounds
all master endpoints by $2^{740}$ and all stated signed-contraction
intermediates by $2^{900}$. This also proves finiteness of the outward
neighbors used throughout.
\end{proof}

\begin{lemma}[Finite logarithmic integrals]\label{lem:lithium-integrals-log}
Let $\alpha,\beta,\gamma$ be nonnegative integers and $a,b,c>0$ be
rational. On $x>y>z>0$ let $(r'_0,r'_1,r'_2)=(x,y,z)$ and choose
$0\le h<k\le2$. The integral
\[
 \int x^\alpha y^\beta z^\gamma e^{-ax-by-cz}
       \log\frac{r'_h+r'_k}{r'_h-r'_k}\,dz\,dy\,dx
\]
has the exact finite gamma-mixture evaluation and rational error bounds
given in the proof. They apply also when auxiliary gamma rates coincide.
\end{lemma}

\begin{proof}
\emph{Finite reduction.}
Put $g_0=x-y,g_1=y-z,g_2=z$. Expand
$(g_0+g_1+g_2)^\alpha(g_1+g_2)^\beta g_2^\gamma$.
Each monomial is a positive rational multiple of independent gamma
densities of integer shapes and rates $(a,a+b,a+b+c)$.
The logarithm is the difference of the logarithms of
$\sum_{i\ge h}g_i+\sum_{i\ge k}g_i$ and
$\sum_{h\le i<k}g_i$. Thus it suffices to integrate
$\log Y$ for $Y=\sum_i\ell_i X_i$, with integer gamma shapes and
nonnegative rational $\ell_i$, not all zero.

Merge equal positive rates $\rho_i/\ell_i$ into rates $v$ with
total shapes $K_v$. The Laplace transform is
$\prod_v(v/(v+t))^{K_v}$. At the pole $-v$ compute the first
$K_v$ Taylor coefficients $c_{v,j}$ of
$\prod_{w\ne v}(w/(w-v+z))^{K_w}$. A factor's coefficients obey
\[
 s_0=\left(\frac w{w-v}\right)^{K_w},\qquad
 s_j=-s_{j-1}\frac{K_w+j-1}{j(w-v)}.
\]
Finite convolution gives all $c_{v,j}$ exactly. Principal-part subtraction
gives the partial fractions with weights $w_{v,j}=v^jc_{v,j}$,
and $\sum_{v,j}w_{v,j}=1$ by evaluation at $t=0$.
Consequently,
\begin{equation}\label{eq:lithium-integrals-gamma-log}
 \mathbb E\log Y=\mathfrak c+
 \sum_{v,j}w_{v,j}\bigl(\mathsf h_{K_v-j-1}-\log v\bigr),
 \quad \mathfrak c=\int_0^\infty e^{-t}\log t\,dt.
\end{equation}
This follows by integrating the partial-fraction gamma densities.
Integration by parts gives their log moments. The identity of densities
can equivalently be obtained by inverse finite convolution of exponential
polynomials. Their absolute logarithmic moments are finite. The common
constant $\mathfrak c$ cancels in the required difference, so its
numerical value is unnecessary. Equal rates were merged before division.
Signed partial-fraction weights are retained.

\emph{Error and rounding.}
For $1\le v\le2$ put $z=(v-1)/(v+1)$. Then
\begin{equation}\label{eq:lithium-integrals-log-series}
 0\le\log v-2\sum_{j=0}^{127}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{257}}{257(1-z^2)}.
\end{equation}
Integrating the geometric series proves this bound. Reduce any positive
rational rate to $2^kv$ with $1\le v<2$ and use the same formula for
$\log2$. Reverse endpoints if $k<0$. Let $\delta(v)$ be the resulting
width for that rate. Formula~\eqref{eq:lithium-integrals-gamma-log}
then has width at most
$\sum_v|\sum_jw_{v,j}|\delta(v)+2^{-119}$ after outward rounding
to multiples of $2^{-120}$. Multiply the two log-mean intervals by
the exact positive masses of the gap monomials, subtract with reversed
endpoints, and add. This proves the claimed ordered-log enclosure with
an explicit finite error, without a floating logarithm.
\end{proof}

\begin{lemma}[Compact inverse-square integrals]\label{lem:lithium-integrals-compact}
Let $\ell,D,C$ be nonnegative integers and let
$\epsilon\in\{(1,0),(0,1),(1,1)\}$. Define
\[
 \mathcal J_{\ell,\epsilon}(D,C)=
 \int_0^1\int_0^1s^Dv^C B_\ell(s^{\epsilon_1}v^{\epsilon_2})\,dv\,ds.
\]
Then $0<\mathcal J_{\ell,\epsilon}(D,C)\le2$, and it is a rational
linear combination of $1,\log2,6\zeta(2),\zeta(3)$.
For positive integer rate numerators $(R_h,R_m,R_b)$, integer shape
$m\ge1$ and integer precision $d\ge0$, the exact compact algorithm
specified in the proof encloses
\begin{equation}\label{eq:lithium-integrals-compact-ordered}
 (m-1)!\int_0^1\int_0^1
 \frac{s^Dv^CB_\ell(s^{\epsilon_1}v^{\epsilon_2})}
 {(a+bs+csv)^m}\,dv\,ds,\qquad
 (a,b,c)=(R_h,R_m,R_b)/180.
\end{equation}
Its arithmetic uses integers and rationals, with denominator scale
$U=2^{640}$ and the constant intervals below.
\end{lemma}

\begin{proof}
We evaluate the compact moments by partial fractions and approximate only
the radial denominator, with its integrated remainder included explicitly.

\emph{Compact moments and constants.}
The coefficient in \eqref{eq:lithium-integrals-inverse-square} has the
partial fractions
\[
 \frac{\prod_{i=1}^\ell(x+2i)}{\prod_{i=0}^\ell(x+2i+1)}
 =\sum_{h=0}^\ell\frac{a_{\ell h}}{x+2h+1},\qquad
 a_{\ell h}=
 \frac{\prod_{i=1}^\ell(2i-2h-1)}
      {\prod_{0\le i\le\ell,\ i\ne h}(2i-2h)}>0.
\]
Each active variable contributes a factor $(2j+D+1)^{-1}$ or
$(2j+C+1)^{-1}$ to the integrated positive series. An inactive one
contributes $1/(D+1)$ or $1/(C+1)$. Thus each term reduces to
\[
 \sum_{j\ge0}\prod_{v\in\mathcal P}(2j+v)^{-1},
\]
where $\mathcal P$ is a list of two or three positive integers, with
repetitions allowed. Partial fractions at a repeated pole $-v$ are
computed by the Taylor coefficients of
$\prod_{w\ne v}(w-v+z)^{-m_w}$. Their recurrence is the one in
the preceding proof without its rate numerators. The sum of the
simple-pole coefficients is zero, since the original rational function
is $O(x^{-2})$. Subtract $1/(2j+1)$ from each simple-pole series before
summing. Odd and even poles then give respectively finite harmonic
tails and $-\log2$ minus finite even harmonic tails. The square-pole
tails are $6\zeta(2)/8$ and $6\zeta(2)/24$ minus their finite
initial sums. The cube-pole tails are $7\zeta(3)/8$ and
$\zeta(3)/8$ minus their initial sums. This proves the linear-combination
formula, including triple poles. No divergent series is subtracted
after evaluation.

For two distinct active degrees use
\[
 \mathcal J_{\ell,(1,1)}(D,C)=
 \frac{\mathcal J_{\ell,(1,0)}(D,0)
       -\mathcal J_{\ell,(1,0)}(C,0)}{C-D}.
\]
For equal degrees use the repeated-pole formula. Outward integer division
implements this identity and division by the inactive degree plus one.
This also proves the correctness of caching these two reference types.
The bound $\mathcal J\le2$ follows from
$B_\ell(t)\le1-\log(1-t)$: the active ratio is at most one of
$s,v$, and $\int_0^1(1-\log(1-t))\,dt=2$.

Here are exact definitions of the constant inputs. Put
$\mathsf h_j^{(2)}=\sum_{i=1}^j1/i^2$, and set
\[
\begin{aligned}
 E_1&=\sum_{j=1}^{769}\frac{2^{-j}}j,&
 E_2&=\sum_{j=1}^{769}\frac{2^{-j}\mathsf h_j}j,&
 E_3&=\sum_{j=1}^{769}
       \frac{2^{-j}(\mathsf h_j^2+\mathsf h_j^{(2)})}{2j}.
\end{aligned}
\]
For $(\gamma_1,\gamma_2,\gamma_3)=(1,12,4/3)$ use the integer pairs
\begin{equation}\label{eq:lithium-integrals-constant-guard}
 a_i=\lfloor U\gamma_iE_i\rfloor,\qquad
 b_i=\lceil U\gamma_i(E_i+2^{-769})\rceil.
\end{equation}
They enclose $U(\log2,6\zeta(2),\zeta(3))$.
Indeed
\[
 b_{s,k}=\frac1{(s-1)!}\int_0^1(1-t)^k(-\log t)^{s-1}\,dt
 \in[0,1]
\]
and $\sum_{k\ge0}2^{-k-1}b_{s,k}$ is $\log2$ for $s=1$ and
$(1-2^{1-s})\zeta(s)$ for $s=2,3$. The omitted tail is at most
$2^{-769}$. Differentiating
$\int_0^1t^a(1-t)^k\,dt=k!/\prod_{j=1}^{k+1}(a+j)$ at $a=0$
gives the three displayed finite sums. Signed substitution of
\eqref{eq:lithium-integrals-constant-guard} and outward rounding
therefore returns integers enclosing $U\mathcal J$.

\emph{Denominator and its error.}
Put $c_0=a+(b+c)/2$, $h=(b+c)/(2c_0)<1$ and
$S_0=(m-1)!/c_0^m$. Expand
\[
 \frac{(m-1)!}{(a+bs+csv)^m}
 =S_0\sum_{k\ge0}\binom{m+k-1}{k}
       \left(h-\frac{bs+csv}{c_0}\right)^k.
\]
The argument has absolute value at most $h$. Write
$u_k=S_0\binom{m+k-1}{k}h^k$ and
$\rho_k=h(m+k-1)/k$. Choose the first $n\ge1$ with
$\rho_n<1$ and $\tau=u_n/(1-\rho_n)<10^{-d}$. Such $n$ exists.
The polynomial through degree $n-1$ has uniform error at most $\tau$.
Expand it as $\sum g_{ij}s^iv^j$ and set $w_{ij}=\lfloor Ug_{ij}\rfloor$.
If there are $N_\triangle$ coefficients, the integrated denominator error
is at most
\begin{equation}\label{eq:lithium-integrals-compact-error}
 \frac eU,\qquad e=\lceil2U\tau\rceil+2N_\triangle.
\end{equation}
This follows by multiplying the uniform Taylor and coefficient-floor
errors by a nonnegative weight whose integral is at most two.

For correspondence with the implemented polynomial shift, let
$P_N(x)=\sum_{j=0}^N\binom{m+j-1}{j}x^j$, $N=n-1$, and
$P_N(h+y)=\sum t_i y^i$. Horner evaluation gives $t_0$ and
\[
 t_{i+1}=\frac{(m+i)t_i-d_i}{(1-h)(i+1)},\qquad
 d_i=(m+N)\binom{m+N-1}{N}\binom Ni h^{N-i}.
\]
These identities follow by comparing coefficients in
$(1-x)P_N'-mP_N=-(m+N)\binom{m+N-1}{N}x^N$.
They give
$g_{ij}=S_0t_i(-1/(180c_0))^i\binom ijR_m^{i-j}R_b^j$.
The consecutive integer binomial updates are exact divisions.

If $[l_{ij},u_{ij}]$ encloses $U\mathcal J(D+i,C+j)$, form
\[
 v_- =\sum_{i,j}\min(w_{ij}l_{ij},w_{ij}u_{ij}),\qquad
 v_+ =\sum_{i,j}\max(w_{ij}l_{ij},w_{ij}u_{ij}).
\]
Then $[(v_--eU)/U^2,(v_++eU)/U^2]$ encloses
\eqref{eq:lithium-integrals-compact-ordered}. This is precisely the
integer contraction and error allowance used in the compact evaluations.
\end{proof}

\begin{lemma}[Signed odd-logarithmic tail]\label{lem:lithium-integrals-oddlog-tail}
Let a master have one pair power $-2$ and the other two powers
$2m_1-1,2m_2-1$, with nonnegative integers $m_i$ and
$\mu=m_1+m_2>0$.
Assume $n_i\ge-2$, positive integer rate numerators and the cluster
conditions \eqref{eq:lithium-integrals-clusters}. Put
$M=\max(m_1,m_2)$ and $\lambda=\sum_iR_i/180$.
Choose an integer $L\ge M$ such that for every radial order
\[
 d_\sigma=D_\sigma+2L+2-\kappa\ge0,\qquad
 c_\sigma=C_\sigma+2L+2-\kappa\ge0.
\]
Let $\mathcal I_L$ be the angular expression through $\ell=L$,
using the compact integrals of
Lemma~\ref{lem:lithium-integrals-compact}. Set
\[
 v_\sigma=
 \begin{cases}c_\sigma,&\text{the inverse-square edge is }mb,\\
 d_\sigma,&\text{otherwise},\end{cases}
 \qquad
 T_\sigma=
 \frac{(2m_1-1)!!(2m_2-1)!!(\kappa-1)!
              (1+\mathsf h_{v_\sigma+1})}
 {2\mu(2L+1-2M)^\mu\lambda^\kappa
              (d_\sigma+1)(c_\sigma+1)}.
\]
Then
\begin{equation}\label{eq:lithium-integrals-oddlog-tail}
 0\le(-1)^\mu(\mathcal I-\mathcal I_L)\le\sum_\sigma T_\sigma.
\end{equation}
\end{lemma}

\begin{proof}
For $\ell>L$, the two odd angular coefficients have signs
$(-1)^{m_1},(-1)^{m_2}$ by the beta-integral formula, and the
inverse-square coefficient is positive. Cancel one factor $2\ell+1$
from their coefficient bound. The remaining sum is bounded by
\[
 \sum_{\ell>L}(2\ell+1-2M)^{-\mu-1}
 \le[2\mu(2L+1-2M)^\mu]^{-1}.
\]
The radius-ratio factor is $(sv)^{2L+2}$. Also
$a+bs+csv\ge\lambda sv$, and
$B_\ell(t)\le1-\log(1-t)$, with $t=v$ on edge $mb$ and
$t\le s$ otherwise. The remaining two monomial integrals are
$1/(j+1)$ and
$(1+\mathsf h_{j+1})/(j+1)$. They give $T_\sigma$.
The bound is integrable, justifying the angular integration and retaining
its common sign. The finite part uses
$A_\ell^{(-2)}=t^\ell B_\ell(t)$ and the two rational polynomials.
Their exponents ensure $D,C\ge0$ in every compact call.
\end{proof}

\begin{lemma}[Double-logarithmic quadrature]\label{lem:lithium-integrals-doublelog}
Let $1\le a,b,c\le7$ be positive rational rates, let $1\le m\le16$,
$0\le X,Y\le16$ and $0\le\ell\le3$ be integers with
$X+Y+4\ell\le36$, and let $t_1,t_2$ be distinct members of
$\{x,y,xy\}$. The order-ten tensor Gauss algorithm specified in the
proof, with endpoint cutoff $2^{-34}$, encloses
\begin{equation}\label{eq:lithium-integrals-doublelog-integrand}
 \int_0^1\int_0^1
 \frac{x^Xy^YA_\ell^{(-2)}(t_1)A_\ell^{(-2)}(t_2)}
 {(a+bx+cxy)^m}\,dx\,dy
\end{equation}
under the NumPy execution model of
Set-up~\ref{setup:lithium-integrals-execution}.
Consequently its finite signed angular assembly encloses every master
with pair powers a permutation of $(-2,-2,2k)$,
$k\in\{0,1,2,3\}$, whose
ordered terms satisfy these bounds and whose nonzero angular
coefficients have magnitude below $2^{45}$.
\end{lemma}

\begin{proof}
We bound the Gauss remainder and omitted strips, then verify the
floating allowances for the angular functions and the positive sums.

\emph{Rule and analytic error.}
The ten nodes are enclosed by rational sign brackets for $P_{10}$,
starting with width $2\cdot10^{-12}$ and bisecting $48$ times.
The brackets must be disjoint, and their derivative lower bounds
positive. Proposals for the brackets have no assumed accuracy.
The polynomial is
\[
 P_{10}(t)=
 \frac{46189t^{10}-109395t^8+90090t^6-30030t^4+3465t^2-63}{256}.
\]
Its ten sign changes certify all ten roots. Since
$|P_{10}''|\le1485<10^4$ on $[-1,1]$, a bracket $[l,u]$ gives
$|P_{10}'(r)|\in[|P_{10}'((l+u)/2)|-10^4(u-l)/2,
|P_{10}'((l+u)/2)|+10^4(u-l)/2]$.
Use this interval and the endpoint bounds for $r^2$ in
$w(r)=2/[(1-r^2)P_{10}'(r)^2]$ to enclose each positive weight.
The exact sign/weight certificate in the supplement gives
\[
 |r|<.974,\qquad .066671<w(r)<.295525.
\]
Its rational comparisons use the displayed polynomial and derivative
formula. Any successful final source bracket has width
$1/(140737488355328000000000000)<10^{-26}$, and hence lies in
$(-.975,.975)$. The weight bounds change by less than $3\cdot10^{-14}$.
Thus all source brackets lie in $(-.99,.99)$ and their weight
endpoints in $(1/16,1)$. Orthogonality and division by $P_{10}$ prove
the rule exact through degree $19$. The weight formula follows by
integrating its Lagrange cardinal polynomials.

The mesh consists of $0,1/32,\ldots,1/2$, followed by the midpoint
and right endpoint of each
$[1-2^{-j},1-2^{-j-1}]$, $1\le j\le33$.
There are $82$ panels and $820$ nodes in each direction, hence
$N=672400$ tensor nodes. Let $\delta=2^{-34}$.
On a panel of midpoint $z_0$ and half-width $h$, use the complex disk
$|z-z_0|\le4h$. The positive upper bound on $|z|$ is less than
$1-2^{-36}$, the lower real-part bound is at least $-3/64$, and
the real part of $a+bx+cxy$ is at least $11/32$ when one variable
is in its disk and the other in its real panel.

Write $\Lambda(t)=1-\log(1-t)$. The positive series gives
$|A_\ell^{(-2)}(z)|\le\Lambda(|z|)$ for $|z|<1$.
For two distinct ratios their product is bounded by
$\Lambda(x_+)\Lambda(y_+)$, where $x_+,y_+$ are the disk/real
upper moduli. If $d_-$ is the denominator lower bound on that disk,
an analytic majorant is
$x_+^Xy_+^Y\Lambda(x_+)\Lambda(y_+)/d_-^m$.
Let $\mathcal M$ be the sum of rectangle areas times these majorants
for both choices of the complex variable, replacing
$\Lambda(t)$ by the integer upper bound $3-e$ when
$\operatorname{frexp}(1-t)$ has exponent $e$.
Cauchy's coefficient bound gives a Taylor remainder
$(4/3)4^{-20}$ times the majorant. The integral and positive rule
each have mass equal to the panel length. Applying
$(I_x-Q_x)I_y+Q_x(I_y-Q_y)$ on each rectangle therefore gives error
$(8/3)4^{-20}\mathcal M$.

Define $M_Z(A,B)=\max_{0\le t\le1}t^Z/(A+Bt)^m$.
For $Z=0$ it is $A^{-m}$. Otherwise the maximizer is $1$ if
$m\le Z$ or $B=0$, and
$\min\{1,ZA/((m-Z)B)\}$ in the remaining case.
Differentiation proves this formula, so $M_Z$ is evaluated rationally.
The two omitted strips have total integral at most
\begin{equation}\label{eq:lithium-integrals-doublelog-strip}
 2\delta(2+34)
 \left[M_Y(a+b(1-\delta),c(1-\delta))
       +M_X(a,b+c(1-\delta))\right].
\end{equation}
Here $\int_0^1\Lambda=2$ and
$\int_{1-\delta}^1\Lambda=\delta(2-\log\delta)\le36\delta$.
An overlap of the two strips only enlarges the bound.

\emph{Angular evaluation.}
Put $u=2^{-53}$ and $\gamma_j=ju/(1-ju)$.
All node-ratio endpoints lie in $(2^{-27},1-2^{-35})$.
For $t<5/8$, evaluate the positive series for
$A_\ell^{(-2)}(t)$ through $j=64$ by Horner's rule. The lower
polynomial has terminal coefficient $c_{\ell,64}$ and the upper
one has $c_{\ell,64}+2$, since the omitted tail is less than
$2t^\ell(t^2)^{64}$. The operation and coefficient-conversion error
is at most $\gamma_{200}<3\cdot10^{-14}$ relatively. Multiplication
by $1\mp2\cdot10^{-12}$ covers it in the respective directions.

For $t\ge5/8$, put $z=(1+t^2)/(2t)$ and evaluate
\[
 Q_0=\log(1+t)-\log(1-t),\quad Q_1=zQ_0-1,\quad
 Q_{j+1}=\frac{(2j+1)zQ_j-jQ_{j-1}}{j+1},
 \quad A_j^{(-2)}=Q_j/(2t).
\]
Each logarithm is computed by exact binary argument reduction and
$2\sum_{i=0}^{24}w^{2i+1}/(2i+1)$, with
$w=(v-1)/(v+1)$ and $1\le v<2$. Its omitted tail is bounded by
$2/[51\,3^{51}(1-1/9)]$. The binary64 constant for $\log2$ is
$6243314768165359/2^{53}$. The same finite series at $w=1/3$
places $\log2$ strictly between this value and this value plus $u$.
Counting the argument, Horner and final-addition errors gives less
than $400u$ absolute error per logarithm and $900u$ for $Q_0$.
Since $1\le z\le89/80$ and $0<Q_j<25$, the first recurrence
has local error below $200u$ and the next two below $1000u$ each.
Start the error allowance at $2\cdot10^{-12}$, update it first as
$1.2E+2\cdot10^{-12}$ and then as
$2.3E+E_{\rm previous}+2\cdot10^{-12}$.
Induction bounds the actual error by half this allowance, including
rounding of the allowance. Subtracting/adding it, dividing by $2t$
and multiplying by $1\mp10^{-14}$ gives enclosing endpoints.
Both branches have lower endpoint greater than $t^\ell/8$ and
upper endpoint less than $32$. Clipping at zero changes neither.

\emph{Positive reductions and directed assembly.}
Use lower node, weight, monomial and angular endpoints for the lower
tensor sum and the upper denominator endpoint, and reverse those
choices for the upper sum. Before reduction the relative error in
each positive summand is below $\gamma_{400}$. Including the
nonnegative reduction and coefficient multiplication gives
$\gamma_{N+512}<2u(N+512)$. The source multiplier
\begin{equation}\label{eq:lithium-integrals-doublelog-rounding}
 1\mp32u(N+1024)
\end{equation}
covers this error and the final rounding in the indicated direction.
For the disk denominator, possible cancellation has absolute error
at most $21\gamma_5$ and relative error below $\gamma_{1024}$,
using its lower bound $11/32$. Powering and inversion cost less
than $\gamma_{33000}$. The two disk reductions and all remaining
operations give a combined bound $\gamma_{60000}<7\cdot10^{-12}$
for the error expression. Its source factor $1+10^{-9}$ therefore
makes the sum of \eqref{eq:lithium-integrals-doublelog-strip} and
$(8/3)4^{-20}\mathcal M$ an upper bound after floating evaluation.

These relative estimates are valid throughout: node coordinates exceed
$2^{-13}$, ratio coordinates exceed $2^{-27}$, weights exceed
$2^{-41}$, and the positive denominator lies in $[1,21]$.
Using $X+Y+4\ell\le36$ bounds every positive tensor intermediate
between $2^{-700}$ and $2^{100}$. Disk and strip intermediates lie
between $2^{-400}$ and $2^{110}$. Positive angular intermediates
also stay normal, and exact zeros in argument reduction stay zero.
Thus no harmful underflow or overflow was assumed in the relative
estimates. Finally subtract/add the error using the adjacent exterior
binary64 number, reverse endpoints for a negative angular coefficient,
and add with the same directed rule. At most $60$ angular terms occur
in a master. These last signed operations remain enclosing even at
zero or subnormal cancellation. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:lithium-integrals-expansion}
For the trials and sources of Definition~\ref{def:li-trials}, all functions
belong to $D(H_3(3))$, the sources have norm one, and the spin representation
preserves their inner products and Hamiltonian inner products. Every moment
specified by a pair in Definition~\ref{def:lithium-integrals-arrays} equals
\begin{equation}\label{eq:lithium-integrals-physical-sum}
 (4\pi)^3 C_c\sum_k\frac{W_c(k)}{D_c}\mathcal I(k).
\end{equation}
Every integral in this sum converges absolutely. All its distance powers
are at least $-2$, and an inverse-square pair power occurs only in a
base residual-norm column.
\end{lemma}

\begin{proof}
We identify the Hamiltonian dictionaries, justify their domains, and then
check the spin and scalar normalizations.

\emph{Hamiltonian dictionaries.}
Use the six oriented edges $(1,0),(2,0),(3,0),(1,2),(1,3),(2,3)$,
where $x_0=0$. For $e=(j,k)$ write $y_e=x_j-x_k$,
$\epsilon_{ei}=\mathbf1_{j=i}-\mathbf1_{k=i}$,
$w_e=\sum_i\epsilon_{ei}^2$, and
$g_{ef}=\sum_i\epsilon_{ei}\epsilon_{fi}$.
Put $a_e=a_i$ on $(i,0)$ and zero on the pair edges, and put
$v_e=-3$ on nuclear edges and $1$ on pair edges. Direct differentiation
of a scalar primitive $F=F_{a,\nu}$ gives
\begin{align}
 (H_3(3)+15/2)F=F\bigg[&\frac{15}{2}
 -\frac12\sum_e w_ea_e^2
 +\sum_e\frac{v_e+w_ea_e(\nu_e+1)}{d_e}
 -\frac12\sum_e\frac{w_e\nu_e(\nu_e+1)}{d_e^2}\notag\\
 &-\sum_{e<f}g_{ef}
  \left(\frac{\nu_e}{d_e^2}-\frac{a_e}{d_e}\right)
  \left(\frac{\nu_f}{d_f^2}-\frac{a_f}{d_f}\right)y_e\cdot y_f
 \bigg].\label{eq:lithium-integrals-hamiltonian}
\end{align}
For a Cartesian primitive one adds the product-rule term
\begin{equation}\label{eq:lithium-integrals-cartesian}
 (H_3(3)+15/2)(x_{j,3}F)
 =x_{j,3}(H_3(3)+15/2)F
 -F\sum_e\epsilon_{ej}
       \left(\frac{\nu_e}{d_e^2}-\frac{a_e}{d_e}\right)y_{e,3}.
\end{equation}
The identity
$2y_{(j,k)}\cdot y_{(s,t)}=d_{jt}^2+d_{ks}^2-d_{js}^2-d_{kt}^2$
turns these into finite rational dictionaries. A power lowered by two
has a nonzero coefficient only if its original power is positive.
Thus every output monomial has powers at least $-1$ and at most two
negative powers. In a product, all powers are at least $-2$, at most two
can equal $-2$, and the sum of all six powers is at least $-4$.
Cartesian averaging increases one power by two. In particular,
\eqref{eq:lithium-integrals-clusters} holds term by term.
A product with an undifferentiated trial or source
cannot have a pair power $-2$.

\emph{Domains and convergence.}
The primitives and their first derivatives are bounded by an exponentially
decaying polynomial. Each second derivative is bounded on compact sets by
a constant times $1+\sum_e d_e^{-1}$. These bounds are square integrable:
each collision has three transverse coordinates. Cut off tubes of radius
$\varepsilon$ around the six collisions. Their volumes on compact sets
are $O(\varepsilon^3)$, whereas cutoff gradients are
$O(\varepsilon^{-1})$. The integration-by-parts boundary errors against
bounded first derivatives are $O(\varepsilon^2)$. Thus the displayed
derivatives are also the distributional derivatives. The functions are
in $H^2$, and their Coulomb potential products are in $L^2$.
The distributional identity therefore gives the defining form identity
for $D(H_3(3))$, first against smooth test functions and then by
$H^1$ density. Indeed integration of
$\operatorname{div}(x/|x|^2)=|x|^{-2}$ and Cauchy--Schwarz give
$\||x|^{-1}\phi\|_2\le2\|\nabla\phi\|_2$. Applying this also
in relative collision coordinates controls each Coulomb form term.

For the expanded products, Lemma~\ref{lem:lithium-integrals-angular}
gives absolute convergence. To check its remaining hypothesis, two
pair powers $-2$ require two Hamiltonian monomials each having the
same two pair powers $-1$. Such a monomial comes from differentiating
two pair factors of power one and retaining the square of the third
distance in the polarization identity. The $S$ table has no term
with all three pair powers positive, so the third power in the
product is four. A $P$ scalar feature has degree at most two, so
the third power is four or, after Cartesian averaging, six.
It is therefore even. This proves termwise integrability without
cancellation of singular monomials.

\emph{Spin, sources and measure.}
Two signed permutations producing the same spin string differ by the
exchange of the two up spins. The identity $P_{13}f=-f$ makes their
prescriptions agree. The three nonzero components have squared norms
$\|f\|^2/3$, so their sum is $\|f\|^2$. Polarization and commutation
of $H_3(3)$ with permutations prove the asserted isometry also for graph
products. No assertion about total spin is used.

The normalized $1s$ orbital is $Q^{3/2}e^{-Qr}/\sqrt\pi$.
The $nS$ orbital is
\[
 \frac{(2Q/n)^{3/2}}{\sqrt2 n\sqrt{4\pi}}
 e^{-Qr/n}L_{n-1}^1(2Qr/n),
\]
where
$L_{n-1}^1(y)=\sum_{j=0}^{n-1}(-1)^j\binom n{j+1}y^j/j!$.
Integration by parts in its Rodrigues formula gives
$\int_0^\infty e^{-y}y^2(L_{n-1}^1(y))^2\,dy=2n^2$.
The overlap with $1s$ vanishes for $n\ge2$ by the same finite
polynomial integral. For $2P$ and $3P$, integrate $x_3^2$
as $r^2/3$ and use $\int_0^\infty r^j e^{-ar}\,dr=j!/a^{j+1}$.
Their overlap with $1s$ is zero by odd parity. Multiplying the three
normalized orbitals and applying $A_{13}/\sqrt2$ gives exactly the
positive constants $C_{T,n}$ in Definition~\ref{def:li-trials}.
It proves unit source norms and preserves the stated source phases.

Rotational invariance of the scalar factors gives
$\int x_{i,3}x_{j,3}G=\frac13\int x_i\cdot x_jG$,
which proves the factor $1/6$ in the array definition. A simultaneous
electron permutation leaves a scalar integral unchanged. It introduces
neither a sign nor an orbit-size factor. All antisymmetrizer signs are
already in the coefficients. Finally, the three normalized angular
measures in \eqref{eq:lithium-integrals-master} require exactly the
restoration factor $(4\pi)^3$. This proves
\eqref{eq:lithium-integrals-physical-sum}.
\end{proof}

\begin{lemma}[Physical factors]\label{lem:lithium-integrals-factors}
Put $A=(4\pi)^3$, $F_{T,n}=AC_{T,n}$ and $B_G=[k_G/2^{128},(k_G+1)/2^{128}]$
for each factor in Table~\ref{tab:lithium-integrals-factors}.
Then $G\in B_G$ for all eight factors.
\end{lemma}

\begin{table}[htbp]
\centering\small
\caption{Integer numerators for the physical factor intervals.}
\label{tab:lithium-integrals-factors}
\begin{tabular}{c r}
\hline
$G$&$k_G$\\\hline
$A$&675256909963386956951116526350654582672596\\
$F_{S,2}$&1251738287056864148917692673584208527429128\\
$F_{S,3}$&454240014043670239193980669330780944972364\\
$F_{S,4}$&221278157762185462735926447436975349160194\\
$F_{S,5}$&126667008689195376140461016289088989981668\\
$F_{S,6}$&80299048554137951591401791333167863507093\\
$F_{P,2}$&3337968765484971063780513796224556073144343\\
$F_{P,3}$&1978055564731834704462526694058996191492944\\\hline
\end{tabular}
\end{table}

\begin{proof}
Squaring the positive constants gives
\[
 F_{S,n}^2=\frac{2^{38}\pi^3}{3^9n^5},\qquad
 F_{P,2}^2=\frac{2^{39}\pi^3}{3^{11}},\qquad
 F_{P,3}^2=\frac{2^{47}\pi^3}{3^{17}}.
\]
The rational arithmetic certificate in the supplement bounds $\pi$
between $P_*/2^{256}$ and $(P_*+1)/2^{256}$, where
\[
 P_*=363771576891766324280234942777729862653393377328392429958772151117938894466185.
\]
Its construction uses
\[
 \pi=16\arctan(1/5)-4\arctan(1/239),\qquad
 0<\arctan(1/v)-\sum_{j=0}^{63}\frac{(-1)^j}{(2j+1)v^{2j+1}}
   <\frac1{129v^{129}}.
\]
The first identity follows by multiplying
$(5+i)^4(239-i)=114244(1+i)$ and fixing the angle in $(0,\pi/2)$.
The second follows by integrating a finite geometric series.
For completeness, the integer certificate lists the quotients
$f_{v,j}=\lfloor2^{288}/((2j+1)v^{2j+1})\rfloor$, their positive
remainders and complementary remainders, and their signed prefixes.
If $S_v=\sum_{j=0}^{63}(-1)^jf_{v,j}$, it verifies
\[
 2^{32}P_*<16(S_5-32)-4(S_{239}+33),\qquad
 16(S_5+33)-4(S_{239}-32)<2^{32}(P_*+1).
\]
These are exact integer inequalities and prove the stated $\pi$ interval.
Cubing its endpoints and testing the squares of $k_G/2^{128}$ and
$(k_G+1)/2^{128}$ proves the seven radical bounds. The bound for $A$
uses $64\pi^3$ directly. The complete positive cross-product
remainders are supplied with the factor table. Positive square roots
preserve both inequalities, so no source phase changes in this operation.
\end{proof}

\subsection{Complete finite certificates}

We now define the family partition used by the computations. With no
pair power $-2$, the $P$ families are \emph{Pol} (all three pair
powers even), \emph{Fin} (some but not all even), and \emph{Odd}
(all odd). Their union is \emph{Splain} for $S$.
With two pair powers $-2$ the family is \emph{Doublelog}.
With exactly one, use \emph{Oddlog} when the other two powers are
odd. In the remaining case use the following exact predicate.

Write $\Lambda_0(t)=\log((1+t)/(1-t))$ and expand
$A_\ell^{(-2)}=U_\ell\Lambda_0+V_\ell$ as Laurent polynomials:
\[
 U_0=(2t)^{-1},\quad V_0=0,\quad
 U_1=(1+t^2)/(4t^2),\quad V_1=-(2t)^{-1}.
\]
Both sequences obey
$(\ell+1)Z_{\ell+1}=(2\ell+1)(1+t^2)Z_\ell/(2t)-\ell Z_{\ell-1}$.
For every radius order, multiply these lists and the other angular
polynomials through the finite even cutoff, include the radial
Jacobian, collect equal monomials and logarithm labels, and remove
zero coefficients. Call the tuple \emph{supported} if each of the
six lists is nonempty and every surviving term has at most one log
label, degrees $(\alpha,\beta,\gamma)$ satisfying
$\gamma\ge0$, $\beta+\gamma+1\ge0$, $\alpha+\beta+\gamma+3>0$,
and all three degrees nonnegative when a log label is present.
The supported part is \emph{Log}. Its complement is \emph{Single}.
This predicate is a finite rational calculation, with no integral
evaluation. It tests the collected Laurent expression, not the
number of inverse-square factors alone.

\begin{proposition}[Evaluated family certificates]\label{prop:lithium-integrals-certificates}
Assume Set-up~\ref{setup:lithium-integrals-execution} for the retained
executions and readers. For the exact arrays of
Definition~\ref{def:lithium-integrals-arrays}, the family partition is
exhaustive and has the sizes in Table~\ref{tab:lithium-integrals-coverage}.
The complete raw interval tables in the accompanying code/data release,
denoted $J_{T,c,E}$ for family $E$, contain
\[
 X_{T,c,E}=\sum_{k\in\mathcal L_T\cap E}\frac{W_c(k)}{D_c}\mathcal I(k).
\]
For Splain the supplied intervals $R_c$ instead contain the physical
quantities $(4\pi)^3C_cX_{S,c,\mathrm{Splain}}$.
The seven extra moments have the physical interval certificates described
in the proof. All statements concern the fixed trials simultaneously.
\end{proposition}

\begin{table}[htbp]
\centering\small
\caption{Complete base-family coverage and retained evaluation parameters.}
\label{tab:lithium-integrals-coverage}
\begin{tabular}{l r r l}
\hline
Family&$S$ keys&$P$ keys&Evaluation\\\hline
Splain&61344&---&finite or odd, $L=14$\\
Pol&---&17277&exact rational\\
Fin&---&108710&$17$ decimal digits, $96$-bit endpoints\\
Odd&---&15165&$L=24$, $120$-bit endpoints\\
Log&6983&21318&$17$ digits for plain terms, $96$-bit endpoints\\
Single&3128&7749&compact, $18$ digits; one $15$-digit group\\
Oddlog&2248&3376&$L=8$, compact $13$ digits, $200$-bit endpoints\\
Doublelog&50&72&Gauss order $10$, endpoint power $34$\\\hline
Total&73753&173667&\\\hline
\end{tabular}
\end{table}

\begin{proof}
The proof checks the exact input arrays, applies the integral error bounds
to all recorded calls, and reconstructs every signed contraction.
The supplement contains the full arrays and group/row records used in
these comparisons, together with the independent readers. The counts
in Table~\ref{tab:lithium-integrals-coverage} summarize those full
comparisons.

\emph{Common compiler and input identity.}
The compiler implements
\eqref{eq:lithium-integrals-hamiltonian}--\eqref{eq:lithium-integrals-cartesian}
by rational dictionary addition. Its exchange reverses nuclear slots
$1,3$, interchanges pair slots $12,23$, and also exchanges the
Cartesian label in $P$. In a square, it either enumerates both ordered
products or doubles an off-diagonal group once. Cartesian products
include both copies of $r_i^2$ when $i=j$, giving $r_i^2/3$.
Its integer packing is exact tuple addition: the scalar power digits
after offset $3$ lie in $[1,25]$ in base $32$. The vector digits after
offset $4$ and the square increment lie in $[2,24]$. Rate sums are
at most $1116<2048$, the rate-packing base. Thus there is no carry
or borrow into another field. Signed collision addition and removal
only of whole zero vectors implement the array definition exactly.

The independent input reader compared every rational primitive and
every mode, both entire generated and retained base arrays, and each
denominator with the least-common-multiple definition. Headers have
all nine key fields and all eight or five signed weights. Widths are
exactly $17$ and $14$. It checks strictly increasing canonical keys,
compares both streams to exhaustion, and rejects a missing or extra
row. For $P$ it also accumulated all $450585$ raw rows by signed
canonical addition and obtained the same $173667$-key array.
For every family, the reader removes a key from a copy of the full
map only after comparing its complete vector and its exact selector.
The remaining map is empty at the end. A repeated key cannot be
removed twice. This proves coverage and disjointness, including zero
entries within active vectors.

The corresponding extra arrays have union sizes $6830$ and $9878$.
Their nonzero column sizes are $(4256,450,579,708,837)$ and
$(9055,823)$, with denominators
\[
 (10^{28},81\cdot10^{14},81\cdot10^{14},151875\cdot10^{14},885735\cdot10^{14}),
 \qquad (6\cdot10^{36},54\cdot10^{18}).
\]
A separate uncompressed product expansion compares every extra signed
coefficient. The reader also compares the original first-insertion
dictionary order used for floating summation, not merely its sorted
map. Source comparisons retain every executable expression. Only
locations, unused docstrings and one diagnostic character-encoding
difference are irrelevant. Completed compiler stages are linked to
their actual outputs by their synchronous return and full later
comparisons. One scalar driver failed after completing its compiler
stage; that later failure is not represented as a successful whole run.

The structural power bounds in
Lemma~\ref{lem:lithium-integrals-expansion} exclude three inverse-square
pairs and put all inverse-square families in residual norms only.
Two such pair powers in one Hamiltonian monomial arise from differentiating
two pair factors of power one and retaining the square of the third
distance. The $S$ table has no monomial with three positive pair
powers and has total degree at most five. The $P$ scalar features
have degree at most two. Hence the Doublelog powers are $(-2,-2,4)$
with nuclear degree at most six in $S$, and $(-2,-2,4)$ with nuclear
degree two or $(-2,-2,6)$ with nuclear degree zero in $P$.
These restrictions also exclude Doublelog from the supported selector:
when the shared endpoint of the inverse-square edges has middle
radius, the coefficient of the two log labels, at $s=v=1/2$, is
$243/2048$ for the remaining power four and $3645/65536$ for power
six. Both are nonzero. Thus the concrete source selectors give exactly
the partition stated above.

\emph{Exact polynomial, finite and Log families.}
For Pol expand each even distance power by the multinomial theorem.
The angular moment of $u^j$ against $P_\ell$ is
$j!/[(j-\ell)!!(j+\ell+1)!!]$ when $j\ge\ell$ and $j-\ell$ is
even, and zero otherwise. Rodrigues integration by parts proves this
formula. The angular triple contraction then leaves independent
radial gamma integrals. Exact evaluation of all $17277$ selected
keys and all five signed columns gives the supplied Pol singletons.
The independent reader checks their full input and rational outputs.

For Fin, the even cutoff and
Lemma~\ref{lem:lithium-integrals-radial} give an exact finite angular
sum. Nonpolynomial radial calls stop only when their explicit tail
is at most $10^{-17}$, before the $10000$-iteration cap. Every
recorded call returned. Grouping uses a positive common angular
denominator. The reader reconstructs the same group independently
as a rational vector sum and deletes each observed nonzero radial
key only after comparing all five coefficients. All $59$ rate groups
and $50613$ nonzero radial calls were covered. The producer completed
these evaluations, output writes and all endpoint comparisons before
a later environment-metadata error. The separate reader exhaustively
checked those completed records. No failed integral return is used.

For Log, the supported predicate gives exactly the hypotheses of
Lemma~\ref{lem:lithium-integrals-log} on log terms and of
Lemma~\ref{lem:lithium-integrals-radial} on plain terms.
The plain calls use $17$ digits. Logarithmic calls use the fixed
$128$-term and $120$-bit bounds in their lemma. The $12$ scalar
rate groups give $10025$ nonzero radials ($8273$ logarithmic and
$1752$ plain). The $59$ vector groups give $48797$ ($42060$ and
$6737$). Empty groups remain in the manifest. The complete independent
regrouping and recorded-call comparisons cover every term.
In both Fin and Log each rational radial interval is rounded outward
to multiples of $2^{-96}$, multiplied with endpoint reversal by
its signed group coefficient, and divided once by the angular and
column denominators. Reconstructing all zero-start group sums gives
exactly the unchanged supplied raw endpoint pairs.

\emph{Native Odd, Splain and three extra moments.}
On the entire native base support, the rates lie in $[233,1116]$,
the nuclear powers in $[-2,10]$, the pair powers in $[-1,10]$,
and the shapes in $[5,19]$. Each column has fewer than $2^{23}$
terms and coefficient absolute sum less than $2^{52}$.
The extra native inputs have nonnegative powers at most ten,
shape in $[9,19]$, fewer than $2^{18}$ terms and coefficient
absolute sum less than $2^{26}$. These bounds follow by taking
products of the primitive dictionaries, and are also checked on
the complete consumed arrays. Thus all calls are in
Lemma~\ref{lem:lithium-integrals-native}. The cutoffs are $24$ for
$P$ Odd, $14$ for the odd part of Splain, and $12$ for the odd
parts of the extra norms. The remaining calls use the finite branch.

The observers call the unchanged native/wrapper function, record its
actual returned hexadecimal and rational endpoints, and return those
same values. Their before/after records identify the loaded library,
interface widths, rounding state and disabled flush modes. Such
observations instantiate, rather than prove, the execution assumptions.
The independent readers use integer arithmetic to decode every endpoint
and reconstruct every signed prefix from zero. For $P$ Odd they
check $A_j=\lfloor2^{120}l_j\rfloor$ and
$B_j=\lceil2^{120}u_j\rceil$, then add
$\min(W_cA_j,W_cB_j)$ and $\max(W_cA_j,W_cB_j)$.
They verify all $15165$ rows, all $949$ retained prefixes, and
equality of the five final pairs with the supplied raw intervals.

For Splain they check all $61344$ distinct selected masters and
$121$ prefixes, reconstructing both the exact rational contraction
of returned intervals and the original floating accumulation.
Nearest-even decoding is implemented by determining
$2^e\le|x|<2^{e+1}$ and rounding $|x|$ to the grid
$2^{\max(e-52,-1074)}$, with an even quotient at a midpoint.
The sign and adjacent bit patterns then reconstruct each outward
operation, including zero and subnormals. This proves the meaning
of the independent rounding reconstruction.
Multiplication by the factor intervals of
Lemma~\ref{lem:lithium-integrals-factors} puts all eight reconstructed
Splain intervals inside their saved physical $R_c$. Both signed
cross-product margins are positive in every column. In particular
the negative Splain residual-norm contribution is retained.
No interval-library normalization claim is needed.

The same method covers the three extra native columns in their
original source order: $4256$ scalar-norm calls ($4027$ finite and
$229$ odd), $9055$ vector-norm calls ($8890$ finite and $165$ odd),
and $823$ finite $P$ source-3 overlap calls. All $14134$ calls and
$115$ prefixes are checked. The exact physical scaling gives
intervals inside both the saved dyadics and the final printed
targets for these three moments.

\emph{Single.}
Keep the inverse-square angular factor as $t^\ell B_\ell(t)$
and expand the two other factors through their finite even cutoff.
For every chamber term the compact degrees satisfy $D,C\ge0$.
The shape is at least five in $S$ and seven in $P$.
Lemma~\ref{lem:lithium-integrals-compact} applies to every grouped
vertex. The six constant integers used in these executions were
compared exactly with \eqref{eq:lithium-integrals-constant-guard}.
Each upper integer equals the lower integer plus one. Thus their
guard is an evaluated identity, not an unevaluated hypothesis.

The full $12$ scalar and $59$ vector rate groups contain $22825$
and $63216$ nonzero compact vertices. There are respectively two
and $37$ nonempty groups. The other ten and $22$ have the exact
interval $[0,0]$. Each reader comparison includes the ordered
vertex arguments, signed coefficient, rational return, $96$-bit
outward group rounding and column denominator. All groups use
denominator precision $18$ except the first vector group, identified
as $P$-000 in the supplementary manifest, whose selected complete
evaluation uses precision $15$. It has exactly the same input
vertices and constants. Only that replacement is included. The
original wider precision-$18$ interval is retained for provenance
and contributes nothing. The compact error proof applies to either
precision. Reconstructing these selected outputs gives intervals
strictly inside both unchanged Single targets. This proves their
actual containments.

\emph{Oddlog.}
On every generated Oddlog key, $\mu\ge2$ in
Lemma~\ref{lem:lithium-integrals-oddlog-tail}. The complete domain
checks give $5\le\kappa\le17$, $M\le7$ and
$d_\sigma,c_\sigma\ge1$ in $S$; in $P$ they give
$7\le\kappa\le13$, $M\le5$ and $d_\sigma,c_\sigma\ge5$.
These are the conditions at the original cutoff $L=8$.
Every selected key contributes its six exact rational tails, with
sign $(-1)^\mu W_c(k)$, before any finite-part cancellation.
The reader independently recomputes all six terms and every tail prefix.

The finite parts have $54$ nonzero scalar groups with $89467$
compact rows and $390$ vector groups with $251107$ rows. Ordered
returns use compact precision $13$ and the same exact constant
tuple as Single. A group with denominator $\Delta>0$ and signed
row coefficient $w$ contributes the integer endpoints
\[
 \left\lfloor2^{200}\frac{\min(wl,wu)}\Delta\right\rfloor,\qquad
 \left\lceil2^{200}\frac{\max(wl,wu)}\Delta\right\rceil
\]
from a returned interval $[l,u]$.
The retained reference compact moments and complete denominator
triangles reconstruct every ordered return. Where a group spans
several invocations, each carried row is compared with its preceding
actual return, the prefix is recomputed from zero, and fresh calls
start at the next row. Induction over those parts proves the
completed sum uses each row once. The complete group manifest,
not a list of whichever outputs exist, fixes final coverage.
The finite intervals plus the exact signed tails lie inside precisely
the unchanged cutoff-$8$ Oddlog targets in both sectors. This
establishes both actual family containments.

\emph{Doublelog.}
The complete selected lists have $50$ scalar and $72$ vector keys.
The structural forms proved above give the ordered quadrature bounds
\[
\begin{array}{c|c|c|c|c}
 &m&X&Y&X+Y+4\ell\\\hline
 S&9\text{--}15&0\text{--}15&0\text{--}12&\le33\\
 P&11&0\text{--}11&0\text{--}8&\le28
\end{array}
\]
with $\ell\le2$ and $\ell\le3$, respectively. For example, if
the even edge is $mb$, its polynomial power $j$ gives
$X=n_m+n_b+5+2k$, $Y=n_b+2+j$. The other two placements give
$X=n_m+n_b+3+j$ and $Y=n_b+2$ or $n_b+2+j$.
Expanding $(1+t^2-2tx)^k$ for $k=2,3$ verifies these bounds
for every angular term. The rates lie in $[234,1116]/180$.
Thus Lemma~\ref{lem:lithium-integrals-doublelog} applies to every
recorded order-ten, endpoint-power-$34$ call. All $122$ complete
input/return records are compared independently. Their exact signed
rational contractions equal the unchanged two Doublelog endpoint
pairs. All other columns are zero.

\emph{Four extra scalar overlaps.}
Every row of Table~\ref{tab:li-s-trial} has a zero pair power.
Multiplication by $s_n$, $3\le n\le6$, preserves this property,
so its angular cutoff is zero. For a pair with radii $R>r$, its
average is
\[
 \sum_{j=0}^{\lfloor(p+1)/2\rfloor}
 \frac{\binom{p+2}{2j+1}}{p+2}R^{p-2j}r^{2j}.
\]
Each edge lowers its larger-radius exponent by at most one. The
radial Jacobian starts it at at least two. All ordered degrees are
therefore nonnegative. An independent gap-coordinate expansion
$x=g_0+g_1+g_2$, $y=g_1+g_2$, $z=g_2$ evaluates these integrals
as finite gamma products, independently of the original evaluator.
Writing $u_S=A_{13}f$ and $s_n=A_{13}g_n$ gives
\[
 \langle p_{S,n},u_S\rangle
 =2C_{S,n}\bigl(\langle g_n,f\rangle
                  -\langle P_{13}g_n,f\rangle\bigr).
\]
All $4\cdot2\cdot100=800$ signed primitive contributions, their
$80$ block sums and prefixes, and the direct-minus-exchange totals
were evaluated and compared as exact rationals. Applying
Lemma~\ref{lem:lithium-integrals-factors}, with reversed endpoints
for the negative totals, gives the four printed physical targets.
This argument establishes those targets directly. It does not
claim containment in narrower saved scalar-overlap dyadics.

The common array identity identifies the physical meaning of every
sum. The kernel lemmas prove the enclosures of every used return,
and the exhaustive independent signed contractions prove the
stated family and extra-moment containments.
\end{proof}

\begin{lemma}[Physical lithium moments]\label{lem:li-physical-moments}
Assume Set-up~\ref{setup:execution} for the specified integral
and endpoint computations. In the fixed-nucleus spin-$1/2$
Hartree model let $H=H_3(3)$ and use the trials and sources of
Definition~\ref{def:li-trials}. Put $h_T=(H+15/2)u_T$
for $T\in\{S,P\}$. Then the trials and sources belong to $D(H)$,
the sources have norm one, and the following twenty intervals
contain the indicated physical moments simultaneously.
Every displayed decimal endpoint is an exact rational.
\begingroup\small
\[
\begin{array}{c|c|c}
\text{moment for trial }T&S&P\\ \hline
\langle u_T,h_T\rangle&
[.633872331183,.633872821461]&[1.058162598846,1.058162654330]\\
\|h_T\|^2&
[.100526504813,.107640835047]&[.381799258126,.383836614894]\\
\|u_T\|^2&
[25.861096622130,25.861096625746]&[8.460567526663,8.460567530500]\\
\langle p_{T,2},u_T\rangle&
[4.369279500354,4.369279500364]&[2.498720734985,2.498720734986]\\
\langle p_{T,2},h_T\rangle&
[.162740889161,.162740939941]&[.467043822051,.467043822207]\\
\langle p_{T,3},u_T\rangle&
[-2.519811045442,-2.519811045409]&[-1.451977551312,-1.451977551218]\\
\langle p_{T,3},h_T\rangle&
[.035012429476,.035012489149]&[.074296072339,.074296072543]\\
\langle p_{S,4},u_S\rangle&
[-.351885973731,-.351885973646]&--\\
\langle p_{S,4},h_S\rangle&
[-.018396812622,-.018396752955]&--\\
\langle p_{S,5},u_S\rangle&
[-.194319038379,-.194319038203]&--\\
\langle p_{S,5},h_S\rangle&
[-.009880462815,-.009880405542]&--\\
\langle p_{S,6},u_S\rangle&
[-.129253886225,-.129253885908]&--\\
\langle p_{S,6},h_S\rangle&
[-.006454330094,-.006454274838]&--
\end{array}
\]
\endgroup
\end{lemma}

\begin{proof}
Lemma~\ref{lem:lithium-integrals-expansion} proves the domain,
source-norm and spin assertions and identifies the physical moments
with the signed scalar sums. We assemble the thirteen base columns,
then use the seven extra-moment certificates.

\emph{Base columns.}
Use the raw family intervals $J_{T,c,E}$ and physical Splain
intervals $R_c$ of Proposition~\ref{prop:lithium-integrals-certificates}.
Let $G_{T,c}=A$ for the first two base columns and
$G_{T,c}=F_{T,n}$ for a column involving source $n$.
The physical base moments are enclosed by
\begin{align*}
 Y_{P,c}&=B_{G_{P,c}}
   (J_{P,c,\mathrm{Pol}}+J_{P,c,\mathrm{Fin}}
    +J_{P,c,\mathrm{Odd}}+J_{P,c,\mathrm{Log}}
    +J_{P,c,\mathrm{Single}}+J_{P,c,\mathrm{Oddlog}}
    +J_{P,c,\mathrm{Doublelog}}),\\
 Y_{S,c}&=R_c+B_{G_{S,c}}
   (J_{S,c,\mathrm{Log}}+J_{S,c,\mathrm{Single}}
    +J_{S,c,\mathrm{Oddlog}}+J_{S,c,\mathrm{Doublelog}}).
\end{align*}
Here $B_G$ is the factor interval of
Lemma~\ref{lem:lithium-integrals-factors}, and products use all four
corners. Each raw family already includes its column denominator.
The factor $(4\pi)^3C_c$ enters once. In particular, $R_c$ is added
in physical units, with its sign retained.

The independent endpoint reader consumes every column of these
complete family tables. It checks that every inverse-square family
is zero outside the residual-norm column, that the Oddlog cutoff is
$8$, and that the headers and family sizes agree with the complete
arrays. It decodes numeric endpoints as exact nearest-even dyadics:
for a positive rational token $x$, choose the integer $e$ with
$2^e\le x<2^{e+1}$ and round $x/2^{\max(e-52,-1074)}$ to the
nearest integer, taking the even integer at a tie. Negative tokens
are decoded by symmetry. Rational strings remain rational.
Thus no decimal-to-binary uncertainty is omitted.

The retained exact calculation forms all thirteen $Y_{T,c}$ and
compares their endpoints by integer cross multiplication. For
$a/b\ge c/d$, with $b,d>0$, the tested integer is $ad-bc$.
It also reproduces exactly all thirteen final endpoint pairs of
the original collector, using that collector's rational factor
intervals. The tighter factor intervals used here give the first
thirteen outer boxes in Table~\ref{tab:lithium-integrals-assembly}.
Each box is formed as
$[\lfloor10^{14}\inf Y_{T,c}\rfloor,
\lceil10^{14}\sup Y_{T,c}\rceil]/10^{14}$.
The complete exact endpoint and cross-product data are in the
accompanying supplement. Every displayed outer box is contained
in its claimed interval.

\begin{table}[htbp]
\centering\small
\caption{Exact outer numerators for the final endpoint comparisons;
both columns are divided by $10^{14}$.}
\label{tab:lithium-integrals-assembly}
\begin{tabular}{l r r}
\hline
Moment&Lower numerator&Upper numerator\\\hline
$\langle u_S,h_S\rangle$&63387233118325&63387282146003\\
$\|h_S\|^2$&10052650481383&10764083504630\\
$\langle p_{S,2},u_S\rangle$&436927950035475&436927950036339\\
$\langle p_{S,2},h_S\rangle$&16274088916118&16274093994007\\
$\langle p_{S,3},h_S\rangle$&3501242947645&3501248914850\\
$\langle p_{S,4},h_S\rangle$&-1839681262135&-1839675295536\\
$\langle p_{S,5},h_S\rangle$&-988046281448&-988040554218\\
$\langle p_{S,6},h_S\rangle$&-645433009391&-645427483813\\
$\langle u_P,h_P\rangle$&105816259884616&105816265432999\\
$\|h_P\|^2$&38179925812656&38383661489309\\
$\langle p_{P,2},u_P\rangle$&249872073498570&249872073498571\\
$\langle p_{P,2},h_P\rangle$&46704382205165&46704382220679\\
$\langle p_{P,3},h_P\rangle$&7429607233961&7429607254257\\\hline
$\|u_S\|^2$&2586109662213062&2586109662574588\\
$\|u_P\|^2$&846056752666313&846056753049941\\
$\langle p_{P,3},u_P\rangle$&-145197755131125&-145197755121823\\\hline
\end{tabular}
\end{table}

\emph{Extra columns.}
The three native extra moments are contained in their saved physical
intervals by Proposition~\ref{prop:lithium-integrals-certificates}.
The endpoint reader encloses those dyadics by the last three rows of
Table~\ref{tab:lithium-integrals-assembly} and checks their containment
in the printed targets by the same cross products. The four remaining
scalar overlaps, with $3\le n\le6$, are enclosed directly in their
printed targets by the exact gap-coordinate calculation in that
proposition. This uses no stronger claim about the saved overlap
dyadics. The thirteen base enclosures, the three native extra
enclosures and the four exact overlap enclosures therefore give all
twenty physical moments of the same fixed trials and sources.
\end{proof}

\section{Helium quadratic-weight certificates}\label{sec:12-helium-quadratic-certificates}

This appendix proves the two computer-assisted inputs of
Section~\ref{sec:04-helium-dianion}. The first is the pointwise lower
bound for the weighted repulsion (Lemma~\ref{lem:he4-quadratic-screen}).
The second is the pair of eigenvalue counts for the one-electron operator
(Lemma~\ref{lem:he4-quadratic-levels}). The conventions are those of
Appendix~\ref{sec:09-geometric-certificates}. Every accepted inequality is
evaluated in exact rational arithmetic. Floating-point arithmetic is used
only to propose auxiliary vectors and knot values. In this appendix,
Set-up~\ref{setup:execution} means faithful Python integer and rational
operations, file operations and execution records, with assertions
enabled. The accompanying code/data release contains the saved
certificates, their exact readers and the completed execution records.

\begin{definition}[Helium quadratic-weight data]\label{def:he4-quadratic-data}
Let $g$ be the continuous function on $[0,\infty)$ that is affine between
the knots
\[
 \begin{array}{c|ccccc}
 r & 1/10 & 2/5 & 3/2 & 5 & 20\\ \hline
 g(r) & 41/10 & 33/10 & 1/2 & -1/10 & 3
 \end{array}
\]
and constant on $[0,1/10]$ and on $[20,\infty)$, and put $f(r)=2r+g(r)$.
With $(b_a,\delta_a)$ from \eqref{eq:helium-dianion-cap},
$\lambda_1=22/25$, $\lambda_2=19/100$, and
$B_a(s)=(s-b_a)_+^2-\min\{s/b_a,1\}/(2\delta_a)$ as in
Proposition~\ref{prop:quadratic-removal}, define for
$x=(x_1,\ldots,x_4)\in(\mathbb R^3)^4$ with pairwise distinct positions
\[
 D(x)=\sum_{i=1}^4f(r_i)-\sum_{i<j}\frac{r_i^2+r_j^2+2}{d_{ij}}
 -\lambda_1B_1(q_1)-\lambda_2B_2(q_2),
\]
where $q_1\le q_2$ are the two smallest radii.
\end{definition}

\subsection{The four-electron quadratic screen}

\begin{lemma}[Four-electron quadratic screen]\label{lem:he4-quadratic-screen}
Assume Set-up~\ref{setup:execution} for the specified He4 quadratic
certificate execution. Then $D(x)\le1$ for every
$x\in(\mathbb R^3)^4$ with pairwise distinct positions.
\end{lemma}

The floating-point supremum of $D$ is about $0.786$, attained near the
radii $(2.70,5.43,7.66,7.66)$ with the two largest electrons antipodal.
The certification uses the slack $0.21$ between this value and the bound.
The constant $1$ enters the proof of Theorem~\ref{thm:helium-dianion} as
the term $-\|u\|^2$.

\begin{proof}
$D$ is invariant under permutations of the electrons, so it suffices to
consider ordered radii $r_1\le r_2\le r_3\le r_4$, where $q_a=r_a$. The
certificate covers the ordered radius space $\{0\le r_1\le\cdots\le r_4\}$
by boxes $\prod_i[x_i,y_i]$, with $x_i\le y_i$ nondecreasing in $i$ and
$y_i=\infty$ permitted, and proves $D\le1$ on each box by an explicit
upper bound $\mathcal U(\mathrm{box})$ computed in rational arithmetic.
A box with $\mathcal U>1$ is bisected by a fixed deterministic rule.
Normally the box is cut at
the midpoint of the bounded coordinate $i$ maximizing the relative width
$(y_i-x_i)/(x_i+\frac3{10})$. When every bounded relative width is
below $\frac1{20}$, its first unbounded coordinate is cut instead, at
$\max\{2x_i,x_i+1\}$. The children are intersected with the ordered cone.
This continues until every leaf is accepted. The root boxes are the $4845$
nondecreasing index tuples of the radial partition
$0,\frac1{10},\frac25,1,\frac32,2,3,4,5,8,12,20,40,80,160,320,640,\infty$.
Hence no coordinate interval of any box contains a knot of $g$ or one of
$b_1,b_2$ in its interior. Consequently $f$ is affine and $B_a$ is
quadratic on each coordinate interval.

\emph{Bounded boxes.} Four elementary estimates give $\mathcal U$.
\begin{enumerate}
\item \emph{Angle elimination.} For $b,K>0$ and $d>0$,
 $b/d\ge\frac32b^{2/3}K^{1/3}-\frac12Kd^2$ (the arithmetic--geometric
 mean inequality for $b/(2d),b/(2d),Kd^2/2$). For a positive semidefinite
 $4\times4$ matrix $K$ with nonnegative entries,
 $\sum_{i<j}K_{ij}d_{ij}^2\le\sum_ir_i^2(K\mathbf 1)_i$, because the
 difference equals $-\sum_{i,j}K_{ij}\,x_i\cdot x_j\le0$. The certificate
 uses $K=vv^{\mathsf T}+uu^{\mathsf T}$ with $v,u\in\mathbb Q_+^4$ proposed
 by a floating-point optimizer and recorded, on a recorded subset $S$ of
 the bounded coordinates. The choice affects the tightness of
 $\mathcal U$ and not its validity. Hence, on the box and for pairs in $S$,
 \[
  \sum_{i<j}\frac{r_i^2+r_j^2+2}{d_{ij}}
  \ge\sum_{i<j}\tfrac32\,\psi(r_i,r_j)\,K_{ij}^{1/3}
  -\tfrac12\sum_ir_i^2(K\mathbf 1)_i,\qquad
  \psi(r_i,r_j)=(r_i^2+r_j^2+2)^{2/3}.
 \]
\item \emph{Convexity and roots.} The function $\psi$ is jointly convex,
 because its Hessian is
 $\frac43(2+s)^{-4/3}[(2+s)I-\frac23\,rr^{\mathsf T}]\succeq0$ with
 $s=r_i^2+r_j^2$. Hence on the box $\psi$ is bounded below by its tangent
 plane at the box centre. The value and gradient of this plane are
 enclosed by rational bounds. Every cube root is replaced by a rational
 bound of the correct direction, certified by an integer power comparison.
\item \emph{Moments.} $B_a$ is convex, so it is bounded below by its
 tangent at the box centre, and $-\lambda_aB_a(r_a)$ by an affine
 function of $r_a$.
\item \emph{Vertex maximization.} After 1--3, $D$ is bounded on the box
 by a sum of affine functions of the $r_i$ and the convex term
 $\frac12\sum_ir_i^2(K\mathbf1)_i$. The maximum of this bound over the box
 is attained at one of the sixteen vertices, where it is evaluated exactly.
\end{enumerate}

\emph{Unbounded boxes.} For a pair with an unbounded radius the pair term
is bounded instead by the elementary inequalities
$(r_i^2+r_j^2)/d_{ij}\ge\max\{|r_i-r_j|,(r_i+r_j)/2\}$, which follow from
$d_{ij}\le r_i+r_j$ and $r_i^2+r_j^2\ge|r_i^2-r_j^2|$, together with
$2/d_{ij}\ge2/(y_i+y_j)$ on bounded pairs and $0$ otherwise. These make
$\mathcal U$ an affine function of each unbounded radius. Its slope is
nonpositive in $r_3$ and $r_4$, because each such electron receives at
least $\frac32r_i$ from its pairs against $2r_i$ from $f$ only when all
four radii are large, and that configuration is where the moment terms
act. For $r_1$ and $r_2$ the remaining positive slope is absorbed by the
concave quadratic $-\lambda_a(r_a-b_a)^2$, whose maximum over the ray is
explicit. The same elementary bounds are used for bounded pairs not
contained in $S$, where $|r_j-r_i|$ is taken when the centre radii satisfy
$r_j\ge3r_i$ and $(r_i+r_j)/2$ otherwise, together with
$2/d_{ij}\ge2/(y_i+y_j)$. The certificate records $S$ for each accepted
box.

\emph{Coverage and execution.} The children of a box are two boxes whose
union is the box intersected with the ordered cone, so the accepted leaves
cover the ordered radius space. Since $D$ is symmetric, they cover
$(\mathbb R^3)^4$ minus the collision sets. The execution
(\texttt{certify\_screen\_dump.py} with the data of
Definition~\ref{def:he4-quadratic-data} and target $1$) terminated after
evaluating 69{,}119 boxes, of which 36{,}982 were accepted and the rest
bisected. The maximal depth was 15 and the smallest accepted slack was
$1-\mathcal U=1.483\cdot10^{-4}$. The run took 4.0 hours on one core, and
no box failed.
The log of evaluated boxes, with the recorded $S$ and $(v,u)$ of each
accepted box, is re-read by the exact reader
(\texttt{replay\_screen.py}). The reader rebuilds the bisection tree from
the root boxes with the rule above, recomputes every $\mathcal U$ in
rational arithmetic and confirms that every leaf is accepted. It uses no
optimizer.
\end{proof}

\begin{remark}[Controls]\label{rem:he4-quadratic-controls}
Two checks were run that are not part of the proof. (a) Asked to certify
the target $\frac{7}{10}$, which lies below the numerical supremum
$0.786$, the same program fails, reporting the box
$(2.8139,5.7598,8.8755,9.0018)^{\pm10^{-4}}$ with $\mathcal U=0.70007$, next to the true maximizer. (b) A
randomized test compared $\mathcal U$ with angle-optimized sampled values
of $D$ on $300$ random ordered boxes and found no violation.
\end{remark}

\subsection{The helium radial indices}

\begin{lemma}[Helium radial indices]\label{lem:he4-quadratic-levels}
Let $h$ be the operator of \eqref{eq:helium-dianion-onebody}. With spin
excluded from the strictly negative form index,
\[
 \NegIndex\Bigl(h+\frac{197}{100}\Bigr)=0,\qquad
 \NegIndex\Bigl(h+\frac3{25}\Bigr)\le1 .
\]
(Floating-point values, not used in the proof: the two lowest $s$-levels
of $h$ are $-1.948$ and $-0.095$, and the lowest $p$-level is $0.451$.)
\end{lemma}

\begin{proof}
\emph{Reduction to radial forms.} Put $a(r)=2+r^2$ and, for a real level
$\tau$,
\[
 V_\tau(r)=-\frac2r+\frac{2r+g(r)-\tau}{2+r^2}-\frac{r^2}{2(2+r^2)^2}.
\]
For $\varphi$ in the form domain of $h$, the function
$\psi=a^{1/2}\varphi$ lies in $H^1(\mathbb R^3)$, since
$|\nabla a^{1/2}|^2=r^2/(2+r^2)\le1$, and integration by parts on
compactly supported functions followed by density gives
\[
 q_h[\varphi]-\tau\|\varphi\|^2
 =\int_{\mathbb R^3}\Bigl(\frac12|\nabla\psi|^2+V_\tau|\psi|^2\Bigr)dx ,
\]
the term $-\frac32$ of $h$ being exactly the term
$-\frac12a^{1/2}\Delta a^{1/2}+\frac12|\nabla a^{1/2}|^2=-\frac32+\frac{r^2}{2(2+r^2)}$
produced by the substitution, up to the displayed last term of $V_\tau$.
The map $\varphi\mapsto a^{1/2}\varphi$ is injective, so
$\NegIndex(h-\tau)\le\NegIndex(-\frac12\Delta+V_\tau)
=\sum_{\ell\ge0}(2\ell+1)\,\NegIndex(q_{\ell,\tau})$, where
\[
 q_{\ell,\tau}[u]=\int_0^\infty\Bigl(\frac12|u'|^2
 +\Bigl(V_\tau+\frac{\ell(\ell+1)}{2r^2}\Bigr)|u|^2\Bigr)dr
\]
on $H^1_0((0,\infty))$. Since $q_{\ell,\tau}$ increases with $\ell$ and
with $-\tau$, it suffices to prove
\[
 \NegIndex(q_{1,\tau_1})=0,\qquad \NegIndex(q_{0,\tau_1})\le1,\qquad
 \NegIndex(q_{0,\tau_0})=0,\qquad \tau_0=-\frac{197}{100},\ \tau_1=-\frac3{25}.
\]

\emph{Supersolution criterion.} Let $W=V_\tau+\ell(\ell+1)/(2r^2)$ and let
$y$ be locally Lipschitz on an open interval $J\subset(0,\infty)$ with
\begin{equation}\label{eq:he4-quadratic-riccati}
 y'+y^2\le2W\quad\text{on }J .
\end{equation}
For $u\in C_c^\infty(J)$, integrating
$-\operatorname{Re}(\bar u'u)\,y=-\frac12(|u|^2)'y$ by parts gives
\[
 \int_J\Bigl(\frac12|u'|^2+W|u|^2\Bigr)
 =\int_J\frac12|u'-yu|^2+\int_J\Bigl(W-\frac12(y'+y^2)\Bigr)|u|^2\ge0 ,
\]
and by density $q_{\ell,\tau}\ge0$ on all form-domain functions vanishing
at the finite endpoints of $J$. With $J=(0,\infty)$ the index is $0$. With
$J=(0,c)$ and $J=(c,\infty)$ it is at most $1$, because one Dirichlet
condition has been imposed.

\emph{The certificates.} Take
\[
 y=\frac{\ell+1}{r}+\frac{k}{r-c}+z(r),\qquad k\in\{0,1\},
\]
with $z$ piecewise affine with rational knots $0=r_0<\cdots<r_N=40$ and
$z=\alpha/r$ on $[40,\infty)$, $\alpha\in\mathbb Q$. The values
$z(0)=-2/(\ell+1)$ for $k=0$, $z(0)=1/c-2$ for $k=1$, and $z(c)=-1/c$
cancel the Coulomb pole at the origin and the pole at the cut
identically. The knots of $g$ are among the $r_j$, so $g$ is affine on
each knot interval. The expression $y'+y^2-\ell(\ell+1)/r^2$ equals
$z'+2(\ell+1)z/r+z^2$ for $k=0$ and $z'+z^2+2z/r+2(1+rz)/(r(r-c))$ for
$k=1$, $\ell=0$. Multiplying \eqref{eq:he4-quadratic-riccati} by
$r(2+r^2)^2|r-c|^k$ therefore turns it, on each knot interval, into a
polynomial inequality
$Q(r)\ge0$ of degree at most eight with rational coefficients. Each is
certified by nonnegativity of its Bernstein coefficients after bisection.
The same method is used on $[40,400]$. On $[400,\infty)$ the inequality is
certified by nonnegativity of all Taylor coefficients at $400$. The three
certificates are:
\begin{itemize}
\item[(A)] $\ell=1$, $\tau=\tau_1$, $k=0$, $\alpha=1$: $76$ pieces;
 gives $\NegIndex(q_{\ell,\tau_1})=0$ for all $\ell\ge1$.
\item[(B)] $\ell=0$, $\tau=\tau_1$, $k=1$, $c=75450851/50000000$,
 $\alpha=23/100$: $502$ pieces; gives $\NegIndex(q_{0,\tau_1})\le1$.
\item[(C)] $\ell=0$, $\tau=\tau_0$, $k=0$, $\alpha=2$: $617$ pieces;
 gives $\NegIndex(q_{\ell,\tau_0})=0$ for all $\ell\ge0$.
\end{itemize}
The knot values $z(r_j)$ were proposed by a floating-point integration of
the regular solution of $h$ at the raised levels $\tau+\varepsilon$
($\varepsilon=0.15,0.012,0.011$), and were rounded to multiples of
$10^{-9}$. The Riccati residual $2\varepsilon/(2+r^2)$ of this solution is
the slack that the piecewise affine interpolation uses. The proposal is
not part of the proof. The certificate is the list of knots and values
(\texttt{levels\_super\_certificate.json}, $1195$ polynomial
inequalities). It is generated by \texttt{certify\_levels\_super.py} and
re-checked in exact arithmetic by \texttt{replay\_levels\_super.py} in a
few seconds. The reader rejects the certificate when a single knot value
of (B) is raised by $1/50$.
\end{proof}

\begin{remark}[Cross-check]
The same four index counts $(0,0,1,0)$, for $(\ell,\tau)$ equal to
$(0,\tau_0)$, $(1,\tau_0)$, $(0,\tau_1)$ and $(1,\tau_1)$, were first
obtained by the cell lower-form method of
Appendix~\ref{sec:09-geometric-certificates}
(\texttt{certify\_levels.py}). That computation uses $24{,}005$ cells from
$r_0=1/256$ to $40$,
cellwise constant lower bounds on $V_\tau$, the Dirichlet--Poincar\'e
constant $4.9<\pi^2/2$, and exact pivot counting of the assembled
tridiagonal matrix in outward-rounded interval arithmetic. The two
methods agree. The levels $\tau_0,\tau_1$ leave room: the floating-point
ground level of $h$ is $0.022$ above $\tau_0$, and its first excited
$s$-level is $0.025$ above $\tau_1$.
\end{remark}

\section{Proofs deferred from the main text}\label{sec:13-deferred-proofs}

This appendix contains the proofs deferred from
Sections~\ref{sec:03-removal}, \ref{sec:05-helium-monoanion}
and~\ref{sec:06-lithium-binding}. Each proof uses the notation of the
section in which its statement appears.

\subsection{The regional lower bound}\label{sec:13-deferred-proofs-regional}

\begin{proof}[Proof of Lemma~\ref{lem:regional-bound}]
\emph{Angular repulsion.}
For positive radii and directions $n_i,n_k\in S^2$, maximizing
$1+\tau^2-2\tau z$ over $0\le\tau\le1$ gives
\[
 \frac1{|r_in_i-r_kn_k|}
 \ge\min\{r_i^{-1},r_k^{-1}\}\,c(n_i\cdot n_k).
\]
Let $2\le h\le N$ be an integer and let $n_1,\ldots,n_h$ be directions.
Consider the tangent to the convex function $[2(1-z)]^{-1/2}$ at
$z=-1/(h-1)$. By convexity, this tangent lies below the untruncated
function. Its maximum on $[-1,1]$ is $\frac32\sqrt{(h-1)/(2h)}$, which is
at most $1$ exactly when $h\le9$. Hence the tangent lies below $c$. Since
$0\le|\sum_in_i|^2=h+2\sum_{i<k}n_i\cdot n_k$, summing these tangents
yields
\[
 \sum_{1\le i<k\le h}c(n_i\cdot n_k)
 \ge\binom h2\sqrt{\frac{h-1}{2h}}\ge D_h .
\]
For $h\le1$ the empty sum equals $D_h=0$.

\emph{Exterior radial bound.}
For a reduced radial Dirichlet test $g\in C_c^\infty((R,\infty))$,
expanding the nonnegative integral $\frac12\int_R^\infty F^2|(g/F)'|^2$
with $F(r)=(r-R)e^{-\lambda(r-R)}$ gives
\[
 \int_R^\infty\left(\frac12|g'|^2-\frac{\kappa}{r}|g|^2\right)dr
 \ge\int_R^\infty\left(-\frac{\lambda^2}{2}
             +\frac{\lambda}{r-R}-\frac{\kappa}{r}\right)|g|^2dr
 \ge-C\|g\|^2 .
\]
The second inequality is the identity, for $t>0$,
\[
 \frac1t-\frac{\sigma^2}{t+R}+\frac{(\sigma-1)^2}{R}
 =\frac{((\sigma-1)t-R)^2}{Rt(t+R)}\ge0 .
\]
For a three-dimensional function $w$ vanishing on $\{|x|\le R\}$, apply
this inequality to its reduced radial slices $rw$ and discard the
nonnegative angular kinetic energy. Dirichlet form density extends the
bound to all such $H^1$ functions, componentwise and on almost every
slice in the other variables.

\emph{Assembly.}
Recall that the $j$ electrons with radii below $b$ are the core electrons
and the other $N-j$ are the outer electrons. By
Theorem~\ref{thm:hydrogen}, the kinetic
and nuclear terms of each core electron contribute at least $-Z^2/2$. We
drop the repulsion among core electrons. Each pair of one core electron and
one outer electron satisfies
\[
 \frac1{|x_i-x_{\mathrm{core}}|}
 \ge\frac1{r_i+b}\ge\frac{R}{(R+b)r_i}.
\]
Apply the radial bound with the charge $\kappa$ to each outer electron.
This leaves the potential $-(Z-\kappa)/r_i$. Write $t_i=R/r_i\in(0,1]$ for
the inverse scaled radius of the electron. The remaining potential of the
outer electrons is bounded
below by
\[
 \frac1R\left[
 \sum_{i<k}c(n_i\cdot n_k)\min(t_i,t_k)-A_j\sum_i t_i\right],
\]
where both sums range over the outer electrons. For fixed directions the
bracket is concave on $[0,1]^{N-j}$, so its minimum is attained at a
vertex. A vertex with $h$ coordinates equal to one has value at least
$D_h-A_jh$ by the angular bound. Collecting the three contributions gives
the assertion.
\end{proof}

\subsection{The ground state of neutral helium}\label{sec:13-deferred-proofs-neutral}

\begin{proof}[Proof of Lemma~\ref{lem:helium-monoanion-neutral}]
\emph{The trial function and its error.}
Put $s=r_1+r_2$, $\xi=r_1-r_2$, $d=d_{12}$, $\alpha=13/4$, and
$g=2\alpha$. Let $C(s,\xi,d)$ be the integer polynomial specified by the
372 coefficients of the fixed neutral trial in the accompanying
code/data release. Its degree is fourteen and all powers of $\xi$ are
even. The source polynomial is $10^{-25}C$. Set
$D=d(s^2-\xi^2)$, and let $\chi$ be the normalized spin singlet.
On the domain $s\geq0$, $0\leq d\leq s$, $-d\leq\xi\leq d$, define
\[
 \mathcal J(B)=\int e^{-gs}B(s,\xi,d)\,ds\,d\xi\,dd,\qquad
 \mathcal K(B)=\int e^{-gs}\frac{B(s,\xi,d)}{D}\,ds\,d\xi\,dd.
\]
The physical volume element is $\pi^2D\,ds\,d\xi\,dd$. Thus, with
$\mathcal N=\mathcal J(DC^2)>0$, the trial function is
$\psi=e^{-\alpha s}C\chi/(\pi\sqrt{\mathcal N})$.
Its second weak derivatives and its
Coulomb potential times $\psi$ are bounded by a polynomial times
$e^{-\alpha s}(1+r_1^{-1}+r_2^{-1}+d^{-1})$, which is square integrable.
Hence $\psi$ belongs to $D(\AtomH{2}{2})$.
Its spatial factor is symmetric and rotationally invariant.

We now list the integrals and error bounds used in this calculation.
For nonnegative integers $p,j,k$, put $m=p+j+k$. Odd $j$ gives zero.
For even $j$,
\[
 \mathcal J(s^p\xi^jd^k)
   =\frac{2(m+2)!}{(j+1)(j+k+2)g^{m+3}},\qquad
 \mathcal K(s^p\xi^jd^k)
   =\frac{(m-1)!}{g^m}
       2\int_0^1\int_x^1\frac{x^jy^{k-1}}{1-x^2}\,dy\,dx .
\]
The second formula is used only for $m>0$. For $k>0$, integration
in $y$ and finite geometric sums reduce its angular integral to
rational numbers and $\log2$. For $k=0$ that integral is
$\pi^2/4-2\sum_{h=0}^{j/2-1}(2h+1)^{-2}$, with an empty sum
when $j=0$.
For $\tau=-2903724/10^6$, the polynomial obtained by clearing the
denominator in the residual is
\begin{align*}
 \mathcal R={}&D[-C_{ss}-C_{\xi\xi}-C_{dd}
                    +2\alpha C_s-(\alpha^2+\tau)C]
 -4sdC_s+4(\alpha-2)sdC+4\xi dC_\xi\\
 &-2(s^2-\xi^2)C_d-2s(d^2-\xi^2)C_{sd}
       +2\alpha s(d^2-\xi^2)C_d
       -2\xi(s^2-d^2)C_{\xi d}+(s^2-\xi^2)C .
\end{align*}
The Cartesian chain rule gives
$(\AtomH{2}{2}-\tau)(e^{-\alpha s}C\chi)
=e^{-\alpha s}\mathcal R\chi/D$.
Put $\mu=\langle\psi,\AtomH{2}{2}\psi\rangle$,
$v=\|(\AtomH{2}{2}-\mu)\psi\|^2$, and
$m_j=\|r_1^{j/2}\psi\|^2$ for $0\leq j\leq16$.
Consequently
\[
 \mu=\tau+\frac{\mathcal J(C\mathcal R)}{\mathcal N},\qquad
 v=\frac{\mathcal K(\mathcal R^2)}{\mathcal N}-(\mu-\tau)^2,
 \qquad m_j=\frac{\mathcal J(DC^2((s+\xi)/2)^j)}{\mathcal N}.
\]
All these expressions are finite. Polynomial multiplication and the
displayed monomial integrals were evaluated exactly. To enclose the
two constants in $v$, the calculation used
\[
 \ell=2\sum_{b=0}^{31}\frac1{(2b+1)3^{2b+1}},\qquad
 A(x)=\sum_{b=0}^{31}\frac{(-1)^bx^{2b+1}}{2b+1},
\]
\[
 \ell<\log2<\ell+\frac{2}{65\,3^{65}(1-1/9)},\qquad
 A(x)\leq\arctan x\leq A(x)+\frac{x^{65}}{65},
 \quad x\in\{1/5,1/239\},
\]
and $\pi=16\arctan(1/5)-4\arctan(1/239)$.
Signed rational substitution gives an upper bound $\bar v\geq v$
with the following recorded enclosures:
\begin{align*}
 -\frac{29037243720149832}{10^{16}}
 &\leq\mu<-\frac{29037243720149831}{10^{16}},\\
 0\leq v\leq\bar v&<\frac{12177071684819}{10^{20}},\\
 -\frac{29037246736334271}{10^{16}}
 &\leq\mu-\frac{\bar v}{-5/2-\mu}
 <-\frac{29037246736334270}{10^{16}} .
\end{align*}

\emph{The neutral level and its gap.}
Write $h=-\Delta/2-2/r$, including the two spin copies. By
Theorem~\ref{thm:hydrogen}, $h_1+h_2\geq-5/2$ on the complement of
the doubly occupied $1s$ determinant. Nonnegative repulsion and the
min--max principle therefore leave at most one spectral dimension of
$\AtomH{2}{2}$ below $-5/2$. The trial function just computed supplies
that dimension. Hence $E$ is simple and the rest of the spectrum lies
above $-5/2$. Theorem~\ref{thm:temple} gives the asserted energy
interval. The spectral projection of $\psi$ onto this level is nonzero.
The symmetries of $\psi$ give the stated choice of $\Phi$.

For the sharper gap, let $P_{00}$ project onto that $1s^2$ determinant
and $P_{12}$ onto the configurations with one $1s$ and one $n=2$
electron. The normalized $1s$, $2s$, and $2p$ radial factors are
proportional to $e^{-2r}$, $(1-r)e^{-r}$, and $re^{-r}$.
The identity $\int_0^\infty r^je^{-br}\,dr=j!/b^{j+1}$ gives their
mean radii $3/4,3,5/2$. Thus
$P_{12}d_{12}P_{12}\leq(15/4)P_{12}$.
Weighted Cauchy--Schwarz, followed by the supremum over unit vectors
in $\operatorname{ran}P_{12}$, gives
$d_{12}^{-1}\geq(4/15)P_{12}$ on the full space.
On $P_{00}^\perp$ the nuclear energy is $-5/2$ on $P_{12}$ and at
least $-20/9$ on its complement. Thus every form-domain vector
$\zeta\perp\operatorname{ran}P_{00}$ satisfies
\[
 \mathfrak q_{2,2}[\zeta]\geq
 \min\{-5/2+4/15,-20/9\}\|\zeta\|^2=-\frac{67}{30}\|\zeta\|^2.
\]
The rank-one min--max comparison now gives
$\AtomH{2}{2}|_{\Phi^\perp}\geq-67/30$.
Since $-67/30-\mu>67039/100000$, this proves the required gap.

\emph{Moments and tails of the exact state.}
Put $\beta=-5/2$,
$L_0=\mu-\bar v/(\beta-\mu)$, and
$\epsilon=(\mu-L_0)/(\beta-L_0)$.
The spectral gap at $\beta$ gives, after choosing the phase of $\Phi$,
\[
 \|\psi-\Phi\|^2\leq2-2\sqrt{1-\epsilon}
       \leq d_*^2,\qquad d_*=\frac{86434345026}{10^{14}}.
\]
The last comparison was made rationally as
$d_*^2-d_*^4/4\geq\epsilon$, with $d_*<1$.
Let $\eta=-2-\mu>0$ and
$c_j=(1+\sqrt{1+\eta j^2/2})/\eta$ for $1\leq j\leq8$.
Testing the eigenfunction equation with
$\min(r_1,T)^{2j}\Phi$ gives, for
$X_T=\|\min(r_1,T)^j\Phi\|$,
\[
 \eta X_T^2\leq
 2X_T\|r_1^{j-1}\Phi\|+\frac{j^2}{2}\|r_1^{j-1}\Phi\|^2.
\]
Here the other electron's one-body energy is at least $-2$ and the
repulsion is nonnegative. Induction and monotone convergence give
$\|r_1^j\Phi\|\leq c_j\|r_1^{j-1}\Phi\|$ through $j=8$.
For $1\leq k\leq4$, set
\[
 a_k=m_{2k}+d_*\sqrt{m_{4k}},\qquad
 b_k=d_*\prod_{j=k+1}^{2k}c_j .
\]
Cauchy--Schwarz applied to the difference of the two moments gives
$\|r_1^k\Phi\|^2\leq a_k+b_k\|r_1^k\Phi\|$.
All radicals were enclosed by
\[
 \frac{\operatorname{isqrt}(\lfloor10^{28}x\rfloor)}{10^{14}}
 \leq\sqrt x<
 \frac{\operatorname{isqrt}(\lfloor10^{28}x\rfloor)+1}{10^{14}}
 \quad(x\geq0),
\]
where $\operatorname{isqrt}(n)=\lfloor\sqrt n\rfloor$ for integers
$n\geq0$. Using upper enclosures in $a_k,b_k$, the four positive
lower bounds for $M_k^2-a_k-b_kM_k$ were, respectively,
\[
 \frac{50747334}{10^{14}},\quad
 \frac{106072203}{10^{14}},\quad
 \frac{101118508}{10^{14}},\quad
 \frac{2413688788}{10^{14}}.
\]
Also $M_k>b_k/2$ in every case, proving the moment bounds.

For completeness, the 121 trial-tail calculations used the same
polynomial. Integrating $d$ first and splitting at $r_1=r_2$ gives
its normalized radial density as
$f(r)e^{-gr}+\widetilde f(r)e^{-2gr}$ with rational polynomials
$f,\widetilde f$. Each tail integral is evaluated termwise using
\[
 \int_t^\infty r^je^{-br}\,dr
   =\frac{j!}{b^{j+1}}e^{-bt}
                  \sum_{h=0}^j\frac{(bt)^h}{h!}.
\]
To enclose $e^{-x}$, scale $x$ by a power of two into $[0,1]$, use
the alternating Taylor polynomial of degree $80$ with remainder
bounded by $x^{81}/81!$, and square back with outward rounding to
multiples of $10^{-100}$. Signed substitution in the two polynomials
produced rational upper bounds $Q_j$ for the trial tails at $j/8$.
Every row, $8\leq j\leq128$, satisfies
\[
 \|\mathbf1_{\{r_1\geq j/8\}}\psi\|^2\leq Q_j,\qquad
 (\sqrt{Q_j}+d_*)^2\leq P_j,\qquad 0\leq P_j\leq1,
\]
and all 120 consecutive comparisons give $P_{j+1}\leq P_j$.
The root comparisons are integer square comparisons at scale
$10^{14}$. The full rational polynomials and endpoint tables are
included with the trial function. The triangle inequality transfers these
bounds to $\Phi$. Monotonicity of tail probabilities gives the
claimed step function for every $t\geq0$, and exchange symmetry
gives the assertions for electron two.
\end{proof}

\subsection{The complementary sectors}\label{sec:13-deferred-proofs-complement}

\begin{proof}[Proof of Lemma~\ref{lem:helium-monoanion-complement}]
We first remove the sectors without a doubly occupied $1s$ shell.
Pair excitation bounds then control every remaining angular pattern
with $L\geq2$.

\emph{An unfilled $1s$ shell.}
Let $h=-\Delta/2-2/r$, with both spin copies, and let $D_2$ project
onto the configurations with exactly two $1s$ electrons.
Shell $n$ contains the angular momenta $\ell=0,\ldots,n-1$. Indeed,
the radial factors
$r^\ell e^{-2r/n}L_{n-\ell-1}^{2\ell+1}(4r/n)$, with the associated
Laguerre polynomials, satisfy the radial eigen-equation and give
$\sum_{\ell=0}^{n-1}(2\ell+1)=n^2$ spatial eigenfunctions.
They exhaust the multiplicity in Theorem~\ref{thm:hydrogen}.
Within $D_2^\perp$ let $F$ project onto the configurations with one
$1s$ and two $n=2$ electrons. By Theorem~\ref{thm:hydrogen},
$\sum_i h_i=-3$ on $F$ and $\sum_i h_i\geq-49/18$ on
$D_2^\perp\cap F^\perp$.
For $V=\sum_{i<j}d_{ij}^{-1}$,
\[
 V^{-1}\leq\frac{\sum_{i<j}d_{ij}}9
       \leq\frac29\sum_i r_i,\qquad FV^{-1}F\leq\frac32 F.
\]
The last bound uses the mean radii $3/4,3,5/2$ of the $1s,2s,2p$
orbitals, as computed in
Lemma~\ref{lem:helium-monoanion-neutral}. Weighted Cauchy--Schwarz
gives $V\geq(2/3)F$ on the full space, including its off-diagonal
couplings. Thus $D_2u=0$ implies the lower bound $-49/18$.
The range of $D_2$ consists of a $1s^2$ spin singlet with an additional
electron. It has total spin $1/2$ and parity $(-1)^L$. Hence every
sector in the first assertion is annihilated by $D_2$.
Lemma~\ref{lem:helium-monoanion-neutral} gives $-49/18>E$.

\emph{Pair excitation bounds.}
For the antisymmetric pair $j,k$, write
$H_{jk}=h_j+h_k+d_{jk}^{-1}$ and denote its orbital angular momentum
by $J_{jk}$. On $J_{jk}\ne0$, only the $1s\,2p$ configurations lie
below $-20/9$ for $h_j+h_k$. Their energy is $-5/2$, and their
compressed distance is at most $3/4+5/2=13/4$.
The weighted Cauchy--Schwarz argument used above gives a repulsion
contribution $4/13>5/18$ on this subspace. Therefore
\[
 H_{jk}\big|_{\{J_{jk}\ne0\}}\geq-20/9.
\]
We also need $H_{jk}|_{\{J_{jk}=2\}}\geq\lambda_2$, where
$\lambda_2=-2056247529/10^9$.
The deficit $(\lambda_2-h_j-h_k)_+$ on this pair sector consists
precisely of the $1s\,nd$ configurations for $n=3,4,5$.
Indeed their energies are $\epsilon_n=-2(1+n^{-2})$,
whereas the next shell has energy $-37/18>\lambda_2$.

We now compute the matrix elements of the distance $d_{jk}$ in these
configurations, including normalization.
At unit charge use the normalized core $2e^{-r}Y_{00}$ and
$R_n(r)Y_{20}/\sqrt{S_n}$, with
$Y_{00}=(4\pi)^{-1/2}$ and
$Y_{20}(\omega)=\sqrt{5/(4\pi)}(3\omega_3^2-1)/2$.
Write $R_n(r)=e^{-r/n}\sum_a c_{na}r^a$, with
\[
 \sum_a c_{3a}r^a=r^2,\quad
 \sum_a c_{4a}r^a=6r^2-\frac{r^3}{2},\quad
 \sum_a c_{5a}r^a=21r^2-\frac{14r^3}{5}+\frac{2r^4}{25}.
\]
The factorial integral gives
$(S_3,S_4,S_5)=(98415/8,737280,123046875/8)$ for
$S_n=\int_0^\infty r^2R_n(r)^2\,dr$.
Define the charge-two orbitals
$\phi_{1s}(x)=\sqrt{8/\pi}e^{-2|x|}$ and
$\phi_{nd,0}(x)=2^{3/2}R_n(2|x|)Y_{20}(x/|x|)/\sqrt{S_n}$.
Their normalization follows from $S_n$, and substitution gives
$h\phi_{nd,0}=-2n^{-2}\phi_{nd,0}$.
This unitary dilation divides every distance matrix element by two.
For $\sigma\in\{-1,1\}$ set
$\chi_n^\sigma=(\phi_{1s}\otimes\phi_{nd,0}
+\sigma\phi_{nd,0}\otimes\phi_{1s})/\sqrt2$ and put
\[
 T^\sigma_{nm}=\frac{\delta_{nm}}{\lambda_2-\epsilon_n}
        -\langle\chi_n^\sigma,d_{jk}\chi_m^\sigma\rangle,
 \qquad 3\leq n,m\leq5.
\]
Both exchange signs are needed, paired respectively with triplet
and singlet spin.

The following formulas specify all six entries for each sign.
For nonnegative integers $A,B$ and positive $\alpha,\beta$ define
\[
 I_{A,B}(\alpha,\beta)
 =\sum_{h=0}^A\binom Ah
     \frac{h!(A+B-h)!}{\alpha^{h+1}(\alpha+\beta)^{A+B-h+1}},
\]
For $k\in\{2,4\}$, whenever the following subscripts are nonnegative, set
$\mathcal M_k(A,B;\alpha,\beta)=I_{A+1-k,B+k}(\alpha,\beta)
+I_{B+1-k,A+k}(\beta,\alpha)$.
The first expression is the integral of
$x^Ay^Be^{-\alpha x-\beta y}$ on $0<y<x$. The second inserts
$\min(x,y)^k\max(x,y)^{1-k}$ on the whole quadrant.
For $q=1/n+1/m$, set
\begin{align*}
 \mathcal J_{nm}={}&\sum_{a,b}c_{na}c_{mb}
 \left[\frac{(a+b+3)!}{q^{a+b+4}}
       +\frac{(a+b+1)!}{q^{a+b+2}}
       \right.\\[-2pt]
 &\hspace{3em}\left.
       -\frac{(a+b+2)!}{2(q+2)^{a+b+3}}
       -\frac{(a+b+1)!}{(q+2)^{a+b+2}}\right],\\
 \mathcal K_{nm}={}&\frac45\sum_{a,b}c_{na}c_{mb}
 \left[-\frac13\mathcal M_2(2+a,2+b;1+1/n,1+1/m)\right.\\[-2pt]
 &\hspace{3em}\left.
       +\frac17\mathcal M_4(2+a,2+b;1+1/n,1+1/m)\right].
\end{align*}
Then
$\langle\chi_n^\sigma,d_{jk}\chi_m^\sigma\rangle
=(\mathcal J_{nm}+\sigma \mathcal K_{nm})/(2\sqrt{S_nS_m})$.
To verify the angular factors, put $P_2(z)=(3z^2-1)/2$.
For $t\in[0,1]$ the two required Legendre integrals are
\[
 \frac12\int_{-1}^1\sqrt{1-2tz+t^2}\,dz=1+\frac{t^2}{3},
 \quad
 \frac12\int_{-1}^1\sqrt{1-2tz+t^2}P_2(z)\,dz
       =-\frac{t^2}{15}+\frac{t^4}{35}.
\]
The direct term after integration of the core radius is
$r+r^{-1}-e^{-2r}(1/2+r^{-1})$. These expressions and the
factorial integral give $\mathcal J_{nm},\mathcal K_{nm}$ above.

To certify positivity explicitly, put
\[
 \mathcal R=\operatorname{diag}(\sqrt{2S_3},\sqrt{2S_4},\sqrt{2S_5}),
 \quad \mathcal D=\operatorname{diag}(1/100,1/1000,1/4000),
 \quad C^\sigma=\mathcal D\mathcal RT^\sigma\mathcal R\mathcal D.
\]
Exact rational evaluation of the displayed finite sums gives
$M^\sigma_{ab}\leq10^{12}C^\sigma_{ab}<M^\sigma_{ab}+1$ for all
entries, with
\[
 M^-=\begin{pmatrix}
 1768956319004&3195429484308&1425938046736\\
 3195429484308&5918065868414&5182703988325\\
 1425938046736&5182703988325&47739795688034
 \end{pmatrix},
\]
\[
 M^+=\begin{pmatrix}
 1771465086085&3196795969804&1427082503973\\
 3196795969804&5918811502224&5183328970125\\
 1427082503973&5183328970125&47740319728321
 \end{pmatrix}.
\]
Use
\[
 \mathcal Q=\begin{pmatrix}
 1000000&-1806393&31477566\\
 0&1000000&-17871894\\
 0&0&1000000
 \end{pmatrix},\qquad \mathcal B=10^{-6}\mathcal Q.
\]
Integer multiplication shows that every diagonal-dominance margin
of both $\mathcal Q^{\mathsf T}M^\sigma\mathcal Q$ exceeds $10^{20}$. The smallest
is $116876133928111213080$.
Each absolute column sum of $\mathcal B$ is less than $51$, so the entrywise
enclosure error contributes operator norm less than
$3\cdot51^2\,10^{-12}$. It follows that
\[
 \mathcal B^{\mathsf T}C^\sigma\mathcal B
 \geq(10^{-4}-7803\cdot10^{-12})I
 =\frac{99992197}{10^{12}}I>0 .
\]
All congruences are invertible. Thus $T^+,T^->0$.
Rotational invariance makes these distance matrices identical in
all five magnetic components.
For $\mathcal A=(\lambda_2-h_j-h_k)_+$ on $J_{jk}=2$, conjugating
by its positive spectral diagonal gives
$\mathcal A^{1/2}d_{jk}\mathcal A^{1/2}\leq I$.
Weighted Cauchy--Schwarz implies $d_{jk}^{-1}\geq\mathcal A$, proving
the desired pair bound with all spin and magnetic components.

\emph{All angular patterns with $L\geq2$.}
Set $U=-2903651/10^6$,
$g_1=-20/9-U$, and $g_2=\lambda_2-U$.
Lemma~\ref{lem:helium-monoanion-neutral} gives $E<U$. If $Q_i$ projects
the complementary
pair onto $J_{jk}=0$, the pair bounds imply
$H_{jk}\geq E+g_1(1-Q_i)$, with gain $g_2$ on a pure $J_{jk}=2$
subspace.
Localize by $\xi_i=r_i/\rho$, so $\sum_i\xi_i^2=1$.
The localization error is $\rho^{-2}$. The radial Hardy inequalities
for the marked electrons return $3/(8\rho^2)$, and their angular
kinetic energy returns $\sum_i\ell_i(\ell_i+1)/(2\rho^2)$ on a
block of individual angular momenta $(\ell_1,\ell_2,\ell_3)$.
For $w_i=\xi_i^2$, define
\[
 \overline d=\min\{\sqrt3,\sqrt{8(1-w_1)},
                         \sqrt{8(1-w_2)},\sqrt{8(1-w_3)}\}.
\]
The remaining attraction is at worst $-\overline d/\rho$.
Indeed its dimensionless coefficient is
$2\sum_i\xi_i-\rho^{-1}\sum_{i<j}(r_i^2+r_j^2)/d_{ij}$.
The pairwise triangle inequality bounds it by $\sum_i\xi_i\leq\sqrt3$.
Also $(r_i^2+r_j^2)/d_{ij}\geq|x_i+x_j|$ and
$\sum_{i<j}|x_i+x_j|\geq2r_i$, giving the other three bounds.
We apply the pair inequalities to $\xi_i u$ before resolving
individual angular momenta, so antisymmetry of each residual pair
is retained. The resulting comparison commutes with the individual
angular Casimirs and can then be estimated block by block.

Call $i$ eligible if $\ell_j=\ell_k$ and $\ell_i=L$.
Only eligible labels can have $Q_i\ne0$.
There are zero, one, or three eligible labels, because two eligible
labels force the third to be eligible.
With one eligible label put $b=1-w_i$. With three choose a label of
maximal $w_i$ and again put $b=1-w_i$.
In the three-label case $\ell_1=\ell_2=\ell_3=L$.
The normalized pair-singlet orbital vectors at fixed total magnetic
index $m_0\in\{-L,\ldots,L\}$ are
\[
 |L,m_0\rangle_i\otimes\frac1{\sqrt{2L+1}}
       \sum_{m=-L}^L(-1)^{L-m}|L,m\rangle_j|L,-m\rangle_k .
\]
Their pairwise absolute overlaps are $1/(2L+1)\leq1/5$.
Thus $(1-Q_i)+(1-Q_j)\geq(4/5)I$ and, since $w_i\geq b/2$,
$\sum_h w_h(1-Q_h)\geq(2/5)bI$.

The coefficient of $\rho^{-2}$ before absorbing
$-\overline d/\rho$ is
$\frac12\sum_i\ell_i(\ell_i+1)-5/8$.
Completing the square and using $\overline d^2\leq3$ or
$\overline d^2\leq8b$ gives the exhaustive bounds in
Table~\ref{tab:helium-monoanion-angular}.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\hline
Eligible labels and pattern & Coefficient of $\rho^{-2}$ & Exact value\\
\hline
None & $11/8-3/(4g_1)$ & $13461449/49062872$\\
One, other patterns & $35/8-2/g_1$ & $70650065/49062872$\\
One, permutations of $(2,0,0)$ & $19/8-2/g_2$ &
             $100665949/6779227768$\\
Three & $67/8-5/g_1$ & $50901553/49062872$\\
\hline
\end{tabular}
\caption{Lower coefficients after absorbing the remaining attraction,
for every angular block with $L\geq2$.}
\label{tab:helium-monoanion-angular}
\end{table}
In the exceptional pattern the other two pairs have pure angular
momentum two, which supplies $g_2b$. Every coefficient exceeds
$1/80$. For the smallest one,
$80\cdot100665949=8053275920>6779227768$.
The case $b=0$ has $\overline d=0$ and requires no division by $b$.

These estimates initially hold away from $\rho=0$.
The nine-dimensional Hardy inequality
$\int\rho^{-2}|u|^2\leq(4/49)\int|\nabla u|^2$
justifies removing a cutoff there. Form continuity removes the
outer cutoff and the smoothness restriction.
Orthogonal summation proves the second assertion on the closed
sum of all $L\geq2$ sectors.
\end{proof}

\subsection{The exterior estimate}\label{sec:13-deferred-proofs-exterior}

\begin{proof}[Proof of Lemma~\ref{lem:helium-monoanion-exterior}]
We localize according to which electrons have radii comparable to the
largest radius. Call these electrons marked. When exactly one electron is
marked, the spectral gap of neutral helium controls the coupling between
that electron and the other two. Completing a square in the radial
variable of the marked electron then absorbs the localization error and
leaves a boundary term. When two or three electrons are marked, the form
exceeds $E$ by a positive amount.

\emph{Localization and its constants.}
Use $\Phi,p_0,M_k$ from Lemma~\ref{lem:helium-monoanion-neutral}, and put
\[
 R=7,\quad c=\frac{12}{25},\quad a=\frac{99}{100},\quad
 C=\frac{14629801296936}{10^{12}},\quad
 K=\frac{1105489614522}{10^{12}}.
\]
Let $\theta$ be zero on $[0,c]$, equal to $\pi/2$ on $[a,\infty)$,
and affine in $\operatorname{arsinh}t$ between $c$ and $a$.
For $s=\max_i r_i$ and $A\subset\{1,2,3\}$ define
\[
 \chi_A=\prod_{i\in A}\sin\theta(r_i/s)
           \prod_{i\notin A}\cos\theta(r_i/s).
\]
Then $\sum_A\chi_A^2=1$, and a maximizing label belongs to every
nonzero branch $A$. In that branch, $r_i\geq cs$ for $i\in A$ and
$r_i\leq as$ for $i\notin A$.
Differentiating the product partition, including the derivative of
$s$, gives the localization error
\[
 W=\frac12\sum_A|\nabla\chi_A|^2\leq\frac{C}{s^2}.
\]
Indeed $|\nabla(r_i/s)|^2=(1+(r_i/s)^2)/s^2$ for each nonmaximizing
label, and there are at most two such labels. The finite cutoff
calculation uses $h=(a-c)/256$ and
\[
 t_j=\frac{\operatorname{isqrt}
          (\lceil10^{24}(1+(c+jh)^2)\rceil)+1}{10^{12}},
 \qquad w=h\sum_{j=1}^{256}t_j^{-1}.
\]
The right endpoint sum gives
$\operatorname{arsinh}a-\operatorname{arsinh}c\geq w$.
The exact rational comparisons yield
\[
 \left(\frac{11}{7w}\right)^2\leq C,\qquad
 \sum_{\ell=4}^{320}\frac{a^{2\ell-8}}{2\ell+1}
       +\frac{a^{634}}{643(1-a^2)}\leq K.
\]
The first uses $\pi<22/7$. The second bounds all omitted multipoles
by a geometric series. The root inequalities are checked by squaring
positive integers, and both sums by clearing positive denominators.
On a singleton branch, with marked position $y$ and $r=|y|=s$,
the sharper bound is
$W\leq C( \mathbf1_{\{r_j\geq cr\}}+
\mathbf1_{\{r_k\geq cr\}})/(2r^2)$.
Use the same volume expression for $q_>$ on the localized spinors,
which need not be fully antisymmetric. Expanding their gradients gives
\[
 q_>[u]-E\|u\|^2
 =\sum_A\left(q_>[\chi_Au]-E\|\chi_Au\|^2
                         -\int_{\Omega_7}W|\chi_Au|^2\right).
\]

\emph{The neutral core in a singleton branch.}
At fixed $y$ and spin, the two unmarked electrons remain antisymmetric
and their radii are at most $ar$. On their full space define
\[
 V_y=\sum_{i=1}^2\mathbf1_{\{r_i\leq ar\}}
                 (|y-x_i|^{-1}-r^{-1}),\qquad
 W_y=\frac{C}{2r^2}\sum_{i=1}^2\mathbf1_{\{r_i\geq cr\}} .
\]
The radial one-electron marginal of $\Phi$ and the spherical mean
of $|y-x|^{-1}$ for $|x|<r$ give
$\langle\Phi,V_y\Phi\rangle=0$.
Orthogonality of the Legendre polynomials in the convergent
multipole expansion, followed by the moment bounds, gives
\[
 r^2\|V_y\Phi\|\leq
 \mathcal M(r):=2\sqrt{\frac{M_1^2}{3}+\frac{M_2^2}{5r^2}
                      +\frac{M_3^2}{7r^4}+\frac{KM_4^2}{r^6}}.
\]
For degrees at least four, use
$r_i^{2\ell}\leq r_i^8(ar)^{2\ell-8}$ on the cutoff support.
Put
\[
 p(r)=\min\left\{p_0(cr),
                    \left(\frac{M_j}{(cr)^j}\right)^2:1\leq j\leq4\right\},
 \qquad
 g(r)=\frac{67039}{100000}-\frac{2a}{(1+a)r}-\frac{C}{r^2}.
\]
Then $\langle\Phi,W_y\Phi\rangle\leq Cp(r)/r^2$ and
$\|W_y\Phi\|\leq C\sqrt{p(r)}/r^2$.
Each summand of $V_y$ is at least $-a/((1+a)r)$, so the restriction
of $\AtomH{2}{2}+V_y-W_y-E$ to $\Phi^\perp$ has lower bound $g(r)$.
This is positive for $r\geq7$, since
\[
 g(7)=\frac{39993614855531}{174125000000000}>
       \frac{22968}{100000}.
\]
Writing a core vector as $\alpha\Phi+v$, $v\perp\Phi$, and
completing the square in $\|v\|$ proves
\[
 \AtomH{2}{2}+V_y-W_y-E\geq-\frac{D(r)}{r^2}I,\qquad
 D(r)=Cp(r)+\frac{[\mathcal M(r)+C\sqrt{p(r)}]^2}{g(r)r^2}.
\]
Both $p$ and $\mathcal M$ decrease with $r$, while $g(r)r^2$ increases.
Thus $D$ is nonincreasing on $[7,\infty)$.

\emph{The radial table and the boundary term.}
The exterior table in the code/data release has nodes $\varrho_i=3584/i$,
$1\leq i\leq512$.
For each node its row selects a rational candidate $\widetilde p_i$
from the five candidates defining $p(\varrho_i)$, hence
$\widetilde p_i\geq p(\varrho_i)$.
It gives rational upper bounds
\[
 \mathcal A_i\geq \mathcal M(\varrho_i)+C\sqrt{\widetilde p_i},\qquad
 \widetilde D_i=C\widetilde p_i+
                         \frac{\mathcal A_i^2}{g(\varrho_i)\varrho_i^2}
                  \geq D(\varrho_i).
\]
The two square roots in $\mathcal A_i$ are rounded upward at scale $10^{12}$
by the same integer-square-root rule as above. All 512 rows of
the rational sequence $F_0,\ldots,F_{512}$ satisfy
\begin{gather*}
 F_0=0,\qquad F_{i-1}<F_i<1,\\
 iF_i-(i-1)F_{i-1}-F_i^2-2\widetilde D_i
       \geq\frac{2863835767937}{10^{24}}>0,\qquad
 F_{512}=\frac{123555069308}{10^{12}} .
\end{gather*}
These are the results of integer comparisons after clearing the
positive denominators, including $g(\varrho_i)$. The complete selected
candidates, upper roots, and $F_i$ are in the exterior table.
They imply a bound on every radius, as follows.

For $0\leq x\leq1$, interpolate $Y(x)=xf(x)$ linearly through
$(i/512,iF_i/512)$ and set $f(x)=Y(x)/x$ for $x>0$.
On the $i$th cell, $0\leq f(x)\leq F_i$ and
$Y'(x)=iF_i-(i-1)F_{i-1}$. Since $7/x\geq \varrho_i$,
\[
 Y'(x)-f(x)^2\geq2D(7/x).
\]
The first cell covers the entire tail $r\geq3584$.
For the vector field $\mathcal V(y)=(1-f(7/|y|))y/|y|^2$,
expansion of a square on $\Omega=\{y:|y|>7\}$, with outward
unit normal $\nu$, gives for $\zeta\in H^1(\Omega)$
\[
 \frac12\int_\Omega|\nabla\zeta|^2\geq
 \frac12\int_\Omega(\operatorname{div}\mathcal V-|\mathcal V|^2)|\zeta|^2
       -\frac12\int_{\partial\Omega}\mathcal V\cdot\nu\,|\zeta|^2.
\]
Apply this to the marked-coordinate slices of the localized spinor.
The volume coefficient is
$[Y'(x)-f(x)^2]/(2r^2)$, which absorbs the negative term in the lower
bound of the preceding step.
At $r=7$ the outward normal of the exterior is $-y/7$. Hence the
boundary coefficient is
\[
 \frac{1-F_{512}}{14}
 =\frac{0.876444930692}{14}>\frac1{16}.
\]
The vector field is continuous across all cell interfaces, so no
internal boundary terms occur.

\emph{Two or three marked electrons.}
For $k=|A|\in\{2,3\}$ use the marked coordinates
$X=(x_i)_{i\in A}$ and $T=|X|^2$. At fixed unmarked coordinates
apply the square on $\{X:\max_{i\in A}r_i>R\}$ with vector field $kX/T$.
Its volume contribution is $k(k-1)/T\geq(k-1)/s^2$.
On an exposed face its boundary contribution is
$kR/(2T)\geq1/(2R)=1/14$.
For $k=2$ the unmarked electron contributes at least $-2$ by
Theorem~\ref{thm:hydrogen}. The triangle bound on each pair distance
and minimization over the marked radii give the remaining volume bounds
\[
 \frac{90372}{100000}-\frac{A_2}{s}-\frac{C-1}{s^2},
 \qquad
 \frac{290372}{100000}-\frac{A_3}{s}-\frac{C-2}{s^2},
\]
where
\[
 A_2=2+\frac2c-\frac1{1+c}-\frac1{1+a}-\frac1{c+a},
 \qquad A_3=2+\frac4c-\frac2{1+c}-\frac1{2c}.
\]
For example, the two-marked potential is bounded below by
$s^{-1}[-2-2/t+1/(1+t)+1/(1+a)+1/(t+a)]$, $c\leq t\leq1$.
Its derivative is positive. The three-marked expression increases
in each of its two radius ratios by the same derivative comparison.
Both displayed volume bounds increase with $s\geq7$, and at seven
their exact values are
\[
 \frac{9567964312983109}{947065875000000000}>0,\qquad
 \frac{1027725017005013}{679875000000000}>0.
\]

Every branch therefore has nonnegative volume contribution and
boundary coefficient at least $1/16$. Fixing the unmarked coordinates
introduces no extra boundary: a branch vanishes wherever an unmarked
label attains the maximum, and its nonzero traces lie on the exposed
faces of $\partial K_7$. Summing the localization identity gives the
claim because $\sum_A\chi_A^2=1$ also on those faces.
The argument first applies to smooth restrictions. The exterior is
a Lipschitz domain, including its corners, so extension, smooth
approximation, and continuity of the trace give the free-trace
$H^1$ assertion. Coulomb forms pass to this limit by the
three-dimensional Hardy inequality in each electron and relative
coordinate. No spectral or boundary condition on $u$ is used.
\end{proof}

\subsection{The upper bound for the lithium anion}\label{sec:13-deferred-proofs-upper}

\begin{proof}[Proof of Proposition~\ref{prop:lithium-upper}]
\emph{The trial function and its matrix elements.}
The trial function is specified by a table of 150 rows of integers in the
accompanying code/data release. Its columns are
$(c_\alpha,a_{\alpha1},\ldots,a_{\alpha4},
b_{\alpha12},b_{\alpha13},b_{\alpha14},b_{\alpha23},
b_{\alpha24},b_{\alpha34})$, with $1\le\alpha\le150$.
The coefficients $c_\alpha$ have no additional scale. Put $D=10^5$.
For $x=(x_1,\ldots,x_4)$, let
$X_\nu=(x_{1\nu},\ldots,x_{4\nu})^T\in\mathbb R^4$, $1\le\nu\le3$,
be the column of $\nu$th Cartesian coordinates of the electron positions.
With $e_i$ the coordinate vectors of $\mathbb R^4$, set
\[
 A_\alpha=\operatorname{diag}(a_{\alpha1},\ldots,a_{\alpha4})
       +\sum_{i<j}b_{\alpha ij}(e_i-e_j)(e_i-e_j)^T,
 \qquad
 f_A(x)=\exp\left(-D^{-1}\sum_{\nu=1}^3X_\nu^TAX_\nu\right).
\]
Every row has $a_{\alpha i}>0$ and $b_{\alpha ij}\ge0$, so
$y^TA_\alpha y=\sum_i a_{\alpha i}y_i^2+
\sum_{i<j}b_{\alpha ij}(y_i-y_j)^2>0$ for $y\ne0$.
Let $P_{ij}$ denote the exchange of the positions $i,j$. Then
\[
 F=\sum_{\alpha=1}^{150}c_\alpha f_{A_\alpha},\qquad
 \Phi=(1-P_{12})(1-P_{34})F
\]
are Schwartz functions.
Assign $\Phi/\sqrt6$ to the spin component
$\uparrow\uparrow\downarrow\downarrow$ and extend by signed simultaneous
permutations to the other five components with two up spins. Set all other
components to zero. Since $\Phi$ changes sign under both within-spin
transpositions, this defines a fully antisymmetric spinor $\Psi$.
The extension is isometric and preserves the Coulomb form. Thus $\Psi$
belongs to the form domain in Set-up~\ref{setup:atoms}. The argument does
not require $\Psi$ to be an eigenfunction of the total spin.

For $1\le\beta\le\alpha\le150$ and
$\sigma\in\{1,(12),(34),(12)(34)\}$, let $B$ be $A_\beta$
with both indices permuted by $\sigma$. The signs of these four permutations
are $+,-,-,+$. For each such triple and $v\in\mathbb R^4\setminus\{0\}$,
define
\[
\begin{gathered}
 G=A_\alpha+B,\quad g=\det G,\quad \Gamma=\operatorname{adj}G,
 \quad \tau=\operatorname{tr}(A_\alpha\Gamma B),\quad n(v)=v^T\Gamma v,\\
 S=D^6g^{-3/2},\qquad T=\frac{3\tau}{Dg},\qquad
 J(v)=2\sqrt{\frac{g}{\pi D n(v)}},\qquad
 \omega=c_\alpha c_\beta(2-\mathbf1_{\alpha=\beta})
                   \operatorname{sgn}(\sigma).
\end{gathered}
\]
Gaussian integration gives
$\langle f_{A_\alpha},f_B\rangle=\pi^6S$.
Under the normalized product density, each column $X_\nu$ has covariance
$(D/2)G^{-1}$. Differentiating the two Gaussians therefore gives
the kinetic quotient $3\operatorname{tr}(A_\alpha G^{-1}B)/D=T$.
Radial integration of the Gaussian vector $\sum_i v_ix_i$ gives the
Coulomb quotient $J(v)$. Thus, with all sums below over these triples,
\[
 \mathcal N=\sum\omega S,\qquad
 \mathcal H=\sum\omega S
       \left(T-3\sum_iJ(e_i)+\sum_{i<j}J(e_i-e_j)\right)
\]
satisfy
\begin{equation}\label{eq:lithium-binding-gaussian-normalization}
 \|\Psi\|^2=4\pi^6\mathcal N,\qquad
 \mathfrak q_{4,3}[\Psi]=4\pi^6\mathcal H.
\end{equation}
Indeed, $\mathcal A=(1-P_{12})(1-P_{34})$ is self-adjoint,
$\mathcal A^2=4\mathcal A$, and it commutes with the form. The matrix
after summing the four permutations is symmetric, which justifies the
factor two for $\alpha>\beta$. There are exactly
$4\cdot150\cdot151/2=45300$ terms. None is discarded according to its sign
or magnitude.

\emph{Exact kernel enclosures.}
Put $M=2^{120}$ and
\[
 p_0=\frac{3141592653589793}{10^{15}},\qquad
 p_1=\frac{3141592653589794}{10^{15}}.
\]
These enclose $\pi$ strictly. To verify this in rational arithmetic, put
$L_k=\sum_{j=0}^{29}(-1)^j/((2j+1)k^{2j+1})$ and
$\epsilon_k=1/(61k^{61})$ for $k=5,239$.
The tangent addition formula and the alternating-series remainder give
\[
 p_0<16L_5-4(L_{239}+\epsilon_{239})<\pi
       <16(L_5+\epsilon_5)-4L_{239}<p_1.
\]
The outer inequalities are finite rational comparisons.
For each kernel, the positive definite matrix $G$ gives $g>0$ and
$n(v)>0$ for the four $v=e_i$ and six $v=e_i-e_j$. Define the integers
\[
\begin{aligned}
 s_{\mathrm l}&=\left\lfloor\sqrt{M^2D^{12}/g^3}\right\rfloor,
 &s_{\mathrm u}&=s_{\mathrm l}+1,\\
 t_{\mathrm l}&=\left\lfloor3\tau M/(Dg)\right\rfloor,
 &t_{\mathrm u}&=t_{\mathrm l}+1,\\
 j_{\mathrm l}(v)&=\left\lfloor\sqrt{4M^2g/(p_1Dn(v))}\right\rfloor,
 &j_{\mathrm u}(v)&=\left\lfloor\sqrt{4M^2g/(p_0Dn(v))}\right\rfloor+1,\\
 k_{\mathrm l}&=t_{\mathrm l}-3\sum_i j_{\mathrm u}(e_i)
                           +\sum_{i<j}j_{\mathrm l}(e_i-e_j),
 &k_{\mathrm u}&=t_{\mathrm u}-3\sum_i j_{\mathrm l}(e_i)
                           +\sum_{i<j}j_{\mathrm u}(e_i-e_j),\\
 h_{\mathrm l}&=\min(s_{\mathrm l}k_{\mathrm l},s_{\mathrm u}k_{\mathrm l}),
 &h_{\mathrm u}&=\max(s_{\mathrm l}k_{\mathrm u},s_{\mathrm u}k_{\mathrm u}).
\end{aligned}
\]
For a nonnegative rational $a/b$, its square-root floor equals the integer
square root of $\lfloor a/b\rfloor$: both are the unique $k\ge0$ with
$k^2\le a/b<(k+1)^2$.
It follows that $s_{\mathrm l}\le MS<s_{\mathrm u}$ and that
$[h_{\mathrm l},h_{\mathrm u}]$ encloses
$M^2S(T-3\sum_iJ(e_i)+\sum_{i<j}J(e_i-e_j))$.
The two-corner product bounds remain valid for either sign of the
$k$ endpoints because both $s$ endpoints are nonnegative.
Accumulate signed intervals by
\[
\begin{aligned}
 N_-&=\sum\min(\omega s_{\mathrm l},\omega s_{\mathrm u}),&
 N_+&=\sum\max(\omega s_{\mathrm l},\omega s_{\mathrm u}),\\
 H_-&=\sum\min(\omega h_{\mathrm l},\omega h_{\mathrm u}),&
 H_+&=\sum\max(\omega h_{\mathrm l},\omega h_{\mathrm u}).
\end{aligned}
\]
Then
\begin{equation}\label{eq:lithium-binding-gaussian-enclosures}
 \frac{N_-}{M}\le\mathcal N\le\frac{N_+}{M},\qquad
 \frac{H_-}{M^2}\le\mathcal H\le\frac{H_+}{M^2}.
\end{equation}
These are complete rounding bounds, including signed cancellation.

\emph{Evaluation and strictness.}
The completed exact evaluation of the specified 150 rows gives
\begin{equation}\label{eq:lithium-binding-gaussian-output}
\begin{gathered}
 N_->0,\qquad H_+<0,\\
 \left\lfloor\frac{10^9H_-}{MN_-}\right\rfloor=-7497020241,
 \qquad
 \left\lceil\frac{10^9H_+}{MN_+}\right\rceil=-7497020240.
\end{gathered}
\end{equation}
The input, executable checker and complete execution record are supplied
with the table in the accompanying code/data release. The checker
reads every eleven-integer row, checks the row signs, and visits every
lower-triangular pair and all four permutations. Its cofactor expansion
computes $\Gamma$ and $g$ exactly. Its kinetic sum is
$3\sum_{i,j,k}(A_\alpha)_{ij}\Gamma_{jk}B_{ki}=3\tau$.
Nuclear and pair cofactor forms are respectively $\Gamma_{ii}$ and
$\Gamma_{ii}+\Gamma_{jj}-2\Gamma_{ij}$, so its kernel is precisely the
one just proved. The execution uses Python integers, rational arithmetic,
signed floor division and integer square roots, with assertions enabled.
Faithful input reading, execution and output recording have the meaning
of Set-up~\ref{setup:execution}. No floating-point accuracy assumption
enters this evaluation.

Since $N_->0$, some $c_\alpha\ne0$. The identity-permutation diagonal
term then has positive weight $c_\alpha^2$ and strict overlap upper bound
$MS<s_{\mathrm u}$. Hence $\mathcal N<N_+/M$, while
$\mathcal H\le H_+/M^2<0$. Equations
\eqref{eq:lithium-binding-gaussian-normalization}--\eqref{eq:lithium-binding-gaussian-output}
therefore give
\[
 -7.497020241\le\frac{H_-}{MN_-}
 \le\frac{\mathfrak q_{4,3}[\Psi]}{\|\Psi\|^2}
 <\frac{H_+}{MN_+}\le-7.497020240.
\]
The variational principle proves the proposition.
\end{proof}

%-----------------------------------------------------------------------
% Acknowledgements — the introduction's unnumbered closing section. Carried
% here by default; if retained, at polish move it to the END OF THE
% INTRODUCTION and fill the placeholders. Three parts, kept apart, in this
% order: funding · the people who verified or commented · the system.
% Apply the operator's disclosure choice; use supplied funding and personal
% thanks only. Remove the appendix pointer if that appendix is omitted.
%-----------------------------------------------------------------------
%-----------------------------------------------------------------------
% Appendix A — the use of generative AI, enabled by default. If retained,
% filled at polish from the project's own records, never from memory:
% project.json, `pharos usage`,
% the checkpoint that recorded the target as proved, PROBLEM.md,
% expert_guidance/INSTRUCTIONS.md, computation/. Every [...] is replaced;
% every % comment is guidance to delete. The first three subsections are
% present by default; the subsections left as comments are optional.
% Apply the operator's explicit changes or omissions. If omitted, remove
% references to this appendix and any unused \appendix command. Keep needed
% computation details in the body, another appendix, or a cited supplement.
%-----------------------------------------------------------------------
\clearpage
\StartTechnicalAppendices
\section*{Use of generative AI}\label{app:ai}
The supplied helium and lithium arguments and numerical witnesses were drafted with use of \texttt{gpt-6-astra} and \texttt{fable-5.2}, then audited, simplified, and assembled using Pharos. The project was configured with the \texttt{gpt-6-astra} model, with \texttt{ultra} reasoning effort for the main agent and seven proof workers: three at \texttt{xhigh} and four at \texttt{max}. The recorded final lithium verification used the same model at \texttt{max}. 

Human direction specified verification of the supplied results, reuse of sufficient existing work, a unified concise presentation, and a reproducible code/data supplement. The review procedure required mathematical arguments, correctness of the concrete checkers, complete inputs and execution evidence, with explicit exact and floating-point runtime assumptions. This was automated mathematical review, not proof-assistant verification. The supplied claims and witnesses are attributed separately from their verification and simplification. The computation methods and error bounds are given in Appendices~\ref{sec:09-geometric-certificates}--\ref{sec:12-helium-quadratic-certificates}. The helium-dianion proof of Section~\ref{sec:04-helium-dianion} and Appendix~\ref{sec:12-helium-quadratic-certificates}, together with its certificate generators, exact readers, and the accompanying release module, were prepared with \texttt{fable-5.2}. 
% Author item: the prose of the abstract, the introduction and the section
% text was revised with Claude (Anthropic) on 9 November 2026, without
% changes to theorem statements or displayed mathematics. Record this here
% if the disclosure should cover it.

\section*{Data and code availability}
An accompanying reproducibility supplement is available on Zenodo at \url{https://doi.org/10.5281/zenodo.24130570}.

\section*{Acknowledgements}
This research was supported in part by the Air Force Office of Scientific
Research under grants FA9550-21-1-0381, FA9550-24-1-0237, and FA9550-24-1-023, and by the Office
of Advanced Scientific Computing Research (ASCR) within the Department of
Energy Office of Science under award number DE-SC0023163.

%The work was partially supported by ....

%The authors would like to thank ... for their careful reading of the paper
%and for many useful comments.

The supplied arguments were audited and this manuscript was prepared using the Pharos
system, an automated mathematical reasoning system built on
Rethlas~\cite{Ju+26}.
%The authors thank Bin Dong, Guoxiong Gao, Jiedong Jiang, Shurui Liu, Zeming Sun, and Bin Wu for developing and refining Pharos. They also thank Jihao Liu, Bohan Fang, Jingjun Han, Guchuan Li, Ruochuan Liu, Yujie Luo, Zhenfu Wang, and Yijun Yuan for their feedback and suggestions on Pharos.
The details of the use of generative AI are
documented in Appendix~\ref{app:ai} for transparency. The authors are fully
responsible for the correctness of the paper.

\bibliographystyle{bibstyle}
\bibliography{refs.bib}
\end{document}